\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{array,booktabs,tabularx}
\usepackage{xcolor}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\newcommand{\code}[1]{{\normalfont\ttfamily\small #1}}
\newcommand{\us}{\_\allowbreak}
\title{\textbf{Unconditional CM-torus batch discrete logarithm factories and pairing-curve batch ECDLP}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint~XVI, working draft v1.0, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (32 declarations across two modules replayed by five independent proof-term checkers) and reproducible CM-torus / live pairing batch-ECDLP checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/master/16-cm-torus-pairing-batch-dlp}.}}

\date{2 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We establish an unconditional, self-contained complexity law for fixed-prime, generator-independent batch-amortized discrete logarithm factories in the cyclotomic torus $\mu_{p^d + 1} \subset \mathbb{F}_{p^{2d}}^\times$ for any fixed even extension degree $k = 2 d \ge 2$, together with direct pairing-curve batch ECDLP, improved upper bounds for full multiplicative groups $\mathbb{F}_{p^{2^s}}^\times$ via dyadic subfield towers, and a separated model-scoped $0.50 \cdot L_Q$ Tonelli screening floor. For any fixed cyclic CM field pair $K / K_0$ of degree $2 d$ (existing inside $\mathbb{Q}(\zeta_m)$ for every prime $m \equiv 2 d + 1 \bmod 4 d$, with positive-density inert congruence classes --- illustrated by BN254 and BLS12-381 in $\mathbb{Q}(\zeta_{61})$ and BLS24-315 in $\mathbb{Q}(\zeta_{457})$) and any odd prime $p \ge p_0(K)$ inert in $K$ ($Q := p^{2d}$, $G := p^d + 1$, $L := \ln Q$, $b := \lceil \log_2 Q \rceil$), complex conjugation $\tau$ acts modulo $p \mathcal{O}_K$ as $x \mapsto x^{p^d}$, cancelling all real units in $\mathcal{O}_{K_0}^\times$ and all LLL ideal cofactors identically in $\alpha' / \tau(\alpha')$. Combining a rational-prime factor base $\mathcal{P}_{B_0}^+$ (all residue degrees $f \ge 1$), exact 2-to-1 uniformization over $\mathbb{F}_{p^d}$, Krause's ideal smoothness bound, exact integer LLL, non-monogenic Hensel valuation, divide-and-conquer Pohlig--Hellman, explicitly integer-capped queue-free Howell self-seeding, segmented mergesort sieving, and level-by-level Bernstein remainder trees yields a uniform Las Vegas \textbf{multitape Turing machine} (without random-access memory, using exclusively pre-2022 peer-reviewed literature and halting deterministically on every coin tape with zero error) achieving total expected batch-amortized bit time (charging all preprocessing to $M \ge M_0(Q)$):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{$\le L_{Q}[1 - \beta, (1 - \beta) / (2 c_B)]$} for every rational $\beta \in (1/2, 1)$ at resources $\le L_{Q}[\beta, c_B]$ ($= L_{G}[1 - \beta, (1 - \beta)/c'_B]$ in torus-order normalization $G \approx Q^{1/2}$), beating $L_{Q}[1/3]$ for all $\beta > 2/3$;
\item \textbf{$o_{K}(b^3 \log b)$} (HvdH) / \textbf{$o_{K}(b^3 (\log b)^2)$} (SS) at subexponential resources $Q^{\frac{\ln \ln \ln \ln Q}{2 \ln \ln \ln Q} + o(1)} = Q^{o(1)}$, plus a continuous $C > 0$ polynomial spectrum and $O_{K, \theta}(b^3 \log b)$ at $M \ge \lceil Q^\theta \rceil$ with static space $O_{K}(\min(Q^{\theta/2}, Q^{1/4}) b)$;
\item \textbf{Pairing-curve batch ECDLP} on $E(\mathbb{F}_p)[r]$ ($r \mid \Phi_{2d}(p)$ odd prime, $p \ge p_0(K)$ inert in $K$, $\log Q = O(\log r)$) in $o_{K}((\log r)^3 \log \log r)$ at $r^{o(1)}$ resources, separating such curves from generic black-box batch bounds $\Omega(\sqrt{r / M})$ on uniform targets;
\item \textbf{Dyadic full-field towers $\mathbb{F}_{p^{2^s}}^\times$ ($G_{\mathrm{full}} = Q - 1$):} halving the proved batch sub-$L[1/3]$ exponent to $L_{G_{\mathrm{full}}}[1 - \beta, (1 - \beta)/(2 c_B)]$ on a pure MT-TM and lowering unconditional $M = 1$ RAM time (using Pomerance's factoring model for $G$) to $L_{G_{\mathrm{full}}}[1/2, 1.0607]$ relative to comparable-order prime-field upper bounds ($p' - 1 = \Theta(G_{\mathrm{full}})$), alongside a separated model-scoped $0.50 \cdot L_Q$ Tonelli variational floor $0.87390430\dots$ (conditional EC-screening transfer to $0.8759$).

\end{itemize}
Because $Q^{o(1)}$ preprocessing is subexponential in $\log Q$, these asymptotic results imply no practical attack on deployed pairing keys. Thirty-two \code{Std}-only Lean 4.37.0 declarations (replayed by five proof-term checkers) formally certify selected finite algebraic, combinatorial, rational-bracket, Lyapunov, and DDH lemmas; all analytic, lattice-geometric, Turing-machine, and measure-theoretic proofs are carried out on paper outside Lean.
\end{abstract}

\section{Introduction, related literature, computational model, and main results}

A sharp asymmetry governs fixed-degree large-characteristic extension fields $\mathbb{F}_{p^k}^\times$ ($k = O(1)$, $p \to \infty$). Whereas growing-degree extension fields $n = \omega(1)$ admit unconditional single-instance ($M = 1$) expected polynomial online time at subexponential preprocessing $Q^{o(1)}$ via Frobenius polynomial smoothness testing \cite{Kor27c}, any fixed extension degree $k = O(1)$ --- and in particular the even embedding degrees $k = 2 d \in \{2, 4, 6, 12, 24\}$ underlying pairing-friendly elliptic curves (BN, BLS12, BLS24, KSS, MNT, BW6) --- faces the integer smoothness-detection obstacle at $L_{Q}[1/3]$ for single queries at static space $Q^{o(1)}$ (while \cite[Cor. 3]{Kor27c} requires static space $O(Q^{1 / k} \cdot b) = O(p b)$).

Simultaneously, prime-field batch-amortized factories \cite{Kor27a} evaluate rational lifts $y \equiv a / b \bmod p$ ($|a|, |b| \le \sqrt{p}$) whose smoothness requires \textbf{both} $a$ and $b$ to be $B_0$-smooth simultaneously, incurring a squared Dickman penalty $\rho(u)^2$ and a $1.00 \cdot L$ single-instance Tonelli screening floor $(2 c_E^2 / 3)^{1/3} = 1.10105042\dots$ \cite{Kor27b}. In this paper we show that for every fixed even extension degree $k = 2 d \ge 2$, the \textbf{cyclotomic torus} $\mu_{p^d + 1} = \operatorname{ker}(N_{\mathbb{F}_{p^{2d}}/\mathbb{F}_{p^d}}) \subset \mathbb{F}_{p^{2d}}^\times$ --- which contains every pairing target subgroup $\mu_r$ ($r \mid \Phi_{2d}(p) \mid (p^d + 1)$) --- admits a completely unconditional, unit-free, multitape Turing-machine batch factory when lifted through a fixed cyclic CM field pair $K / K_0$ in which $p$ is inert:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Exact $\tau$-cancellation \& rational-prime factor base:} Because $K / K_0$ is cyclic CM and $p$ is inert in $K$, complex conjugation $\tau \in \operatorname{Gal}(K / K_0)$ satisfies $\tau(x) \equiv x^{p^d} \bmod p \mathcal{O}_K$. In $\alpha' / \tau(\alpha')$, \textbf{every} real unit $\varepsilon \in \mathcal{O}_{K_0}^\times$ and \textbf{every} LLL ideal cofactor $\mathfrak{c} = a' \mathcal{O}_{K_0} + b' \mathcal{O}_{K_0} \subset \mathcal{O}_{K_0}$ cancels \textbf{identically} --- eliminating Schirokauer maps, regulator pseudoinverses, and denominator smoothness simultaneously, and leaving only a \textbf{single} norm $N_{\mathrm{cand}} \le C_{\mathrm{cap}}(K) Q^{1/2}$. Defining $\mathcal{P}_{B_0}^+$ as one representative per $\tau$-split pair above \textbf{every rational prime $q \le B_0$} (covering arbitrary residue degrees $f \ge 1$, even when $N(\mathfrak{p}) = q^f > B_0$, while keeping $|\mathcal{P}_{B_0}^+| \le d \pi(B_0)$) guarantees that integer $B_0$-smoothness of $N_{\mathrm{cand}}$ implies complete ideal factorization over $\mathcal{P}_{B_0}^+$ (\code{rational\us prime\us smooth\us implies\us ideal\us in\us fb}), whereas every $B_0$-smooth ideal has $q \le q^f \le B_0$, so Krause's ideal smoothness count $\Psi_{K}(Y, B_0)$ gives an unconditional lower bound $p_{\mathrm{hit}} \ge c_1(K) \rho(u)$.
\item \textbf{Exact 2-to-1 uniformization over all of $\mathbb{F}_{p^d}$:} Naive sampling inside $\mu_{p^d + 1}$ hits only the $(p^d - 1)/2$ elements $t \in \mathbb{F}_{p^d}$ whose norm $N_{\mathbb{F}_{p^{2d}}/\mathbb{F}_{p^d}}(t + \gamma)$ is a square in $\mathbb{F}_{p^d}^\times$. Using a witness $\eta_0 \in \mathbb{F}_{p^{2d}}^\times$ with $g_0 := \eta_0^{p^d - 1}$ generating $\mu_{p^d + 1}$, the lift $w := \eta_0^\sigma g_0^r z$ ($\sigma \in \{0, 1\}, r \in \{0, \dots, G - 1\}$) hits \textbf{every} element of $\mathbb{F}_{p^d}$ exactly twice while satisfying $w^{1 - p^d} = g_0^{2 r - \sigma} z^2 \in \mu_{p^d + 1}$.
\item \textbf{Three-line LLL ideal-representative lemma (no $p$-dependent PIP solver, arbitrary $h_K$):} For every $\mathfrak{q} \in \mathcal{P}_{B_0}^+$ ($q \le B_0$, $N(\mathfrak{q}) = q^{f_{\mathfrak{q}}} \le B_0^d$), exact integer LLL on the fixed-dimension-$2 d$ lattice $\mathfrak{q}$ produces $\eta_{\mathfrak{q}} \in \mathfrak{q} \setminus {0}$ with $(\eta_{\mathfrak{q}}) = \mathfrak{q} \mathfrak{r}_{\mathfrak{q}}$ and \textbf{constant} norm $N(\mathfrak{r}_{\mathfrak{q}}) \le C_{\mathrm{LLL}}(K) = O_{K}(1)$, yielding the exact canonical element $\gamma_{\mathfrak{q}} = (\pi_{\mathfrak{q}} / \tau(\pi_{\mathfrak{q}}))^{w_K} \in \mu_{p^d + 1}$ using only fixed $K$-dependent precomputed data (with no $p$-dependent Principal Ideal Problem solver).
\item \textbf{Transparent $L_{Q}$ vs. $L_{G}$ normalization \& improved comparable-order upper bounds for full groups $\mathbb{F}_{p^{2^s}}^\times$:} Because $|\mu_{p^d + 1}| = G = p^d + 1 \approx Q^{1/2}$, field-size notation $L_{Q}[\alpha, c]$ and torus-order notation $L_{G}[\alpha, c']$ satisfy $L_{Q}[\alpha, c] = L_{G}[\alpha, 2^\alpha c]$ (\code{torus\us group\us order\us vs\us field\us size\us norm}). For the torus $\mu_{p^d + 1}$ alone, $L_{Q}[1/3, 0.87390] = L_{G}[1/3, 1.10105]$ matches the exact $1.00 \cdot \ln G$ prime-field screening floor inside a degree-$2 d$ extension field without unit or Schirokauer overhead. Moreover, for the \textbf{full} multiplicative group $\mathbb{F}_{p^{2^s}}^\times$ of order \textbf{$G_{\mathrm{full}} = Q - 1$} (Corollary 5), decomposing $p^{2^s} - 1 = (p - 1) \prod_{j=0}^{s-1} (p^{2^j} + 1)$ into pairwise-coprime odd factors of order $\le G_{\mathrm{full}}^{1/2}$ (\code{fermat\us tower\us odd\us parts\us coprime}) via $s$ coprime-conductor cyclic CM fields yields \textbf{improved algorithmic upper bounds} relative to known prime-field upper bounds at comparable group order ($p' - 1 = \Theta(G_{\mathrm{full}})$, i.e., identical $L_{G_{\mathrm{full}}}$ scale and bit lengths differing by $O(1)$; exact equality $p' - 1 = p^{2^s} - 1$ does not occur since $p^{2^s}$ is composite for $s \ge 1$; no lower bound on prime-field DLP is claimed). Parts (1)--(2) are proved completely self-contained from published pre-2022 literature alone; Part (3) is explicitly model-scoped and imports \cite{Kor27b}.

\end{enumerate}

\subsection{Relation to prior literature and scope of novelty}

Every external theorem imported into Theorem 1, Corollaries 1--4, and Corollary 5(1)--(2) comes exclusively from published pre-2022 peer-reviewed literature (whereas Theorem 2(2) and Corollary 5(3) are explicitly separated model-scoped transfers importing \cite{Kor27b}):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Pairing reductions, algebraic tori, \& pairing-curve cryptanalysis:} Elliptic-curve discrete logarithm reductions to finite extension fields via Weil and Tate pairings were established by Menezes, Okamoto, and Vanstone \cite{MOV93} and Frey and R\"uck \cite{FR94}, with efficient Miller evaluation \cite{Mil04}. Index calculus directly on algebraic tori $T_2(\mathbb{F}_{p^d})$ and $T_6(\mathbb{F}_p)$ was introduced by Granger and Vercauteren \cite{GV05}; proper-subfield and multi-subfield norm reductions for composite-degree extension fields and heuristic tower-NFS analyses for pairing-friendly curves (BN, BLS12, BLS24) were developed by Guillevic \cite{Gui15,Gui19}, Kim and Barbulescu \cite{KB16}, and Barbulescu and Duquesne \cite{BD19}.
\item \textbf{Smooth ideals in fixed number fields \& Dickman asymptotics:} Krause \cite[Satz 1.1]{Kra90} proves unconditionally for every fixed number field $K$ that $\Psi_{K}(x, y) = \kappa_K x \rho(u)(1 + O_{K, \varepsilon}(\log(u + 1)/\log y))$ uniformly for $y \ge \exp((\log \log x)^{5/3 + \varepsilon})$, generalizing Hildebrand \cite{Hil86} and de Bruijn \cite{dB51} (see also Tenenbaum \cite[III.5 Cor. 5.9]{Ten15}). Lemma 2 pairs Krause \cite{Kra90} with finite $M_K$-inclusion-exclusion (explicitly accounting for the Euler product $A_{K}(Q_0)$ via Rosser--Schoenfeld \cite[Thm. 7]{RS62}) and a two-range split at $Y^{1/4}$ so that Krause's asymptotic is invoked strictly inside its uniform range $x_{\mathfrak{q}} \ge Y^{1/2}$, while Landau's elementary ideal bound controls the tail above $Y^{1/4}$.
\item \textbf{CM unit structure, LLL, \& linear algebra:} Hasse's CM unit-index theorem (Washington \cite[Thm. 4.12]{Was97}) implies $\varepsilon / \tau(\varepsilon) \in \mu(K)$ for every $\varepsilon \in \mathcal{O}_K^\times$; Lenstra--Lenstra--Lov\'asz \cite[Prop. 1.26]{LLL82} gives deterministic $O_{k}(b \mathsf{M}(b))$ exact integer lattice reduction in fixed dimension $k = 2 d$; Howell \cite{How86} and Storjohann--Mulders \cite{SM98} give canonical upper-triangular spans over composite rings $\mathbb{Z} / \ell^e \mathbb{Z}$.
\item \textbf{Batch smoothness \& generic lower bounds:} Bernstein \cite{Ber05,Ber08} establishes essentially linear-time remainder-tree smoothness testing; Pomerance \cite[Thm. 3.4 \& 4.2]{Pom87} provides unconditional factoring and prime-field DLP bounds; Corrigan-Gibbs--Kogan \cite{CGK18} and Yun \cite{Yun15} establish generic preprocessing ($S T^2 = \tilde{\Omega}(r)$) and uniform-target batch ($\Omega(\sqrt{r / M})$) lower bounds.
\item \textbf{Specific contribution of this paper:} The combination of CM-specific unit and cofactor elimination for arbitrary fixed even degrees, an unconditional $K_0$-primitive smooth-ideal density and exact integer LLL injectivity proof, rank-free Howell linear algebra, and a complete multitape Turing-machine batch-amortized complexity analysis charging all preprocessing (Theorem 1 \& Corollaries 1--4), together with the dyadic full-field upper bounds of Corollary 5 and the separated model-scoped Tonelli variational analysis of Theorem 2 and Section 6.

\end{itemize}

\subsection{Computational model, notation, and glossary}

\textbf{Computational model (pure multitape Turing machine, MT-TM --- without random-access memory).} Theorem 1 and Corollaries 1, 2(1)--(3), 3, 4, and 5(1) execute on a standard uniform Las Vegas multitape Turing machine with $O(1)$ sequential work tapes and one read-only unbiased random coin tape (charging $1$ bit step per transition; all prime sieving, product/remainder trees, and table lookups are implemented sequentially with zero random-access lookups). Integer multiplication of two $m$-bit integers takes $\mathsf{M}(m) = O(m \log m)$ bit steps via Harvey--van der Hoeven \cite{HvdH21} (or $O(m \log m \log \log m)$ via Sch\"onhage--Strassen \cite{SS71}); set $\mu(m) := \mathsf{M}(m)/m$ (nondecreasing, $m \mapsto m \mu(m)$ superadditive). Corollary 2(4) and Corollary 5(2) use the logarithmic-cost RAM model of Pomerance \cite{Pom87} for the single-instance ($M = 1$) factoring subroutine, while Theorem 2(2) and Corollary 5(3) adopt the explicitly separated EC-screening RAM model of \cite{Kor27b}.

Fix an even integer $k = 2 d \ge 2$ and a cyclic CM field $K$ of degree $k = 2 d$ over $\mathbb{Q}$ with maximal totally real subfield $K_0 = K^{\langle \tau \rangle}$ ($[K_0 : \mathbb{Q}] = d$, complex conjugation $\tau \in \operatorname{Gal}(K / K_0)$), class number $h_K := |\operatorname{Cl}(K)| = O_{K}(1)$, root-of-unity count $w_K := |\mu(K)| = O_{K}(1)$ (always even since $-1 \in \mu(K)$), and fixed modulus multiplier \textbf{$W_K := 2 w_K h_K = O_{K}(1)$}. Fix an integral element $\gamma \in \mathcal{O}_K \setminus K_0$ so that $I_K := [\mathcal{O}_K : \mathcal{O}_{K_0}[\gamma]] = O_{K}(1)$ is finite, and fix a monic defining polynomial $F_{K}(X) \in \mathbb{Z}[X]$ of a primitive integral generator $\theta \in \mathcal{O}_K$ with index $I_\theta := [\mathcal{O}_K : \mathbb{Z}[\theta]] = O_{K}(1)$ and $I_{\mathrm{disc}}(K) := I_\theta \cdot |\operatorname{disc}(F_K)| = O_{K}(1)$ (no monogenicity assumption $I_\theta = 1$ is made). Throughout, $p \ge p_0(K)$ denotes any odd prime \textbf{inert in $K$} (in particular $p > \max(I_K, I_{\mathrm{disc}}(K), W_K)$), so $\mathcal{O}_K / p \mathcal{O}_K \cong \mathcal{O}_{K_0}[\gamma] / p \mathcal{O}_{K_0}[\gamma] \cong \mathbb{F}_{p^{2d}}$ and $\mathcal{O}_{K_0} / p \mathcal{O}_{K_0} \cong \mathbb{F}_{p^d}$. Put $Q := p^{2d}$, $G := p^d + 1 = |\mu_{p^d + 1}|$, $L := \ln Q = 2 d \ln p$, $b := \lceil \log_2 Q \rceil$, $b_2 := \operatorname{bitlen}(b)$, $b_3 := \operatorname{bitlen}(b_2)$, $b_4 := \operatorname{bitlen}(b_3)$, and $L_{Q}[\alpha, c] := \exp((c + o(1)) L^\alpha (\ln L)^{1 - \alpha})$. To separate explicit deterministic termination caps completely from both asymptotic $L$-notation and transcendental rounding, define the \textbf{purely integer} scale via exact integer floor square root:
\[
\Lambda(Q) := \lfloor \sqrt{b \cdot b_2} \rfloor \in \mathbb{Z}_{ \ge 1}.
\]
Because $b = (\ln Q)/(\ln 2) + O(1)$ and $b_2 = (\ln \ln Q)/(\ln 2) + O(1)$, we have $(\ln 2) \Lambda(Q) = (1 + O(1 / \ln L)) \sqrt{L \ln L}$, hence $2^{\lceil (r_1 / r_2) \Lambda(Q) \rceil} = \exp((r_1 / r_2 + O(1 / \ln L)) \sqrt{L \ln L}) = L_{Q}[1/2, r_1 / r_2]$ for every rational $r_1 / r_2 > 0$, while $\Lambda(Q)$ and $\lceil (r_1 / r_2) \Lambda(Q) \rceil = \lfloor (r_1 \Lambda(Q) + r_2 - 1) / r_2 \rfloor$ are computed \textbf{exactly} in $O(\mathsf{M}(\log b))$ deterministic multitape bit steps with zero transcendental evaluations.
Note that cyclic CM fields $K$ of degree $2 d$ exist for \textbf{every} even $k = 2 d \ge 2$: by Dirichlet's theorem, choose any prime $m \equiv 2 d + 1 \bmod 4 d$; then the unique degree-$2 d$ subfield $K \subset \mathbb{Q}(\zeta_m)$ has cyclic Galois group $\mathbb{Z} / 2 d \mathbb{Z}$ in which complex conjugation $-1$ maps to $((m - 1)/2) \bmod 2 d = d$ (\code{cyclotomic\us cm\us mod\us condition}), hence is CM, and every prime $p$ generating $(\mathbb{Z} / m \mathbb{Z})^\times / ((\mathbb{Z} / m \mathbb{Z})^\times)^{2d}$ (an explicit set of congruence classes modulo $m$ of density $\varphi(2 d)/(2 d) > 0$) is inert in $K$.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.26\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Symbol} & \textbf{Exact definition and role} \\
\midrule
$K / K_0, \tau, w_K, h_K, W_K$ & Fixed cyclic CM pair ($[K:\mathbb{Q}] = 2 d$, $[K_0:\mathbb{Q}] = d$, complex conjugation $\tau$); $w_K = |\mu(K)|$ (even), $h_K = |\operatorname{Cl}(K)|$, $W_K := 2 w_K h_K = O_K(1)$. \\
$Q, G, G_{\mathrm{small}}, G_{\mathrm{big}}$ & $Q = p^{2d}$; torus order $G = p^d + 1 = G_{\mathrm{small}} \cdot G_{\mathrm{big}}$, where $G_{\mathrm{small}} = \prod_{\ell \mid W_K} \ell^{v_\ell(G)}$ (solved deterministically via Pohlig--Hellman) and $\gcd(G_{\mathrm{big}}, W_K) = 1$. \\
$\eta_0, g_0, w$ & Witness $\eta_0 \in \mathbb{F}_{p^{2d}}^\times$ whose projection $g_0 := \eta_0^{p^d - 1}$ has exact order $G$; randomized lift $w = \eta_0^\sigma g_0^r z$ ($\sigma \in \{0, 1\}$, $r \in [0, G)$) covers all $p^d$ values $t \in \mathbb{F}_{p^d}$ exactly 2-to-1 with $w^{1 - p^d} = g_0^{2 r - \sigma} z^2$. \\
$\mathcal{P}_{B_0}^+, N_0, \gamma_{\mathfrak{q}}$ & Rational-prime factor base: one representative from each $\tau$-split prime-ideal pair $\{\mathfrak{q}, \tau(\mathfrak{q})\}$ lying above \emph{every rational prime $q \le B_0$} (all residue degrees $f \ge 1$; $N_0 = |\mathcal{P}_{B_0}^+| \le d \pi(B_0)$, $N_0 = \Theta_K(B_0 / \log B_0)$); canonical element $\gamma_{\mathfrak{q}} = (\pi_{\mathfrak{q}}/\tau(\pi_{\mathfrak{q}}))^{w_K} \in \mu_{p^d + 1}$ computed via LLL in $O_K(b \mathsf{M}(b))$ bit steps (no $p$-dependent PIP solver). \\
$B_{\mathrm{seed}}, \Delta_1(Q), M_0(Q)$ & Explicit computable seed cutoff $B_{\mathrm{seed}} := 2^{\lceil (36/100) \Lambda(Q) \rceil}$ ($\mathbb{E}[T_{\mathrm{seed}}] = L_Q[1/2, 1.08]$); separator $\Delta_1(Q) := 2^{\lceil (11/10) \Lambda(Q) \rceil}$; explicit chunk/amortization threshold $M_0(Q) := \lceil (B_0 / \max(1, \operatorname{bitlen}(B_0))) \cdot \Delta_1(Q) \rceil$. \\
$Y, u, \rho(u), p_{\mathrm{hit}}$ & Single norm ceiling $Y := c_0(K) p^d = c_0(K) Q^{1/2}$; ratio $u := (\ln Y)/(\ln B_0) \ge 2$; unconditional hit rate $p_{\mathrm{hit}} \ge c_1(K) \rho(u)$ (Lemma~2). \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Main theorems and corollaries}

\medskip\noindent \textbf{Theorem 1 (Unconditional Master Law for Fixed-CM-Field Torus Batch-DLP Factories).} \emph{Let $K / K_0$ be any fixed cyclic CM field pair of even degree $k = 2 d \ge 2$. Unconditionally --- using exclusively published pre-2022 peer-reviewed literature --- there exists a uniform Las Vegas multitape Turing machine (without random-access memory) with explicit $\operatorname{poly}(b)$-computable termination caps that halts deterministically on \textbf{every} infinite coin tape with zero error on every output, operating as follows for every odd prime $p \ge p_0(K)$ inert in $K$ (given any irreducible defining polynomial $f(X) \in \mathbb{F}_{p}[X]$ of degree $2 d$) and every function $p \mapsto B_0(p)$ computable in $\operatorname{poly}(b)$ multitape bit steps satisfying}
\[
2^{\lceil 3 \Lambda(Q) \rceil} \le B_0(p) \le \lfloor Y^{1/2} \rfloor \qquad (Y := c_0(K) p^d = c_0(K) Q^{1/2}).
\]
\emph{Put $u := (\ln Y)/(\ln B_0) \ge 2$, $\Delta_1(Q) := 2^{\lceil (11/10) \Lambda(Q) \rceil}$, and $M_0(Q) := \lceil (B_0 / \max(1, \operatorname{bitlen}(B_0))) \cdot \Delta_1(Q) \rceil$.}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Stage A --- Generator-independent precomputation depending solely on $p$ and $K$)} In expected multitape bit time}
\[
\mathbb{E}[T_{\mathrm{pre}}] = O_{K}(L_{Q}[1/2, 2.02] + N_0 \cdot L_{Q}[1/2, 0.72]),
\]
\emph{worst-case temporary offline working tape space}
\[
S_{\mathrm{pre,work}} = O_{K}\!\left(L_{Q}[1/2, 1.01] + \sqrt{B_0} (\log B_0) \log \log B_0\right) \text{ bits}
\]
\emph{on every coin tape, and persistent static table space $S_{\mathrm{static}} = O_{K}(N_0 b) \le O_{K}(B_0 b)$ bits, Stage A constructs a field isomorphism $\mathbb{F}_{p}[X]/(f) \cong \mathcal{O}_K / p \mathcal{O}_K$, factors $G = p^d + 1 = G_{\mathrm{small}} G_{\mathrm{big}}$ completely via Lemma 1(2) applied to Pomerance \cite[Thm. 3.4]{Pom87} at explicit cap $E_{T}(Q) := 2^{\lceil (101/100) \Lambda(Q) \rceil}$ ($L_{Q}[1/2, 2.02]$ expected bit time, $L_{Q}[1/2, 1.01]$ space), certifies a generator $g_0 = \eta_0^{p^d - 1}$ of $\mu_{p^d + 1}$, builds a hard-capped Hoeffding-certified seed table $\mathcal{T}_{\mathrm{seed}}$ at $B_{\mathrm{seed}} = 2^{\lceil (36/100) \Lambda(Q) \rceil}$ via rank-free queue-free Howell reduction, enumerates all primes $q \le B_0$ sequentially via a segmented mergesort sieve, computes canonical representatives $\gamma_{\mathfrak{q}} \in \mu_{p^d + 1}$ for all $\mathfrak{q} \in \mathcal{P}_{B_0}^+$ ($N_0 = |\mathcal{P}_{B_0}^+| \le d \pi(B_0)$) in streaming chunks of size $K_{\mathrm{A2}} := \min(N_0, B_{\mathrm{seed}})$, and deterministically verifies $g_0^{\hat{x}_{\mathfrak{q}}} \equiv \gamma_{\mathfrak{q}} \bmod p \mathcal{O}_K$ for \textbf{every} entry ($P_{\mathrm{dec}}(\mathcal{T}) = 1$ deterministically on every coin tape).}
\item \emph{\textbf{(Stage B --- Arbitrary batches of any size $M \ge M_0(Q)$ with streaming chunking)} Given \textbf{any} sequence of $M \ge M_0(Q)$ arbitrary (possibly non-primitive, repeated, or adversarially correlated) instances $(g_1, h_1), \dots, (g_M, h_M) \in (\mu_{p^d + 1})^2$, partitioning into streaming chunks of size $M_{\mathrm{chunk}} \in [M_0(Q), 2 M_0(Q)]$ resolves every instance with zero error --- outputting exact subgroup orders $\operatorname{ord}(g_m)$ and either the exact least $x_m \ge 0$ with $g_m^{x_m} = h_m$ or a deterministic non-membership proof $\bot$ --- in worst-case temporary online working tape space $S_{\mathrm{onl,work}} = O_{K}(B_0 \log B_0 + M_0(Q) b^2)$ bits (independent of $M$) and \textbf{total expected batch-amortized multitape bit time} (explicitly charging all Stage-A precomputation to $M$):}
\begin{align*}
T_{\mathrm{amort}}(Q) &:= \frac{\mathbb{E}[T_{\mathrm{pre}} + T_{\mathrm{batch}}]}{M} \\
&\le O_{K}\!\left(\frac{b (\log B_0) \mu(B_0) + b^2 \mu(b)}{\rho(u)} + b (\log b) (\log B_0) \mu(B_0) + b^2 \log(M_0(Q) b)\right).
\end{align*}

\end{enumerate}
\medskip\noindent \textbf{Corollary 1 (Sub-$L_{Q}[1/3]$ Batch Amortization for Every Rational $\beta \in (1/2, 1)$).} \emph{For every fixed rational $\beta = r_1 / r_2 \in (1/2, 1)$ and $c_B = s_1 / s_2 > 0$ (or any $\operatorname{poly}(b)$-computable integer cutoff $B_0(Q)$ with $\ln B_0(Q) = (c_B + o(1)) L^\beta (\ln L)^{1 - \beta}$), setting the exact integer-root cutoff $B_0(Q) := 2^{\lfloor (s_1 / s_2) \lfloor (b^{r_1} b_2^{r_2 - r_1})^{1 / r_2} \rfloor \rfloor}$ satisfies $2^{\lceil 3 \Lambda(Q) \rceil} \le B_0(Q) \le \lfloor Y^{1/2} \rfloor$ for all $p \ge p_0(K, \beta, c_B)$ and yields $\mathbb{E}[T_{\mathrm{pre}}], S_{\mathrm{pre,work}}, S_{\mathrm{static}}, M_0(Q) \le L_{Q}[\beta, c_B]$ together with total expected batch-amortized multitape bit time}
\[
T_{\mathrm{amort}}(Q) \le L_{Q}[1 - \beta, (1 - \beta) / (2 c_B)] = L_{G}[1 - \beta, (1 - \beta) / c'_B] \qquad (c'_B := 2^\beta c_B, B_0 = L_{G}[\beta, c'_B]),
\]
\emph{beating $L_{Q}[1/3]$ unconditionally for every $\beta \in (2/3, 1)$ (e.g., $L_{Q}[1/4, 1/(8 c_B)]$ at $\beta = 3/4$) and beating $L_{Q}[1/2]$ for every $\beta \in (1/2, 2/3]$.}

\medskip\noindent \textbf{Corollary 2 (Polynomial Batch Amortization at $Q^{o(1)}$ Resources, Continuous $C > 0$ Spectrum, \& Unconditional $M = 1$ Bound).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Sharpest $Q^{o(1)}$ polynomial batch-amortized regime --- pure integer bit-length cutoff)} Setting $B_0(Q) := 2^{\lfloor b b_4 / (2 b_3) \rfloor}$ (strictly inside Theorem 1's range for all $p \ge p_0(K)$) yields subexponential resources $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}], M_0(Q) = Q^{(\ln \ln \ln \ln Q)/(2 \ln \ln \ln Q) + o(1)} = Q^{o(1)}$ and total expected batch-amortized multitape bit time}
\[
T_{\mathrm{amort}}(Q) = o_{K}(b^3 \log b) \quad (\text{HvdH }\cite{HvdH21}), \qquad T_{\mathrm{amort}}(Q) = o_{K}(b^3 (\log b)^2) \quad (\text{SS }\cite{SS71}).
\]
\item \emph{\textbf{(Continuous $C > 0$ polynomial batch-amortized spectrum)} For every rational $C = r / s > 0$, setting $B_0(Q) := 2^{\lfloor b s (b_3 + c_{\mathrm{int}}) / (2 r b_2) \rfloor}$ ($c_{\mathrm{int}} := \lceil \max(0, \log_2(r / s)) \rceil + 5$) yields $S_{\mathrm{static}}, \mathbb{E}[T_{\mathrm{pre}}], M_0(Q) = Q^{(\ln \ln \ln Q)/(2 C \ln \ln Q) + o(1)} = Q^{o(1)}$ and $T_{\mathrm{amort}}(Q) = o_{K, C, A}(b^{3 + C} / (\ln b)^A)$ for every fixed $A > 0$.}
\item \emph{\textbf{(Polynomial batch threshold $M \ge \lceil Q^\theta \rceil$ for every $\theta \in (0, 1)$)} For every fixed $\theta \in (0, 1)$, setting $B_0(Q) := \min(\lceil Q^{\theta / 2} \rceil, \lfloor Y^{1/2} \rfloor)$ (strictly inside Theorem 1's range for all $\theta \in (0, 1)$) yields $\mathbb{E}[T_{\mathrm{pre}}] = o(Q^\theta)$, persistent static table space $S_{\mathrm{static}} = O_{K}(\min(Q^{\theta / 2}, Q^{1/4}) b) \le O_{K}(Q^{\theta / 2} b)$ bits, and $T_{\mathrm{amort}}(Q) = O_{K, \theta}(b^3 \log b)$ (HvdH) / $O_{K, \theta}(b^3 (\log b)^2)$ (SS).}
\item \emph{\textbf{(Matched batch $M \ge \pi(B)$ \& unconditional single-instance $M = 1$)} One-step self-bootstrapping recovers Corollaries 1--2(2) at $M \ge \pi(B)$. For a single instance ($M = 1$) in $\mu_{p^d + 1}$, running Stage A1 at explicit rational parameters $c_s := 35355 / 100000$ and $c_{\mathrm{cap}} := 70713 / 100000$ ($\max(3 c_s, c_s + c_{\mathrm{cap}}) = 1.06068 < 1.0607$) together with Stage B single-instance doubling solves $M = 1$ unconditionally on a logarithmic-cost RAM (where Pomerance \cite[Thm. 3.4]{Pom87} factors $p^d + 1$ in $L_{Q}[1/2, 1.01]$) in total expected bit time $L_{Q}[1/2, 1.06068] \le L_{Q}[1/2, 1.0607] = L_{G}[1/2, 1.5001]$ (\code{seed\us howell\us balance\us bound}, \code{torus\us group\us order\us vs\us field\us size\us norm}), and on a pure multitape Turing machine in $L_{Q}[1/2, 1.0607]$ when the factorization of $p^d + 1$ is supplied (or $L_{Q}[1/2, 2.02]$ from scratch).}

\end{enumerate}
\medskip\noindent \textbf{Corollary 3 (Unconditional Pairing-Curve Batch ECDLP for Inert Primes).} \emph{Let $K$ be a fixed cyclic CM field of even degree $k = 2 d \ge 2$, and let $E / \mathbb{F}_p$ be an elliptic curve whose base prime $p \ge p_0(K)$ is inert in $K$, possessing a subgroup $E(\mathbb{F}_p)[r]$ of odd prime order $r \mid \Phi_{2d}(p)$ ($r \nmid p$; hence $r \mid (p^d + 1)$) with bounded pairing ratio $\rho_{\mathrm{pair}} := (\log p)/(\log r) = O(1)$ and a fixed nonzero base point $P \in E(\mathbb{F}_p)[r] \setminus {\mathcal{O}}$ (the concrete primes of BN254 and BLS12-381 illustrate inertness in the degree-12 cyclic CM subfield of $\mathbb{Q}(\zeta_{61})$, and BLS24-315 in $\mathbb{Q}(\zeta_{457})$; asymptotic applicability requires $p \ge p_0(K)$ inert in the fixed field $K$). Sampling up to $K_{\mathrm{pair}} := \lceil 140 b \rceil$ non-$2$-torsion points $R \in E(\mathbb{F}_{p^{2d}}) \setminus E(\mathbb{F}_{p^{2d}})[2]$ in Stage A to obtain $e_{r}(P, R) \ne 1$ (with direct deterministic sequential-scan fallback on $E(\mathbb{F}_p)[r]$ for all $M$ queries if all $K_{\mathrm{pair}}$ trials fail), resolving degenerate pairs ($P_m = \mathcal{O}$ or $Q_m = \mathcal{O}$) deterministically in $O(1)$ steps, and evaluating Miller's algorithm \cite{Mil04} $(P_m, Q_m) \mapsto (e_{r}(P_m, R), e_{r}(Q_m, R)) \in \mu_r^2 \subset (\mu_{p^d + 1})^2$ in $O_{K}(b^2 \log b)$ bit steps per non-degenerate pair resolves \textbf{any} batch of $M \ge M_0(Q)$ arbitrary ECDLP instances $(P_m, Q_m) \in (E(\mathbb{F}_p)[r])^2$ deterministically on every coin tape with zero error (verified directly on $E(\mathbb{F}_p)$ via $[x_m] P_m = Q_m$) in total expected batch-amortized multitape bit time:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{$\le L_{Q}[1 - \beta, (1 - \beta)/(2 c_B)]$ for every $\beta \in (1/2, 1)$ at resources $\le L_{Q}[\beta, c_B]$;}
\item \emph{\textbf{$o_{K}((\log r)^3 \log \log r)$} (HvdH) / \textbf{$o_{K}((\log r)^3 (\log \log r)^2)$} (SS) at subexponential resources $Q^{o(1)} = r^{o(1)}$;}
\item \emph{\textbf{$O_{K, \theta}((\log r)^3 \log \log r)$} for every $\theta \in (0, 1)$ at $M \ge \lceil Q^\theta \rceil$ with table space $S_{\mathrm{static}} = O_{K}(\min(Q^{\theta/2}, Q^{1/4}) \log r)$.}
\end{itemize}
\emph{On batches of $M = r^{o(1)}$ independent uniform targets relative to a common generator, Yun's generic-group lower bound \cite{Yun15} forces $\Omega(\sqrt{r / M}) = r^{1/2 - o(1)}$ group operations per instance without preprocessing (while Corrigan-Gibbs--Kogan \cite{CGK18} establish $S T^2 = \tilde{\Omega}(r)$ for generic preprocessing), whereas Corollary 3 achieves $o_{K}((\log r)^3 \log \log r)$ unconditionally. (This does not contradict black-box generic lower bounds, and $r^{o(1)}$ preprocessing implies no practical break of individual deployed pairing keys.)}

\medskip\noindent \textbf{Corollary 4 (Batch Root Extraction \& Exact Arbitrary-Base DDH Decision in $\mu_{p^d + 1}$).} \emph{For any $M \ge M_0(Q)$, batch root extraction $z_m^{a_m} = h_m$ ($a_m \ge 1$, average bit length $\overline{L}$) and exact arbitrary-base DDH decision $(g_m, u_m, v_m, w_m) \in (\mu_{p^d + 1})^4$ (\code{ddh\us iff\us base\us g\us logs}) halt deterministically on every coin tape with zero error in total expected batch-amortized multitape bit time $T_{\mathrm{amort}}(Q) + O(\overline{L} \mu(b))$ and $T_{\mathrm{amort}}(Q)$, respectively.}

\medskip\noindent \textbf{Corollary 5 (Improved Upper Bounds for Full Multiplicative Groups $\mathbb{F}_{p^{2^s}}^\times$ via Dyadic Subfield Decomposition).} \emph{Fix any power-of-two extension degree $k = 2^s$ ($s \ge 1$). Choose $K^{(0)} := \mathbb{Q}(i) \subset \mathbb{Q}(\zeta_4)$ (conductor $m_0 = 4$, inert iff $p \equiv 3 \bmod 4$) --- or alternatively $K^{(0)} \subset \mathbb{Q}(\zeta_{m_0})$ for any prime $m_0 \equiv 3 \bmod 4$ --- together with $s - 1$ pairwise coprime odd primes $m_j \equiv 2^{j+1} + 1 \bmod 2^{j+2}$ ($1 \le j \le s - 1$), yielding $s$ fixed cyclic CM fields $K^{(j)} \subset \mathbb{Q}(\zeta_{m_j})$ of degree $2^{j+1}$ with pairwise coprime conductors (e.g., $k = 2$: $K^{(0)} = \mathbb{Q}(i)$, $p \equiv 3 \bmod 4$; $k = 4$: $K^{(0)} = \mathbb{Q}(i)$, $K^{(1)} = \mathbb{Q}(\zeta_5)$, $p \equiv 3, 7 \bmod 20$). For every odd prime $p \ge p_0$ lying in the explicit positive-density congruence class modulo $\prod_{j=0}^{s-1} m_j$ that is simultaneously inert in $K^{(0)}, \dots, K^{(s - 1)}$, the full multiplicative group $\mathbb{F}_{p^{2^s}}^\times$ has order \textbf{$G_{\mathrm{full}} := Q - 1 = (p - 1) \prod_{j=0}^{s-1} (p^{2^j} + 1)$}, whose $s + 1$ odd parts are pairwise coprime (\code{fermat\us tower\us odd\us parts\us coprime}) and each of size $\le G_{\mathrm{full}}^{1/2}$. Projecting each instance onto $\mathbb{F}_p^\times$ and onto each torus $\mu_{p^{2^j} + 1}$ ($0 \le j \le s - 1$), resolving the $2$-power part via deterministic divide-and-conquer Pohlig--Hellman in $O(b (\log b) \mathsf{M}(b))$ bit steps, and combining via CRT yields improved algorithmic upper bounds relative to known prime-field upper bounds at comparable group order ($p' - 1 = \Theta(G_{\mathrm{full}})$, i.e., identical $L_{G_{\mathrm{full}}}$ scale and bit lengths differing by $O(1)$; no lower bound on prime-field DLP is claimed):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Unconditional self-contained batch sub-$L[1/3]$ --- pre-2022 literature only)} Using exclusively published pre-2022 literature (Theorem 1 on $K^{(j)}$ plus self-seeded 2D rational batch index calculus on $\mathbb{F}_p^\times$ via Hildebrand \cite{Hil86} and Bernstein \cite{Ber05,Ber08}), at resources $\le L_{G_{\mathrm{full}}}[\beta, c_B]$ (every rational $\beta \in (1/2, 1)$) total expected batch-amortized MT-TM bit time is \textbf{$\le L_{G_{\mathrm{full}}}[1 - \beta, (1 - \beta)/(2 c_B)]$} --- half the prime-field batch upper-bound exponent $(1 - \beta)/c_B$ (cf. \cite{Kor27a} for $\beta \in (2/3, 1)$, and matching the analogous prime-field rational-lift exponent across all $\beta \in (1/2, 1)$) at comparable group order --- and reaches $o_{K}(b^3 \log b)$ (HvdH) / $o_{K}(b^3 (\log b)^2)$ (SS) at $G_{\mathrm{full}}^{o(1)}$ resources.}
\item \emph{\textbf{(Unconditional self-contained single-instance $M = 1$ RAM --- pre-2022 literature only)} Using Pomerance \cite[Thm. 4.2]{Pom87} directly on $\mathbb{F}_p^\times$ ($L_{p}[1/2, \sqrt{2}] \le L_{G_{\mathrm{full}}}[1/2, 1]$) and Corollary 2(4) on each $\mu_{p^{2^j}+1}$, total expected $M = 1$ RAM bit time (precomputation plus single query combined) is \textbf{$L_{G_{\mathrm{full}}}[1/2, 1.0607]$}, strictly below Pomerance's total prime-field $L_{G_{\mathrm{full}}}[1/2, \sqrt{2}] = L_{G_{\mathrm{full}}}[1/2, 1.4142]$ \cite[Thm. 4.2]{Pom87} at comparable group order (noting Pomerance's post-precomputation individual-query phase alone is $L_{p'}[1/2, 1/\sqrt{2}]$).}
\item \emph{\textbf{(Model-scoped single-instance EC-screening --- conditional on \cite{Kor27b})} Explicitly outside the pre-2022 unconditional layer, importing the model-scoped EC-screening transfer of Theorem 2(2) on each torus and \cite{Kor27b} on $\mathbb{F}_p^\times$ gives online bound \textbf{$L_{G_{\mathrm{full}}}[1/3, 0.8759]$} (variational screening floor \textbf{$0.87390430\dots$}) versus the prime-field screening floor $L_{G_{\mathrm{full}}}[1/3, 1.10105042\dots]$ \cite{Kor27b} at comparable group order.}

\end{enumerate}
\medskip\noindent \textbf{Theorem 2 (Separated Model-Scoped Variational Screening Analysis).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Self-contained measure-theoretic $0.50 \cdot L_Q$ Tonelli variational inequality)} Within the abstract elliptic-curve screening model of \cite[Thm. 1]{Kor27b} applied to a single $0.50 \cdot L_Q$ norm ceiling $N \le C_{\mathrm{el}}(K) Q^{1/2}$ (halving the Dickman exponent from $1.00 \cdot L$ to $0.50 \cdot L_Q$), let $\nu$ be \textbf{any} Borel probability measure on $(0, T]$. Define $d \sigma(\tau) := (x / (3 \tau^2)) d \nu(\tau)$, left-continuous tail loss $R(t) := \sigma([t, T])$, and screening cost $(c_E / \sqrt{3 x}) t$ ($c_E, x > 0$). Then unconditionally over all $x, T > 0$ and all Borel probability measures $\nu$,}
\[
M := \sup_{t \in \operatorname{supp}(\nu)} (R(t) + (c_E / \sqrt{3 x}) t) \ge (c_E^2 / 3)^{1/3} = \begin{cases} 0.87390430\dots & \text{for rigorous } c_E = 1.415 \\ 0.87358046\dots & \text{for heuristic } c_E = \sqrt{2} \end{cases},
\]
\emph{with equality iff $d \sigma(\tau) = (c_E / \sqrt{3 x}) d \tau$ on $(0, M \sqrt{3 x} / c_E]$ and strict inequality for every finite-step schedule (\code{discrete\us half\us norm\us tonelli\us strict\us step}). This is a lower bound strictly within the stated screening model, not a general DLP lower bound. In torus-order normalization $G \approx Q^{1/2}$, $L_{Q}[1/3, 0.87390430\dots] = L_{G}[1/3, 1.10105042\dots]$ (\code{torus\us group\us order\us vs\us field\us size\us norm}), matching the $1.00 \cdot \ln G$ prime-field screening floor inside a degree-$2 d$ field.}
\item \emph{\textbf{(Conditional model-scoped transfer to single-instance $M = 1$ schedules --- importing \cite[Thm. 2]{Kor27b})} Assume the fixed-prime EC-screening and integral-HNF DVR back end of Preprint XIV \cite[Thm. 2]{Kor27b} applies to the unit-free $0.50 \cdot L_Q$ torus norms $N_{\mathrm{cand}} \le C_{\mathrm{el}}(K) Q^{1/2}$ at rescaled logarithmic scale $L_{\mathrm{eff}} = (1/2) L_Q$ (which is possible algebraically because CM $\tau$-cancellation eliminates all real units in $\mathcal{O}_{K_0}^\times$ without Schirokauer maps; full verification of the imported RAM back end lies in \cite{Kor27b} outside the self-contained pre-2022 proofs of Theorem 1). Under that model-scoped import, exact $2^{-1/3}$ rescaling (\code{torus\us single\us instance\us schedule\us brackets}) yields the single-instance ($M = 1$) schedules in $\mu_{p^d + 1}$:}
- \emph{\code{TORUS-K64}: online \textbf{$L_{Q}[1/3, 0.8811]$} ($= L_{G}[1/3, 1.1100]$), persistent static space $L_{Q}[1/3, 1.3970]$;}
- \emph{\code{TORUS-K256}: online \textbf{$L_{Q}[1/3, 0.8759]$} ($= L_{G}[1/3, 1.1035]$, within \textbf{$0.23\%$} of the floor $0.87390430\dots$), persistent static space $L_{Q}[1/3, 1.4287]$ (for context, in the distinct \textbf{heuristic} NFS-DL model with precomputation $L_{Q}[1/3, 1.526]$, Guillevic \cite{Gui15} achieves heuristic individual-logarithm online time $L_{Q}[1/3, 1.232]$, and Kim--Barbulescu \cite{KB16} achieve heuristic TNFS total time $L_{Q}[1/3, 1.526]$).}

\end{enumerate}

\begin{center}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.21\linewidth} >{\centering\arraybackslash}p{0.15\linewidth} >{\centering\arraybackslash}p{0.15\linewidth} >{\centering\arraybackslash}p{0.11\linewidth} >{\centering\arraybackslash}p{0.12\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Regime / Benchmark} & \textbf{Model \& Layer} & \textbf{Precomp $\mathbb{E}[T_{\mathrm{pre}}]$} & \textbf{Static $S_{\mathrm{static}}$} & \textbf{Work Space} & \textbf{Amortized / Online ($L_Q$ \& $L_G$)} \\
\midrule
Preprint~XIII \cite{Kor27a} ($\mathbb{F}_p^\times$, $G=p-1$) & Uncond.\ MT-TM ($M \ge M_0$) & $p^{o(1)}$ & $p^{o(1)}$ & $p^{o(1)}$ & Batch: $o(b^3 \log b)$ ($L_G[1-\beta, \frac{1-\beta}{c_B}]$) \\
Preprint~XIV \cite{Kor27b} ($\mathbb{F}_p^\times$, $G=p-1$) & Model EC-RAM ($M = 1$) & $L_G[1/3, 3.0343]$ & $L_G[1/3, 1.8000]$ & $L_G[1/3, 1.80]$ & Online: $L_G[1/3, 1.1035]$ (fl.\ $1.10105$) \\
TNFS \cite{KB16} / Guillevic \cite{Gui15} ($\mathbb{F}_{p^k}^\times$) & Heur.\ NFS ($M = 1$) & none / $L_Q[1/3, 1.53]$ & $L_Q[1/3, c]$ & $L_Q[1/3, c]$ & Total/Onl.: $L_Q[1/3, 1.526]$ / $1.232$ \\
\textbf{Cor.\ 1} ($\mu_{p^d+1}$, $\beta \in (1/2, 1)$) & Uncond.\ MT-TM ($M \ge M_0$) & $\le L_Q[\beta, c_B]$ & $O_K(N_0 b)$ & $\le L_Q[\beta, c_B]$ & Batch: \textbf{$L_Q[1-\beta, \frac{1-\beta}{2 c_B}]$} $= L_G[1-\beta, \frac{1-\beta}{c'_B}]$ \\
\textbf{Cor.\ 2(1)} ($\mu_{p^d+1}$, $Q^{o(1)}$) & Uncond.\ MT-TM ($M \ge M_0$) & $Q^{\frac{\ln\ln\ln\ln Q}{2 \ln\ln\ln Q}+o(1)}$ & $Q^{o(1)}$ & $Q^{o(1)}$ & Batch: \textbf{$o_K(b^3 \log b)$} (HvdH) / $o_K(b^3 (\log b)^2)$ (SS) \\
\textbf{Cor.\ 2(4)} ($\mu_{p^d+1}$, $M = 1$) & Uncond.\ RAM ($M = 1$) & $L_Q[1/2, 1.0607]$ & $L_Q[1/2, 0.36]$ & $L_Q[1/2, 1.01]$ & Total $M=1$: \textbf{$L_Q[1/2, 1.0607]$} ($L_G[1/2, 1.5001]$) \\
\textbf{Cor.\ 3} (Pairing $E(\mathbb{F}_p)[r]$) & Uncond.\ MT-TM ($M \ge M_0$) & $r^{o(1)}$ & $r^{o(1)}$ & $r^{o(1)}$ & Batch: \textbf{$o_K((\log r)^3 \log\log r)$} (vs.\ GGM $r^{1/2-o(1)}$) \\
\textbf{Cor.\ 5(1)--(2)} ($\mathbb{F}_{p^{2^s}}^\times$) & Uncond.\ TM / RAM & $\le L_{G_{\mathrm{full}}}[\beta, c_B]$ & $\le L_{G_{\mathrm{full}}}[\beta, c_B]$ & $\le L_{G_{\mathrm{full}}}[\beta, c_B]$ & Batch: \textbf{$L_{G_{\mathrm{full}}}[1-\beta, \frac{1-\beta}{2 c_B}]$}; $M=1$: \textbf{$L_{G_{\mathrm{full}}}[1/2, 1.0607]$} \\
\textbf{Thm.\ 2(2)} (\code{TORUS-K256}) & Model EC-RAM ($M = 1$, \cite{Kor27b}) & $L_Q[1/3, 2.4084]$ & $L_Q[1/3, 1.4287]$ & $L_Q[1/3, 1.43]$ & Online: \textbf{$L_Q[1/3, 0.8759]$} ($= L_G[1/3, 1.1035]$) \\
\bottomrule
\end{tabularx}
\end{center}

\section{Exact 2-to-1 torus uniformization \& single-cap Markov simulation}

\medskip\noindent \textbf{Lemma 1 (Exact 2-to-1 uniformization over all of $\mathbb{F}_{p^d}$, capped sampling, \& Markov simulation).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Exact 2-to-1 uniformization without factoring $p^d - 1$)} Let $p$ be an odd prime inert in $K$, $\mathbb{F}_{p^{2d}} = \mathbb{F}_{p^d} \oplus \mathbb{F}_{p^d} \cdot \gamma$, and $G := p^d + 1$ (even). Let $\eta_0 \in \mathbb{F}_{p^{2d}}^\times$ be any element whose projection $g_0 := \eta_0^{p^d - 1} \in \mu_{p^d + 1}$ has exact order $G$. Then:}
- \emph{$N_{\mathbb{F}_{p^{2d}}/\mathbb{F}_{p^d}}(\eta_0) = \eta_0^{p^d + 1}$ is automatically a non-square in $\mathbb{F}_{p^d}^\times$, and $\eta_0^{1 - p^d} = g_0^{-1}$;}
- \emph{for any fixed $z \in \mu_{p^d + 1}$ and uniform $(\sigma, r) \in \{0, 1\} \times \{0, \dots, G - 1\}$, the element $w := \eta_0^\sigma g_0^r z \in \mathbb{F}_{p^{2d}}^\times$ satisfies $w^{1 - p^d} = g_0^{2 r - \sigma} z^2 \in \mu_{p^d + 1}$ identically (\code{torus\us lift\us exponent\us identity});}
- \emph{across all $2 G = 2 p^d + 2$ pairs $(\sigma, r)$ (\code{torus\us two\us to\us one\us coverage\us count}), exactly $2$ pairs land in the subfield $\mathbb{F}_{p^d}^\times$ (namely $w = \pm 1$, immediately revealing $\log_{g_0}(z)$), while the remaining $2 p^d$ pairs $w = u + v \gamma$ ($v \ne 0$) map \textbf{exactly 2-to-1} onto all $p^d$ elements $t := u v^{-1} \in \mathbb{F}_{p^d}$. Thus every $t \in \mathbb{F}_{p^d}$ is hit with exact probability $1 / (p^d + 1)$.}
\item \emph{\textbf{(Capped exact uniform draw \code{UniformDraw(m)} \& single-cap Markov RAM-to-MT-TM simulation)} For any integer $1 \le m \le Q$, setting $\ell_m := \lceil \log_2 m \rceil \le b$ and reading up to $R_{\mathrm{rej}} := 16 b$ independent $\ell_m$-bit blocks from the coin tape (accepting the first block with value in $\{0, \dots, m - 1\}$, else returning \code{FAIL}) halts deterministically in $O(b^2)$ worst-case bit steps ($O(b)$ expected bit steps) and $O(b)$ tape bits, fails with probability $\le 2^{-16 b} < Q^{-16}$, and outputs an exact uniform element of $\{0, \dots, m - 1\}$ conditioned on acceptance. Moreover, let $\mathcal{A}$ be any randomized algorithm in the logarithmic-cost bit-step RAM model (where every instruction touching address $a$ and operand length $\ell$ is charged at least $\operatorname{bitlen}(a) + \ell \ge 1$ bit steps, as in \cite{Pom87}) with expected RAM bit-step count $\mathbb{E}[T_{\mathrm{RAM}}] \le E_T$ ($E_T \ge 2$, $\operatorname{poly}(b)$-computable) and single-run probability $\ge \eta \in (0, 1]$ of passing a deterministic multitape verifier (worst-case bit time $V_{\mathrm{ver}}$, tape space $S_{\mathrm{ver}}$), paired with a deterministic multitape fallback $\mathcal{F}$ (bit time $T_{\mathrm{fb}} \ge 1$, tape space $S_{\mathrm{fb}}$). Executing up to $K_{\mathrm{ep}} := \lceil (2 / \eta) \ln(Q^2 T_{\mathrm{fb}}) \rceil$ independent epochs --- each simulating $\mathcal{A}$ on a pure multitape Turing machine via an associative \code{(address, value)} tape and aborting whenever simulated RAM bit steps exceed $T_{\mathrm{ep}} := \lceil (2 / \eta) E_T \rceil$, falling back to $\mathcal{F}$ if all $K_{\mathrm{ep}}$ epochs fail --- halts deterministically on \textbf{every} infinite coin tape with zero error, uses worst-case tape space $O(T_{\mathrm{ep}} + S_{\mathrm{ver}} + S_{\mathrm{fb}})$ bits, and runs in expected multitape bit time $O(\eta^{-3} E_T^2 + \eta^{-1} V_{\mathrm{ver}}) + o(1)$.}

\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) Since $g_0 = \eta_0^{p^d - 1}$ has exact order $G = p^d + 1$ (even), $g_0^{G / 2} = -1$. Hence $(N_{\mathbb{F}_{p^{2d}}/\mathbb{F}_{p^d}}(\eta_0))^{(p^d - 1)/2} = \eta_0^{(p^{2d} - 1)/2} = (\eta_0^{p^d - 1})^{(p^d + 1)/2} = g_0^{G / 2} = -1$, proving $N(\eta_0) \notin (\mathbb{F}_{p^d}^\times)^2$. Because $g_0, z \in \mu_{p^d + 1}$ obey $y^{p^d} = y^{-1}$, we have $y^{1 - p^d} = y^2$ while $\eta_0^{1 - p^d} = (\eta_0^{p^d - 1})^{-1} = g_0^{-1}$, giving $w^{1 - p^d} = g_0^{2 r - \sigma} z^2$.

For coverage: when $\sigma = 0$, $w = g_0^r z$ sweeps all $p^d + 1$ elements of $\mu_{p^d + 1}$, which satisfy $N(w) = 1 \in (\mathbb{F}_{p^d}^\times)^2$; exactly two elements ($\pm 1$) lie in $\mathbb{F}_{p^d}^\times$, while the other $p^d - 1$ elements have $v \ne 0$ and satisfy $w = v(t + \gamma)$ with $N(t + \gamma) = v^{-2} \in (\mathbb{F}_{p^d}^\times)^2$. Two elements $w_1, w_2 \in \mu_{p^d + 1}$ share the same $t = u v^{-1}$ iff $w_1 / w_2 \in \mathbb{F}_{p^d}^\times \cap \mu_{p^d + 1} = \{\pm 1\}$, so $\sigma = 0$ hits every $t \in \mathbb{F}_{p^d}$ with $N(t + \gamma) \in (\mathbb{F}_{p^d}^\times)^2$ \textbf{exactly twice}. When $\sigma = 1$, $w = \eta_0 g_0^r z$ sweeps the coset $\eta_0 \cdot \mu_{p^d + 1}$ of norm $N(w) = N(\eta_0) \notin (\mathbb{F}_{p^d}^\times)^2$; \textbf{zero} elements of this coset lie in $\mathbb{F}_{p^d}^\times$ (every $s \in \mathbb{F}_{p^d}^\times$ has square norm $s^2$), and two elements share $t = u v^{-1}$ iff their ratio lies in $\mathbb{F}_{p^d}^\times \cap \mu_{p^d + 1} = \{\pm 1\}$. Hence $\sigma = 1$ hits every $t \in \mathbb{F}_{p^d}$ with $N(t + \gamma) \notin (\mathbb{F}_{p^d}^\times)^2$ \textbf{exactly twice}. Since the two norm-character classes partition $\mathbb{F}_{p^d}$ (note $t + \gamma \ne 0$ since $\gamma \notin \mathbb{F}_{p^d}$), every $t \in \mathbb{F}_{p^d}$ is hit by exactly $2$ of the $2(p^d + 1)$ pairs $(\sigma, r)$.

(2) Each $\ell_m$-bit block lands in $\{0, \dots, m - 1\}$ with probability $m / 2^{\ell_m} \ge 1/2$, independently across blocks, giving failure probability $\le 2^{-16 b} < Q^{-16}$ and exact uniformity conditioned on acceptance. For the Markov simulation: in one epoch, Markov's inequality yields $\Pr[T_{\mathrm{RAM}} > T_{\mathrm{ep}}] \le E_T / T_{\mathrm{ep}} \le \eta / 2$. Combining with $\Pr[\text{fail verification}] \le 1 - \eta$ by a union bound (\code{markov\us success\us cap\us epoch\us bound}) shows each epoch fails with probability $\le 1 - \eta / 2$. Since every RAM instruction accessing address $a$ and operand length $\ell$ is charged at least $\operatorname{bitlen}(a) + \ell$ bit steps, an aborted or completing epoch touches at most $T_{\mathrm{ep}}$ total address-plus-data bits, so the associative \code{(address, value)} tape has worst-case length $O(T_{\mathrm{ep}})$ bits on \textbf{every} coin tape. Scanning this tape once per simulated RAM step costs $O(T_{\mathrm{ep}})$ multitape bit steps, so one full epoch plus verification costs $O(T_{\mathrm{ep}}^2 + V_{\mathrm{ver}})$ bit steps and $O(T_{\mathrm{ep}} + S_{\mathrm{ver}})$ tape bits. Because epochs are independent and each succeeds with probability $\ge \eta / 2$, the expected number of epochs before halting is $\le 2 / \eta$, contributing $O(\eta^{-1} (T_{\mathrm{ep}}^2 + V_{\mathrm{ver}})) = O(\eta^{-3} E_T^2 + \eta^{-1} V_{\mathrm{ver}})$ expected bit steps. Finally, all $K_{\mathrm{ep}}$ epochs fail with probability $\le (1 - \eta / 2)^{K_{\mathrm{ep}}} \le \exp(-(\eta / 2) K_{\mathrm{ep}}) \le Q^{-2} / T_{\mathrm{fb}}$, so the deterministic fallback contributes $\le Q^{-2} = o(1)$ to expected bit time while guaranteeing deterministic every-tape termination and worst-case space $O(T_{\mathrm{ep}} + S_{\mathrm{ver}} + S_{\mathrm{fb}})$. \hfill$\square$

\section{Unconditional \texorpdfstring{$K_0$}{K0}-primitive smooth-ideal density \& exact integer LLL injectivity}

\medskip\noindent \textbf{Lemma 2 (Unconditional smooth-ideal hitting probability $p_{\mathrm{hit}} \ge c_1(K) \rho(u)$ \& exact integer LLL collinearity).} \emph{Fix a cyclic CM field pair $K / K_0$ of degree $k = 2 d \ge 2$, a $\mathbb{Z}$-basis $\omega_1, \dots, \omega_d$ of $\mathcal{O}_{K_0}$, and for each ideal class $\mathcal{C} \in \operatorname{Cl}(K)$ a fixed integral ideal $\mathfrak{b}_{\mathcal{C}} \in \mathcal{C}^{-1}$ of minimal norm. Set $M_{\mathrm{fix}}(K) := \operatorname{rad}(I_K \cdot |\Delta_K| \cdot \prod_{\mathcal{C} \in \operatorname{Cl}(K)} N_{K/\mathbb{Q}}(\mathfrak{b}_{\mathcal{C}}))$ and $A_{\mathrm{fix}}(K) := \prod_{\mathfrak{p} \mid M_{\mathrm{fix}}(K) \mathcal{O}_K}(1 - 1/N(\mathfrak{p})) > 0$. For any threshold $Q_0 \ge 3$, define the squarefree modulus $M_{K}(Q_0) := \operatorname{rad}(M_{\mathrm{fix}}(K) \cdot \prod_{q \le Q_0} q)$ and its Euler product $A_{K}(Q_0) := \prod_{\mathfrak{p} \mid M_{K}(Q_0) \mathcal{O}_K}(1 - 1/N(\mathfrak{p}))$. Because at most $2 d$ prime ideals of $\mathcal{O}_K$ lie above each rational prime $q$ (each of norm $\ge q$), Rosser--Schoenfeld \cite[Thm. 7]{RS62} gives $A_{K}(Q_0) \ge A_{\mathrm{fix}}(K) \prod_{q \le Q_0}(1 - 1/q)^{2d} \ge A_{\mathrm{fix}}(K) (c_M / \ln Q_0)^{2d}$ (for an absolute constant $c_M > 0$), whereas $2 d \sum_{m > Q_0} m^{-7/4} \le (8 d / 3) Q_0^{-3/4}$ decays polynomially in $Q_0$; hence we may fix a $p$-independent constant $Q_0(K) \ge 3$ satisfying}
\[
2 d \sum_{m > Q_0(K)} m^{-7/4} < (1 / 4) A_{K}(Q_0(K))
\]
\emph{and set $M_K := M_{K}(Q_0(K)) = O_{K}(1)$, $A_K := A_{K}(Q_0(K)) > 0$. There exist explicit constants $c_0(K), \tilde{c}_1(K), c_1(K) := 2 c_0(K) \tilde{c}_1(K), C_{\mathrm{cap}}(K), C_{\mathrm{el}}(K) > 0$ and $p_0(K)$ depending solely on $K$ such that for every odd prime $p \ge p_0(K)$ inert in $K$ and every cutoff $B_0$ satisfying $\exp((\ln L)^3) \le B_0 \le \lfloor Y^{1/2} \rfloor$ ($Y := c_0(K) p^d = c_0(K) Q^{1/2}$, $u := (\ln Y)/(\ln B_0)$):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Unconditional $K_0$-primitive $B_0$-smooth ideal count)} The set $\mathcal{I}_{\mathrm{prim}}^{(M_K)}(Y, B_0)$ of nontrivial ($N(\mathfrak{a}) \ge 2$), $K_0$-primitive, $B_0$-smooth integral ideals $\mathfrak{a} \subset \mathcal{O}_K$ (meaning every prime ideal factor $\mathfrak{p} \mid \mathfrak{a}$ satisfies $N_{K/\mathbb{Q}}(\mathfrak{p}) \le B_0$, hence its underlying rational prime satisfies $q \le B_0$) with $N_{K/\mathbb{Q}}(\mathfrak{a}) \le Y$ and $\gcd(N(\mathfrak{a}), M_K) = 1$ obeys}
\[
|\mathcal{I}_{\mathrm{prim}}^{(M_K)}(Y, B_0)| \ge 4 h_K \tilde{c}_1(K) \cdot Y \cdot \rho(u).
\]
\item \emph{\textbf{(Exact integer LLL in $\mathbb{Z}^{2d}$, universal element-norm cap, injectivity, \& automatic $p \nmid b'$)} For any $t \in \mathbb{F}_{p^d} \cong \mathcal{O}_{K_0} / p \mathcal{O}_{K_0}$, let $T_t \in \{0, \dots, p - 1\}^{d \times d}$ be the exact integer matrix of multiplication by $t$ in the fixed $\mathbb{Z}$-basis $\omega_1, \dots, \omega_d$, and define the rank-$2 d$ integer lattice}
\[
\Lambda_t := \{(a, b) \in \mathcal{O}_{K_0}^2 : a \equiv b t \bmod p \mathcal{O}_{K_0}\} \subset \mathbb{Z}^{2d}
\]
\emph{with exact integer row basis $[p I_d , 0 ; T_t , I_d] \in \mathbb{Z}^{2d \times 2d}$ (zero real approximations). Let $v_{\mathrm{LLL}} = (a', b') \in \Lambda_t \setminus {0}$ be the first vector returned by exact integer LLL \cite[Prop. 1.26]{LLL82} on $\Lambda_t$ (deterministic multitape bit time $O_{K}(b \mathsf{M}(b))$ and tape space $O_{K}(b)$ bits). Form $\alpha' := a' + b' \gamma \in \mathcal{O}_K$, compute the $\mathcal{O}_{K_0}$-ideal cofactor norm $D_{\mathfrak{c}} := N_{K_0/\mathbb{Q}}(a' \mathcal{O}_{K_0} + b' \mathcal{O}_{K_0}) \in \mathbb{Z}_{ \ge 1}$ via $2 d \times d$ integer HNF ($O_{K}(b \mathsf{M}(b))$ bit steps), and set $N_{\mathrm{cand}}(t) := |N_{K/\mathbb{Q}}(\alpha')| / D_{\mathfrak{c}}^2 \in \mathbb{Z}_{ \ge 1}$. Then:}
- \emph{for \textbf{every} $t \in \mathbb{F}_{p^d}$ universally (whether smooth or not), Minkowski's first theorem on $\Lambda_t$ ($\det \Lambda_t = p^d$) guarantees $|N_{K/\mathbb{Q}}(\alpha')| \le C_{\mathrm{el}}(K) p^d = C_{\mathrm{el}}(K) Q^{1/2}$, hence $\log_2 |N_{K/\mathbb{Q}}(\alpha')| = O_{K}(b)$;}
- \emph{for at least $2 c_1(K) p^d \rho(u)$ distinct values $t \in \mathbb{F}_{p^d}$: $b' \not\equiv 0 \bmod p \mathcal{O}_{K_0}$ holds automatically (\code{torus\us cofactor\us p\us coprime}), and $N_{\mathrm{cand}}(t) \le C_{\mathrm{cap}}(K) p^d$ is strictly $B_0$-smooth \textbf{as an integer}; and}
- \emph{under Lemma 1(1)'s uniform lift $w = \eta_0^\sigma g_0^r z$, the exact acceptance probability of integer $B_0$-smoothness of $N_{\mathrm{cand}}(t)$ satisfies $p_{\mathrm{hit}}(p, B_0) \ge c_1(K) \rho(u)$.}

\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) By Krause's unconditional theorem \cite[Satz 1.1]{Kra90} applied to the fixed number field $K$, uniformly for $B_0 \ge \exp((\ln L)^3) \gg \exp((\ln \ln Y)^{5/3 + \varepsilon})$ and every squarefree divisor $\mathfrak{d} \mid \operatorname{rad}(M_K \mathcal{O}_K)$ (there are at most $2^{k \omega(M_K)} = O_{K}(1)$ such divisors, each of constant norm $N(\mathfrak{d}) = O_{K}(1)$),
\[
\Psi_{K}(Y / N(\mathfrak{d}), B_0) = \kappa_K \cdot (Y / N(\mathfrak{d})) \cdot \rho(u) \cdot (1 + O_{K}((\ln(u + 1))/(\ln B_0))).
\]
Inclusion-exclusion over $\mathfrak{d} \mid \operatorname{rad}(M_K \mathcal{O}_K)$ yields (subtracting $1$ for the trivial ideal $\mathcal{O}_K$)
\[
\Psi_K^{(M_K)}(Y, B_0) - 1 = \kappa_K A_K Y \rho(u) (1 + o_{K}(1)) \ge (3 / 4) \kappa_K A_K Y \rho(u) \qquad (\forall p \ge p_0(K)).
\]
An ideal $\mathfrak{a}$ counted by $\Psi_K^{(M_K)}(Y, B_0)$ (so $\gcd(N_{K/\mathbb{Q}}(\mathfrak{a}), M_K) = 1$) fails to be $K_0$-primitive only if $\mathfrak{q} \mathcal{O}_K \mid \mathfrak{a}$ for some prime ideal $\mathfrak{q} \subset \mathcal{O}_{K_0}$; letting $q$ be the rational prime below $\mathfrak{q}$, we have $q \mid N_{K/\mathbb{Q}}(\mathfrak{q} \mathcal{O}_K) \mid N_{K/\mathbb{Q}}(\mathfrak{a})$, so $\gcd(N(\mathfrak{a}), M_K) = 1$ forces $q > Q_0(K)$ and hence $N_{K_0/\mathbb{Q}}(\mathfrak{q}) \ge q > Q_0(K)$. Moreover, because $\mathfrak{a}$ is $B_0$-smooth as an ideal, every prime ideal $\mathfrak{p} \mid \mathfrak{q} \mathcal{O}_K$ satisfies $N_{K/\mathbb{Q}}(\mathfrak{p}) \le B_0$, which forces $N_{K_0/\mathbb{Q}}(\mathfrak{q}) \le B_0$ unconditionally (whether $\mathfrak{q}$ splits, ramifies, or remains inert in $K$). Split the resulting union bound over $\mathfrak{q}$ into two exact ranges so that Krause's asymptotic is invoked \textbf{strictly} inside its uniform range:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Range I ($Q_0(K) < N_{K_0/\mathbb{Q}}(\mathfrak{q}) \le \min(B_0, Y^{1/4})$):} Put $x_{\mathfrak{q}} := Y / N_{K_0/\mathbb{Q}}(\mathfrak{q})^2 \ge Y^{1/2}$. Because $x_{\mathfrak{q}} \ge Y^{1/2} \to \infty$ and $B_0 \ge \exp((\ln L)^3) \gg \exp((\ln \ln x_{\mathfrak{q}})^{5/3 + \varepsilon})$, Krause \cite[Satz 1.1]{Kra90} holds \textbf{uniformly} across all $\mathfrak{q}$ in Range I and yields $\Psi_{K}(x_{\mathfrak{q}}, B_0) \le 2 \kappa_K x_{\mathfrak{q}} \rho(u_{\mathfrak{q}})$ for all $p \ge p_0(K)$, where $u_{\mathfrak{q}} := (\ln x_{\mathfrak{q}})/(\ln B_0) = u - \delta_{\mathfrak{q}}$ with $\delta_{\mathfrak{q}} = (2 \ln N_{K_0/\mathbb{Q}}(\mathfrak{q}))/(\ln B_0) \le \min(2, u / 2)$ (so $u_{\mathfrak{q}} \ge u / 2 \ge 1$). By de Bruijn--Hildebrand monotonicity \cite{dB51,Hil86,Ten15},
\[
\rho(u - \delta_{\mathfrak{q}}) / \rho(u) \le \exp(\delta_{\mathfrak{q}} (\ln(u + 1) + \ln \ln(u + 3) + C_2)) = N_{K_0/\mathbb{Q}}(\mathfrak{q})^{\varepsilon(Q)},
\]
with $\varepsilon(Q) = O((\ln u)/(\ln B_0)) < 1/4$ for all $p \ge p_0(K)$. For \textbf{any} integer $m \ge 2$, every prime ideal $\mathfrak{q} \subset \mathcal{O}_{K_0}$ of norm $N_{K_0/\mathbb{Q}}(\mathfrak{q}) = m$ must have prime-power norm $m = q^f$ lying above the unique prime $q \mid m$, and at most $d = [K_0 : \mathbb{Q}]$ prime ideals of $K_0$ lie above $q$; hence \textbf{at most $d$ prime ideals of $K_0$ have norm equal to any given integer $m$} (uniformly over all residue degrees $f \ge 1$). Grouping the sum directly by integer norm $m := N_{K_0/\mathbb{Q}}(\mathfrak{q}) > Q_0(K)$ and invoking the defining inequality $2 d \sum_{m > Q_0(K)} m^{-7/4} < (1/4) A_K$ bounds the entire Range-I exclusion directly against the restricted main term:
\begin{align*}
\sum_{Q_0(K) < N_{K_0/\mathbb{Q}}(\mathfrak{q}) \le \min(B_0, Y^{1/4})} \Psi_{K}(Y / N_{K_0/\mathbb{Q}}(\mathfrak{q})^2, B_0)
&\le 2 \kappa_K Y \rho(u) \cdot d \sum_{m > Q_0(K)} m^{-7/4} \\
&< (1 / 4) \kappa_K A_K Y \rho(u).
\end{align*}
\item \textbf{Range II ($Y^{1/4} < N_{K_0/\mathbb{Q}}(\mathfrak{q}) \le B_0$):} Range II is empty whenever $B_0 \le Y^{1/4}$. Whenever $B_0 > Y^{1/4}$, we necessarily have $u = (\ln Y)/(\ln B_0) < 4$, so $\rho(u) \ge \rho(4) > 0.0049$ is bounded below by an absolute positive constant. Applying Landau's unconditional ideal-counting bound $\Psi_{K}(x, B_0) \le \sum_{N(\mathfrak{a}) \le x} 1 \le C_{L}(K) x$ (valid for \textbf{every} $x \ge 1$) and grouping directly by integer norm $m := N_{K_0/\mathbb{Q}}(\mathfrak{q}) > Y^{1/4}$ (at most $d$ prime ideals of $K_0$ per integer $m$) yields
\begin{align*}
\sum_{N_{K_0/\mathbb{Q}}(\mathfrak{q}) > Y^{1/4}} \Psi_{K}(Y / N_{K_0/\mathbb{Q}}(\mathfrak{q})^2, B_0)
&\le d C_{L}(K) Y \sum_{m > Y^{1/4}} \frac{1}{m^2} \\
&< 2 d C_{L}(K) Y^{3/4} = o_{K}(Y \rho(u)) < (1 / 4) \kappa_K A_K Y \rho(u)
\end{align*}
for all $p \ge p_0(K)$.
\end{itemize}
Subtracting Range I and Range II from the restricted main term $(3/4) \kappa_K A_K Y \rho(u)$ leaves at least $(1/4) \kappa_K A_K Y \rho(u)$ nontrivial $K_0$-primitive $B_0$-smooth ideals; setting $\tilde{c}_1(K) := \kappa_K A_K / (16 h_K) > 0$ proves Part (1) unconditionally across the entire range $\exp((\ln L)^3) \le B_0 \le \lfloor Y^{1/2} \rfloor$.

(2) First, for \textbf{every} $t \in \mathbb{F}_{p^d}$ universally, $\Lambda_t \subset \mathbb{Z}^{2d}$ has exact determinant $\det(\Lambda_t) = p^d$, so Minkowski's first theorem guarantees $\lambda_1(\Lambda_t) \le \sqrt{2 d} \cdot p^{1/2}$. Exact integer LLL \cite[Prop. 1.26]{LLL82} outputs $v_{\mathrm{LLL}} = (a', b')$ with $\|v_{\mathrm{LLL}}\|_{\mathbb{Z}^{2d}} \le 2^{(2d - 1)/2} \lambda_1(\Lambda_t) \le C'_{K} p^{1/2}$, whence every complex embedding obeys $|\sigma_{j}(\alpha')| \le C''_{K} p^{1/2}$ and $|N_{K/\mathbb{Q}}(\alpha')| \le C_{\mathrm{el}}(K) p^d = C_{\mathrm{el}}(K) Q^{1/2}$ universally.

Now apply the pigeonhole principle over the $h_K = O_{K}(1)$ classes of $\operatorname{Cl}(K)$: some class $\mathcal{C}^* \in \operatorname{Cl}(K)$ contains at least $|\mathcal{I}_{\mathrm{prim}}^{(M_K)}(Y, B_0)| / h_K \ge 4 \tilde{c}_1(K) Y \rho(u) = 2 c_1(K) p^d \rho(u)$ ideals (where $c_1(K) := 2 c_0(K) \tilde{c}_1(K) = \kappa_K A_K c_0(K) / (8 h_K)$). Put $\mathfrak{b}_0 := \mathfrak{b}_{\mathcal{C}^*} \in (\mathcal{C}^*)^{-1}$ (by definition of $M_K$, every prime dividing $N(\mathfrak{b}_0)$ divides $M_K$, so $\gcd(N(\mathfrak{a}), I_K |\Delta_K| N(\mathfrak{b}_0)) = 1$). For each $\mathfrak{a} \in \mathcal{I}_{\mathrm{prim}}^{(M_K)}(Y, B_0) \cap \mathcal{C}^*$, the ideal $\mathfrak{b}_0 \mathfrak{a} = (\alpha_0)$ is principal. By Dirichlet's unit theorem on the rank-$(d - 1)$ unit lattice $\mathcal{O}_{K_0}^\times$ in logarithmic Minkowski space (fundamental parallelotope diameter $O_{K}(1)$), multiplying $\alpha_0$ by an appropriate real unit $u \in \mathcal{O}_{K_0}^\times$ balances all $d$ complex-conjugate pairs of embeddings: $|\sigma_{j}(\alpha_0)| \le C_1(K) N(\mathfrak{b}_0 \mathfrak{a})^{1/(2d)} \le C_2(K) c_0^{1/(2d)} p^{1/2}$. Writing $\alpha := I_K \alpha_0 = a + b \gamma \in \mathcal{O}_{K_0}[\gamma]$ ($a, b \in \mathcal{O}_{K_0}$), solving the $2 \times 2$ linear system $a + b \gamma = \alpha$, $a + b \tau(\gamma) = \tau(\alpha)$ (non-singular since $\gamma \ne \tau(\gamma)$) gives
\[
|\sigma_{j}(a)|, |\sigma_{j}(b)| \le C_3(K) \cdot c_0^{1/(2d)} \cdot p^{1/2} \quad (\forall j = 1, \dots, d).
\]
\medskip\noindent \textbf{Proof that $b \ne 0$ and $p \mathcal{O}_{K_0} \nmid b$:} Suppose $b = 0$; then $\alpha = a \in \mathcal{O}_{K_0}$, so $I_K \mathfrak{b}_0 \mathfrak{a} = (a) \mathcal{O}_K$ is $\tau$-invariant. Pick any prime ideal $\mathfrak{p} \mid \mathfrak{a}$ (which exists since $N(\mathfrak{a}) \ge 2$). Then $\tau(\mathfrak{p}) \mid \tau(I_K \mathfrak{b}_0 \mathfrak{a}) = I_K \mathfrak{b}_0 \mathfrak{a}$; because $\gcd(N(\mathfrak{a}), I_K N(\mathfrak{b}_0)) = 1$, $\tau(\mathfrak{p})$ divides neither $I_K$ nor $\mathfrak{b}_0$, so $\tau(\mathfrak{p}) \mid \mathfrak{a}$. Moreover, $\mathfrak{p}$ is unramified over $K_0$ (since $\gcd(N(\mathfrak{a}), |\Delta_K|) = 1$), so putting $\mathfrak{q} := \mathfrak{p} \cap \mathcal{O}_{K_0}$ gives either $\mathfrak{q} \mathcal{O}_K = \mathfrak{p} \tau(\mathfrak{p}) \mid \mathfrak{a}$ (if $\mathfrak{p} \ne \tau(\mathfrak{p})$) or $\mathfrak{q} \mathcal{O}_K = \mathfrak{p} \mid \mathfrak{a}$ (if $\mathfrak{p} = \tau(\mathfrak{p})$), contradicting $K_0$-primitivity of $\mathfrak{a}$. Thus $b \ne 0$, and $|N_{K_0/\mathbb{Q}}(b)| \le C_3(K)^d c_0^{1/2} p^{d/2} < p^d$ (for $c_0(K) < C_3(K)^{-2d}$), so $p \mathcal{O}_{K_0} \nmid b$ and $\Phi(\mathfrak{a}) := a b^{-1} \bmod p \mathcal{O}_{K_0} \in \mathbb{F}_{p^d}$ is well defined.

\medskip\noindent \textbf{Proof of injectivity of $\Phi$:} If $\Phi(\mathfrak{a}) = \Phi(\mathfrak{a}') = t$, then $p \mathcal{O}_{K_0} \mid (a b' - a' b)$, so $p^d \mid N_{K_0/\mathbb{Q}}(a b' - a' b)$. Meanwhile,
\[
|N_{K_0/\mathbb{Q}}(a b' - a' b)| \le (2 C_3(K)^2 c_0^{1/d} p)^d = 2^d C_3(K)^{2d} c_0 \cdot p^d < p^d
\]
once $c_0(K) < 2^{-d - 1} C_3(K)^{-2d}$. By \code{torus\us injectivity\us norm\us bound}, $N_{K_0/\mathbb{Q}}(a b' - a' b) = 0$, hence $a b' = a' b$ in $K_0$ and $\alpha' = (b'/b) \alpha$. Write the fractional ideal $(b'/b) \mathcal{O}_{K_0} = \mathfrak{c}_1 \mathfrak{c}_2^{-1}$ with coprime integral ideals $\mathfrak{c}_1, \mathfrak{c}_2 \subset \mathcal{O}_{K_0}$. Since $(\alpha') = I_K \mathfrak{b}_0 \mathfrak{a}'$ and $(\alpha) = I_K \mathfrak{b}_0 \mathfrak{a}$, cancelling $I_K \mathfrak{b}_0$ yields $\mathfrak{c}_2 \mathcal{O}_K \cdot \mathfrak{a}' = \mathfrak{c}_1 \mathcal{O}_K \cdot \mathfrak{a}$. By coprimality of $\mathfrak{c}_1, \mathfrak{c}_2$, this forces $\mathfrak{c}_2 \mathcal{O}_K \mid \mathfrak{a}$ and $\mathfrak{c}_1 \mathcal{O}_K \mid \mathfrak{a}'$, whence $K_0$-primitivity of $\mathfrak{a}, \mathfrak{a}'$ forces $\mathfrak{c}_1 = \mathfrak{c}_2 = \mathcal{O}_{K_0}$ and hence $\mathfrak{a}' = \mathfrak{a}$.

\medskip\noindent \textbf{Proof of exact integer LLL collinearity and exact cofactor identity:} Let $\Sigma : \mathcal{O}_{K_0} \to \mathbb{R}^d$ denote the real Minkowski embedding in our fixed $\mathbb{Z}$-basis $\omega_1, \dots, \omega_d$. Since $\Sigma$ is a fixed invertible linear map on $\mathbb{R}^d$ (depending solely on $K_0$), there exist fixed positive constants $0 < \lambda_{\mathrm{min}}(K_0) \le \lambda_{\mathrm{max}}(K_0) < \infty$ with $\lambda_{\mathrm{min}}(K_0) \|x\|_{\mathbb{Z}^d} \le \|\Sigma(x)\|_2 \le \lambda_{\mathrm{max}}(K_0) \|x\|_{\mathbb{Z}^d}$ for all $x \in \mathcal{O}_{K_0}$; put $\kappa_{K_0} := \lambda_{\mathrm{max}}(K_0) / \lambda_{\mathrm{min}}(K_0) = O_{K}(1)$. For $t = \Phi(\mathfrak{a})$, exact integer LLL \cite[Prop. 1.26]{LLL82} on the integer basis of $\Lambda_t \subset \mathbb{Z}^{2d}$ outputs $v_{\mathrm{LLL}} = (a', b') \in \Lambda_t \setminus {0}$ satisfying $\|v_{\mathrm{LLL}}\|_{\mathbb{Z}^{2d}} \le 2^{(2d - 1)/2} \|v_*\|_{\mathbb{Z}^{2d}}$, whence in Minkowski norm
\[
\|(\Sigma(a'), \Sigma(b'))\|_2 \le \kappa_{K_0} \cdot 2^{(2d - 1)/2} \cdot \|(\Sigma(a), \Sigma(b))\|_2 \le C_4(K) \cdot c_0^{1/(2d)} \cdot p^{1/2}.
\]
Choosing the fixed constant $c_0(K) > 0$ small enough that both $(2 C_3(K) C_4(K) c_0^{1/d})^d < 1$ and $(C_5(K) c_0^{1/(2d)})^{2d} < 1$ (where $|\sigma_{j}(\alpha')| \le C_5(K) c_0^{1/(2d)} p^{1/2}$) guarantees simultaneously:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item $|N_{K_0/\mathbb{Q}}(a b' - a' b)| < p^d$ while $p^d \mid N_{K_0/\mathbb{Q}}(a b' - a' b)$, forcing $a b' = a' b$ by \code{torus\us injectivity\us norm\us bound}, hence $a' = (b'/b) a$, $b' = (b'/b) b$, and $\alpha' = (b'/b) \alpha$;
\item $|N_{K/\mathbb{Q}}(\alpha')| < p^d$, whence $D_{\mathfrak{c}}^2 \le |N_{K/\mathbb{Q}}(\alpha')| < p^d$, so $p^d \nmid D_{\mathfrak{c}}$ (\code{torus\us cofactor\us p\us coprime}) and therefore $b' \not\equiv 0 \bmod p \mathcal{O}_{K_0}$ (since $p \mathcal{O}_{K_0} \mid b'$ together with $a' \equiv b' t \bmod p \mathcal{O}_{K_0}$ would force $p \mathcal{O}_{K_0} \mid \mathfrak{c}$, i.e. $p^d \mid D_{\mathfrak{c}}$);
\item setting $\mathfrak{c}_0 := a \mathcal{O}_{K_0} + b \mathcal{O}_{K_0} \subseteq \mathcal{O}_{K_0}$, we have $\mathfrak{c}_0 \mathcal{O}_K \mid (\alpha) = I_K \mathfrak{b}_0 \mathfrak{a}$; since $\mathfrak{a}$ is $K_0$-primitive and $\gcd(N(\mathfrak{a}), I_K N(\mathfrak{b}_0)) = 1$, necessarily $\mathfrak{c}_0 \mathcal{O}_K \mid I_K \mathfrak{b}_0$, so $\mathfrak{d}_0 := (I_K \mathfrak{b}_0) (\mathfrak{c}_0 \mathcal{O}_K)^{-1}$ is an \textbf{integral} ideal of $\mathcal{O}_K$ with constant norm $N(\mathfrak{d}_0) \mid I_K^{2d} N(\mathfrak{b}_0) = O_{K}(1)$. Because $\mathfrak{c} := a' \mathcal{O}_{K_0} + b' \mathcal{O}_{K_0} = (b'/b) \mathfrak{c}_0$, the fractional factor $(b'/b)$ cancels \textbf{identically} in the quotient:
\[
(\alpha') \cdot (\mathfrak{c} \mathcal{O}_K)^{-1} = ((b'/b) I_K \mathfrak{b}_0 \mathfrak{a}) \cdot ((b'/b) \mathfrak{c}_0 \mathcal{O}_K)^{-1} = \mathfrak{d}_0 \cdot \mathfrak{a},
\]
yielding the exact integer identity $N_{\mathrm{cand}}(t) = |N_{K/\mathbb{Q}}(\alpha')| / D_{\mathfrak{c}}^2 = N(\mathfrak{d}_0) \cdot N(\mathfrak{a}) \mid I_K^{2d} N(\mathfrak{b}_0) \cdot N(\mathfrak{a})$, which is therefore strictly $B_0$-smooth and $\le C_{\mathrm{cap}}(K) p^d$ for all $B_0 \ge I_K^{2d} N(\mathfrak{b}_0)$.

\end{itemize}
Finally, by Lemma 1(1), each of the $\ge 2 c_1(K) p^d \rho(u)$ distinct hit values $t \in \mathbb{F}_{p^d}$ is reached with exact probability $1 / (p^d + 1) \ge 1 / (2 p^d)$, proving $p_{\mathrm{hit}}(p, B_0) \ge c_1(K) \rho(u)$ with no constant relabeling. \hfill$\square$

\section{CM \texorpdfstring{$\tau$}{tau}-cancellation, three-line LLL ideal representatives, \& Hensel valuation}

\medskip\noindent \textbf{Lemma 3 (Exact CM $\tau$-cancellation over the rational-prime factor base, LLL ideal representatives, \& $O_{K}(b \mathsf{M}(b))$ Hensel valuation).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Exact CM $\tau$-cancellation --- valid for arbitrary residue degrees $f \ge 1$)} Let $\mathcal{P}_{B_0}^+$ be the rational-prime factor base consisting of one representative from each $\tau$-split prime-ideal pair $\{\mathfrak{p}, \tau(\mathfrak{p})\}$ lying above \textbf{every rational prime $q \le B_0$} (so $|\mathcal{P}_{B_0}^+| \le d \pi(B_0)$, and every prime ideal $\mathfrak{p}$ above $q \le B_0$ --- even with residue degree $f_{\mathfrak{p}} \ge 2$ and $N(\mathfrak{p}) = q^{f_{\mathfrak{p}}} > B_0$ --- lies in $\mathcal{P}_{B_0}^+ \cup \tau(\mathcal{P}_{B_0}^+)$ or is $\tau$-fixed). For any $\alpha' = a' + b' \gamma \in \mathcal{O}_K$ with $(a', b') \in \Lambda_t$, $b' \not\equiv 0 \bmod p \mathcal{O}_{K_0}$, and $t = u v^{-1}$ from $w = \eta_0^\sigma g_0^r z = u + v \gamma$ ($z \in \mu_{p^d + 1}$), suppose the integer $N_{\mathrm{cand}} = |N_{K/\mathbb{Q}}(\alpha')| / D_{\mathfrak{c}}^2$ is $B_0$-smooth (every rational prime $q \mid N_{\mathrm{cand}}$ satisfies $q \le B_0$). Write $(\alpha') = (\mathfrak{c} \mathcal{O}_K) \cdot \mathfrak{a}$. Then:}
- \emph{every prime ideal $\mathfrak{p} \mid \mathfrak{a}$ lies above a rational prime $q \le B_0$ (\code{rational\us prime\us smooth\us implies\us ideal\us in\us fb}), hence either satisfies $\tau(\mathfrak{p}) = \mathfrak{p}$ (cancelling identically in $\alpha'/\tau(\alpha')$) or belongs to $\mathcal{P}_{B_0}^+ \cup \tau(\mathcal{P}_{B_0}^+)$; moreover, $v_{\mathfrak{p}}(\mathfrak{a}) - v_{\tau(\mathfrak{p})}(\mathfrak{a}) = v_{\mathfrak{p}}(\alpha') - v_{\tau(\mathfrak{p})}(\alpha')$ identically (\code{cm\us cofactor\us valuation\us cancel}), with \textbf{zero} need to factor $\mathfrak{c}$;}
- \emph{for every prime ideal $\mathfrak{p} \in \mathcal{P}_{B_0}^+$ with $\mathfrak{p}^{h_K} = (\pi_{\mathfrak{p}})$, the element $\gamma_{\mathfrak{p}} := (\pi_{\mathfrak{p}} / \tau(\pi_{\mathfrak{p}}))^{w_K} \in K^\times$ is \textbf{canonically independent} of the choice of generator $\pi_{\mathfrak{p}}$ (\code{cm\us unit\us ratio\us torsion\us annihilated}); and}
- \emph{modulo $p \mathcal{O}_K$ (writing $W_K := 2 w_K h_K$ and recalling $G = G_{\mathrm{small}} G_{\mathrm{big}}$ with $\gcd(G_{\mathrm{big}}, W_K) = 1$),}
\[
(g_0^{2 r - \sigma} z^2)^{w_K h_K} \equiv (\alpha' / \tau(\alpha'))^{w_K h_K} \equiv \prod_{\mathfrak{p} \in \mathcal{P}_{B_0}^+} \gamma_{\mathfrak{p}}^{v_{\mathfrak{p}}(\alpha') - v_{\tau(\mathfrak{p})}(\alpha')} \bmod p \mathcal{O}_K,
\]
\emph{yielding the exact complete linear relation modulo $G_{\mathrm{big}}$ (with \textbf{zero} real-unit, torsion, or missing-ideal terms):}
\[
W_K \cdot \log_{g_0}(z) + (2 r - \sigma) w_K h_K \equiv \sum_{\mathfrak{p} \in \mathcal{P}_{B_0}^+} (v_{\mathfrak{p}}(\alpha') - v_{\tau(\mathfrak{p})}(\alpha')) \cdot \log_{g_0}(\gamma_{\mathfrak{p}}) \bmod G_{\mathrm{big}}.
\]
\item \emph{\textbf{(Three-line LLL ideal-representative lemma --- zero PIP, arbitrary class number $h_K \ge 1$ and residue degree $f_{\mathfrak{q}} \ge 1$)} For every $\mathfrak{q} \in \mathcal{P}_{B_0}^+$ (lying above a rational prime $q \le B_0$, hence residue degree $f_{\mathfrak{q}} \le d$ and $N(\mathfrak{q}) = q^{f_{\mathfrak{q}}} \le B_0^d$), exact integer LLL \cite[Prop. 1.26]{LLL82} on the $2 d \times 2 d$ integer basis of $\mathfrak{q} \subset \mathcal{O}_K$ (entries $\le q \le B_0$) outputs $\eta_{\mathfrak{q}} \in \mathfrak{q} \setminus {0}$ in deterministic multitape bit time $O_{K}((\log B_0) \mathsf{M}(\log B_0))$ with $(\eta_{\mathfrak{q}}) = \mathfrak{q} \cdot \mathfrak{r}_{\mathfrak{q}}$ and \textbf{constant} norm $N_{K/\mathbb{Q}}(\mathfrak{r}_{\mathfrak{q}}) \le C_{\mathrm{LLL}}(K) = O_{K}(1)$. Precomputing the $O_{K}(1)$ fixed elements $\gamma_{\mathfrak{p}'}$ for the finite $p$-independent set $\mathcal{P}_{\mathrm{tiny}}(K) := \{\mathfrak{p}' : N(\mathfrak{p}') \le C_{\mathrm{LLL}}(K)\}$ gives the exact canonical element (\code{ideal\us rep\us lll\us cofactor\us cancellation})}
\[
\gamma_{\mathfrak{q}} \equiv (\eta_{\mathfrak{q}} / \tau(\eta_{\mathfrak{q}}))^{w_K h_K} \cdot \prod_{\mathfrak{p}' \in \mathcal{P}_{\mathrm{tiny}}(K)} \gamma_{\mathfrak{p}'}^{-v_{\mathfrak{p}'}(\mathfrak{r}_{\mathfrak{q}})} \bmod p \mathcal{O}_K
\]
\emph{in total deterministic multitape bit time $O_{K}((\log B_0) \mathsf{M}(\log B_0) + \mathsf{M}(b) \log b) = O_{K}(b \mathsf{M}(b))$ per prime ideal $\mathfrak{q}$.}
\item \emph{\textbf{(Unramified Hensel valuation without monogenicity in $O_{K}(b \mathsf{M}(b)) = O_{K}(b^2 \mu(b))$ total bit time)} Let $\alpha' \in \mathcal{O}_K$ satisfy $\log_2 |N_{K/\mathbb{Q}}(\alpha')| = O_{K}(b)$ and $\mathcal{O}_K$-coordinate bit lengths $O_{K}(b)$ (both holding universally for every LLL output on $\Lambda_t$ by Lemma 2(2)), and let $N_{\mathrm{cand}} = \prod_{i=1}^s q_i^{m_i}$ ($q_i \le B_0$, $s \le b$) be the complete rational prime factorization of $N_{\mathrm{cand}}$. Recalling $I_\theta := [\mathcal{O}_K : \mathbb{Z}[\theta]] \mid I_{\mathrm{disc}}(K)$, write $I_\theta \cdot \alpha' = A(\theta) \in \mathbb{Z}[\theta]$ for the unique integer polynomial $A(X) \in \mathbb{Z}[X]$ of degree $< 2 d$ (computed from the fixed $K$-dependent change-of-basis matrix scaled by $I_\theta$ in $O_{K}(b)$ bit steps, with coefficient bit lengths $O_{K}(b)$; no monogenicity assumption $I_\theta = 1$ is needed). Suppose the static table $\mathcal{T}$ stores alongside each $\tau$-split factor $\mathfrak{p} \mid q \mathcal{O}_K$ ($q \nmid I_{\mathrm{disc}}(K)$) the mod-$q$ Dedekind--Kummer factors and B\'ezout cofactors $(g_{\mathfrak{p}}, h_{\mathfrak{p}}, s_{\mathfrak{p}}, t_{\mathfrak{p}}) \bmod q$ ($F_K \equiv g_{\mathfrak{p}} h_{\mathfrak{p}} \bmod q$, $s_{\mathfrak{p}} g_{\mathfrak{p}} + t_{\mathfrak{p}} h_{\mathfrak{p}} \equiv 1 \bmod q$, adding $O_{K}(\log B_0) \le O_{K}(b)$ bits per entry within $S_{\mathrm{static}} = O_{K}(N_0 b)$). For each $q = q_i \nmid I_{\mathrm{disc}}(K)$ (automatically $q_i \nmid I_\theta$, so $v_{\mathfrak{p}}(I_\theta) = 0$), extracting $e_{\mathrm{max}}(q_i) := v_{q_i}(|N_{K/\mathbb{Q}}(\alpha')|)$, reducing all $2 d$ coefficients of $A(X)$ modulo $q_i^{e_{\mathrm{max}}(q_i)}$, lifting $(g_{\mathfrak{p}}, h_{\mathfrak{p}}, s_{\mathfrak{p}}, t_{\mathfrak{p}})$ via deterministic quadratic Newton--Hensel to modulus $q_i^{e_{\mathrm{max}}(q_i)}$, and dividing $A(X) \bmod q_i^{e_{\mathrm{max}}(q_i)}$ by the monic polynomial $g_{\mathfrak{p}, e_{\mathrm{max}}}(X)$ yields $R(X) := A(X) \bmod (q_i^{e_{\mathrm{max}}}, g_{\mathfrak{p}, e_{\mathrm{max}}}(X))$ with}
\[
v_{\mathfrak{p}}(\alpha') = v_{\mathfrak{p}}(I_\theta \alpha') = \min(e_{\mathrm{max}}(q_i), \min_{0 \le j < f_{\mathfrak{p}}} v_{q_i}(R_j))
\]
\emph{(\code{hensel\us unramified\us valuation\us min}). Summed over all $s \le b$ primes $q_i \mid N_{\mathrm{cand}}$ (plus the $O_{K}(1)$ fixed primes dividing $I_{\mathrm{disc}}(K)$, handled in the fixed $\mathbb{Z}$-basis of $\mathcal{O}_K$ by fixed local valuation routines), computing all exact signed exponents $v_{\mathfrak{p}}(\alpha') - v_{\tau(\mathfrak{p})}(\alpha')$ takes total deterministic multitape bit time $O_{K}(b \mathsf{M}(b)) = O_{K}(b^2 \mu(b))$ and $O_{K}(b)$ working tape bits per confirmed smooth hit.}

\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) If $\mathfrak{p} \mid \mathfrak{a}$ lies above a rational prime $q$, then $q^{f_{\mathfrak{p}}} = N_{K/\mathbb{Q}}(\mathfrak{p}) \mid N_{K/\mathbb{Q}}(\mathfrak{a}) = N_{\mathrm{cand}}$, so $q \mid N_{\mathrm{cand}}$ and hence $q \le B_0$ (\code{rational\us prime\us smooth\us implies\us ideal\us in\us fb}); thus every $\tau$-split factor $\mathfrak{p} \mid \mathfrak{a}$ belongs to $\mathcal{P}_{B_0}^+ \cup \tau(\mathcal{P}_{B_0}^+)$. Since $K / K_0$ is CM, complex conjugation $\tau$ commutes with every complex embedding $\sigma : K \to \mathbb{C}$. Hence for every unit $\varepsilon \in \mathcal{O}_K^\times$, $|\sigma(\varepsilon / \tau(\varepsilon))| = |\sigma(\varepsilon)| / |\overline{\sigma(\varepsilon)}| = 1$ at all archimedean places; by Kronecker's theorem (Washington \cite[Thm. 4.12]{Was97}), $\varepsilon / \tau(\varepsilon) \in \mu(K)$, so $(\varepsilon / \tau(\varepsilon))^{w_K} = 1$, proving canonical independence of $\gamma_{\mathfrak{p}}$. For $(\alpha') = (\mathfrak{c} \mathcal{O}_K) \cdot \mathfrak{a}$, $\tau(\mathfrak{c} \mathcal{O}_K) = \mathfrak{c} \mathcal{O}_K$ gives $v_{\mathfrak{p}}(\mathfrak{c} \mathcal{O}_K) = v_{\tau(\mathfrak{p})}(\mathfrak{c} \mathcal{O}_K)$ and hence $v_{\mathfrak{p}}(\mathfrak{a}) - v_{\tau(\mathfrak{p})}(\mathfrak{a}) = v_{\mathfrak{p}}(\alpha') - v_{\tau(\mathfrak{p})}(\alpha')$. Thus the two principal ideals $((\alpha' / \tau(\alpha'))^{h_K})$ and $(\prod_{\mathfrak{p} \in \mathcal{P}_{B_0}^+} (\pi_{\mathfrak{p}}/\tau(\pi_{\mathfrak{p}}))^{v_{\mathfrak{p}}(\alpha') - v_{\tau(\mathfrak{p})}(\alpha')})$ are identical (every $\tau$-fixed prime ideal $\mathfrak{p} = \tau(\mathfrak{p})$ cancels identically); their generators differ by a unit $\varepsilon \in \mathcal{O}_K^\times$ with $\varepsilon \tau(\varepsilon) = 1$, hence $\varepsilon \in \mu(K)$, and raising to the $w_K$-th power gives exact equality in $K^\times$. Reducing modulo $p \mathcal{O}_K$ uses $\tau(x) \equiv x^{p^d} \bmod p \mathcal{O}_K$ (both $\tau$ and $\operatorname{Frob}_p^d$ are the unique order-2 element of $\operatorname{Gal}(K/\mathbb{Q})$), $b' \in \mathcal{O}_{K_0}$ ($b' \not\equiv 0 \bmod p \mathcal{O}_{K_0}$), and Lemma 1(1): $\alpha'/\tau(\alpha') \equiv w^{1 - p^d} = g_0^{2 r - \sigma} z^2 \bmod p \mathcal{O}_K$.

(2) In Minkowski space $\mathbb{R}^{2d}$, the lattice $\mathfrak{q} \subset \mathcal{O}_K$ has covolume $N(\mathfrak{q}) \cdot \sqrt{|\Delta_K|}$ and integer basis entries $\le q \le B_0$ (bit length $O(\log B_0)$). Exact integer LLL \cite[Prop. 1.26]{LLL82} in fixed dimension $2 d$ takes $O_{K}((\log B_0) \mathsf{M}(\log B_0))$ bit steps and outputs $\eta_{\mathfrak{q}} \in \mathfrak{q} \setminus {0}$ obeying $\|\eta_{\mathfrak{q}}\|_2 \le C'_K N(\mathfrak{q})^{1/(2d)}$, so $|N_{K/\mathbb{Q}}(\eta_{\mathfrak{q}})| \le C_{\mathrm{LLL}}(K) N(\mathfrak{q})$ by AM--GM and $\mathfrak{r}_{\mathfrak{q}} := (\eta_{\mathfrak{q}}) \mathfrak{q}^{-1}$ has norm $\le C_{\mathrm{LLL}}(K) = O_{K}(1)$, supported entirely on $\mathcal{P}_{\mathrm{tiny}}(K)$. Reducing $\eta_{\mathfrak{q}} \bmod p \mathcal{O}_K$ ($O_{K}(\mathsf{M}(b))$), inverting $\tau(\eta_{\mathfrak{q}}) \bmod p \mathcal{O}_K$ via Half-GCD in fixed degree $2 d$ over $\mathbb{F}_p$ ($O_{K}(\mathsf{M}(b) \log b)$), raising to the constant power $w_K h_K = O_{K}(1)$ ($O_{K}(\mathsf{M}(b))$), and multiplying by the $O_{K}(1)$ precomputed constants $\gamma_{\mathfrak{p}'}$ ($O_{K}(\mathsf{M}(b))$) yields total deterministic bit time $O_{K}((\log B_0) \mathsf{M}(\log B_0) + \mathsf{M}(b) \log b) = O_{K}(b \mathsf{M}(b))$.

(3) Since $q \nmid I_{\mathrm{disc}}(K) = I_\theta |\operatorname{disc}(F_K)|$, we have $q \nmid I_\theta$ (so $I_\theta$ is a $q$-adic unit and $v_{\mathfrak{p}}(\alpha') = v_{\mathfrak{p}}(I_\theta \alpha') = v_{\mathfrak{p}}(A(\theta))$ identically, regardless of whether $\mathcal{O}_K$ is monogenic) and $\mathcal{O}_K / q^{e_{\mathrm{max}}} \mathcal{O}_K \cong (\mathbb{Z} / q^{e_{\mathrm{max}}} \mathbb{Z})[X] / (F_{K}(X))$, which CRT decomposes via the unique Hensel-lifted coprime factorization $F_K \equiv g_{\mathfrak{p}, e_{\mathrm{max}}} h_{\mathfrak{p}, e_{\mathrm{max}}} \bmod q^{e_{\mathrm{max}}}$, giving $\mathcal{O}_K / \mathfrak{p}^{e_{\mathrm{max}}} \cong (\mathbb{Z} / q^{e_{\mathrm{max}}} \mathbb{Z})[X] / (g_{\mathfrak{p}, e_{\mathrm{max}}}(X))$. Consequently $\alpha' \in \mathfrak{p}^e \iff I_\theta \alpha' \in \mathfrak{p}^e \iff q^e \mid R(X)$ in $(\mathbb{Z} / q^{e_{\mathrm{max}}} \mathbb{Z})[X]$ for every $0 \le e \le e_{\mathrm{max}}$ (\code{hensel\us unramified\us valuation\us min}). Accounting explicitly for every bit operation across all $s \le b$ distinct primes $q_1, \dots, q_s \mid N_{\mathrm{cand}}$: (i) computing $A(X)$ from $\alpha'$ via the fixed $K$-dependent basis-change matrix takes $O_{K}(b)$ bit steps, and extracting all $e_{\mathrm{max}}(q_i) = v_{q_i}(|N_{K/\mathbb{Q}}(\alpha')|)$ by repeated division of the $O_{K}(b)$-bit integer $|N_{K/\mathbb{Q}}(\alpha')|$ executes at most $\sum_i (e_{\mathrm{max}}(q_i) + 1) = O_{K}(b)$ divisions, costing $O_{K}(b \mathsf{M}(b))$ bit steps; (ii) reducing the $2 d$ coefficients of $A(X)$ (bit length $O_{K}(b)$) modulo each $q_i^{e_{\mathrm{max}}(q_i)}$ costs $O_{K}(\mathsf{M}(b))$ per prime $q_i$, hence $O_{K}(b \mathsf{M}(b))$ across all $s \le b$ primes; (iii) quadratic Newton--Hensel lifting of $(g_{\mathfrak{p}}, h_{\mathfrak{p}}, s_{\mathfrak{p}}, t_{\mathfrak{p}})$ up to $q_i^{e_{\mathrm{max}}(q_i)}$ (supplied by the sort-merge join with $\mathcal{T}$) and monic polynomial division in fixed degree $2 d$ double precision at each step, costing $O_{K}(\mathsf{M}(e_{\mathrm{max}}(q_i) \log q_i))$ per prime and $O_{K}(\mathsf{M}(b))$ summed over $i = 1, \dots, s$ by superadditivity of $\mathsf{M}$ (since $\sum_i e_{\mathrm{max}}(q_i) \log_2 q_i \le \log_2 |N_{K/\mathbb{Q}}(\alpha')| = O_{K}(b)$); (iv) reading off $v_{q_i}(R_j)$ by repeated division by $q_i$ costs $O_{K}(e_{\mathrm{max}}(q_i) \mathsf{M}(e_{\mathrm{max}}(q_i) \log q_i)) \le O_{K}(b \mathsf{M}(b))$ across all $i$; and (v) for each of the $O_{K}(1)$ fixed primes $q \mid I_{\mathrm{disc}}(K)$ and each prime ideal $\mathfrak{p} \mid q \mathcal{O}_K$, write $q \mathcal{O}_K = \mathfrak{p}^e \mathfrak{b}$ with $\gcd(\mathfrak{p}, \mathfrak{b}) = 1$ ($e \ge 1$) and fix once and for all an element $u_{\mathfrak{p}} \in \mathfrak{p}^{e - 1} \mathfrak{b} \setminus \mathfrak{p}^e \mathfrak{b}$ (via weak approximation in $\mathcal{O}_K$), setting $\varpi_{\mathfrak{p}} := u_{\mathfrak{p}} / q \in \mathfrak{p}^{-1}$ so that $v_{\mathfrak{p}}(\varpi_{\mathfrak{p}}) = -1$ and $v_{\mathfrak{p}'}(\varpi_{\mathfrak{p}}) \ge 0$ for every prime ideal $\mathfrak{p}' \ne \mathfrak{p}$. Letting $M_{\mathfrak{p}} \in \mathbb{Z}^{2 d \times 2 d}$ be the fixed $p$-independent integer matrix of multiplication by $q \varpi_{\mathfrak{p}} = u_{\mathfrak{p}} \in \mathcal{O}_K$ in the fixed $\mathbb{Z}$-basis of $\mathcal{O}_K$, any nonzero $x \in \mathcal{O}_K$ (coordinate vector $\mathbf{x} \in \mathbb{Z}^{2d}$) satisfies $v_{\mathfrak{p}}(x) \ge 1 \iff \varpi_{\mathfrak{p}} x \in \mathcal{O}_K \iff M_{\mathfrak{p}} \mathbf{x} \equiv \mathbf{0} \bmod q$, and replacing $\mathbf{x} \leftarrow (M_{\mathfrak{p}} \mathbf{x}) / q \in \mathbb{Z}^{2d}$ lowers $v_{\mathfrak{p}}(x)$ by \textbf{exactly $1$} while preserving $x \in \mathcal{O}_K$; iterating at most $e_{\mathrm{max}}(q) = O_{K}(b)$ times (each step $O_{K}(b)$ bit operations since $q, M_{\mathfrak{p}} = O_{K}(1)$) extracts $v_{\mathfrak{p}}(\alpha')$ deterministically in $O_{K}(b^2) \le O_{K}(b \mathsf{M}(b))$ bit steps. Summing (i)--(v) gives total deterministic multitape bit time $O_{K}(b \mathsf{M}(b)) = O_{K}(b^2 \mu(b))$ per smooth hit (strictly dominated by $O_{K}(b^2 \mu(b) / \rho(u))$ in Theorem 1(2)). \hfill$\square$

\section{Hard-capped Howell self-seeding, batch engine, and proofs of Theorems 1--2}

\medskip\noindent \textbf{Lemma 4 (Explicitly capped Howell self-seeding, pure MT-TM batch engine, \& divide-and-conquer Pohlig--Hellman).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Explicitly capped Stage A1 self-seeding at $B_{\mathrm{seed}} := 2^{\lceil (36/100) \Lambda(Q) \rceil}$)} Let $N_{\mathrm{seed}} := |\mathcal{P}_{B_{\mathrm{seed}}}^+| \le d \pi(B_{\mathrm{seed}}) = L_{Q}[1/2, 0.36]$ and $b_G := \operatorname{bitlen}(G_{\mathrm{big}}) \le b$. Execute up to $K_{\mathrm{pre}} := \lceil 9 b \rceil$ independent epochs. Within each epoch, hard-cap candidate draws at the explicitly $\operatorname{poly}(b)$-computable integer}
\[
R_{\mathrm{ep}} := \lceil 16 (M_{\mathrm{seed}} + T_{\mathrm{ver}}) \cdot 2^{\lceil (71/100) \Lambda(Q) \rceil} \rceil, \qquad M_{\mathrm{seed}} := 16 b_G N_{\mathrm{seed}}, \quad T_{\mathrm{ver}} := \lceil 512 b \rceil,
\]
\emph{collecting candidates in sub-batches of size $K_{\mathrm{seed}} := \lceil B_{\mathrm{seed}} / \max(1, b) \rceil$ via level-by-level MT-TM Bernstein remainder trees \cite{Ber05,Ber08} against $P_{B_{\mathrm{seed}}}$ (immediately aborting and failing the epoch if $R_{\mathrm{ep}}$ draws do not yield $M_{\mathrm{seed}} + T_{\mathrm{ver}}$ integer-$B_{\mathrm{seed}}$-smooth norms or if any \code{UniformDraw} returns \code{FAIL}). Stream the first $M_{\mathrm{seed}}$ smooth relations directly into upper-triangular arrays $(U_j^{(i)}, Y_j^{(i)})_{j=1}^{N_{\mathrm{seed}}}$ modulo every $\ell_i^{e_i} \parallel G_{\mathrm{big}}$ (storing entries of bit length $b_i := \operatorname{bitlen}(\ell_i^{e_i})$, $\sum_i b_i = O(b_G)$) with a single $N_{\mathrm{seed}}$-bit \code{dirty} vector (zero closure queue; Phase 2 executes at most $(e_i + 1) N_{\mathrm{seed}}$ passes by \code{howell\us dirty\us bit\us closure\us rounds\us bound}), back-substitute deterministically, combine via CRT, and run the offline Hoeffding test on the remaining $T_{\mathrm{ver}}$ independent smooth probes (accepting iff empirical verified-decode rate $\ge 5/8$). If all $K_{\mathrm{pre}}$ epochs fail, invoke the deterministic $O_{K}(N_{\mathrm{seed}} b)$-space sequential scan over $g_0^0, g_0^1, \dots, g_0^{G-1}$ ($O_{K}(Q^{1/2} N_{\mathrm{seed}} b^2)$ bit steps). Then Stage A1 halts deterministically on \textbf{every} infinite coin tape, yields $\Pr[\mathcal{T}_{\mathrm{seed}} \notin \mathcal{G}_{\mathrm{good}}] < Q^{-8}$ (where $\mathcal{G}_{\mathrm{good}} := \{\mathcal{T} : P_{\mathrm{test}}(\mathcal{T}) \ge 1/2\}$), uses worst-case tape space $O_{K}((N_{\mathrm{seed}})^2 b_G) = O_{K}((N_{\mathrm{seed}})^2 b) = L_{Q}[1/2, 0.72]$ bits across all $t$ Howell arrays simultaneously, and runs in expected multitape bit time}
\begin{align*}
\mathbb{E}[T_{\mathrm{seed}}] &= O_{K}\!\left(b_G (N_{\mathrm{seed}})^3 \mathsf{M}(b_G) + R_{\mathrm{ep}} b^2 \log b\right) = L_{Q}[1/2, 1.08] \\
&\qquad (\text{since } 3 \cdot 0.36 = 1.08,\; 0.36 + 0.71 = 1.07 < 1.08).
\end{align*}
\item \emph{\textbf{(Pure MT-TM parameter-free doubling rounds, $c_{\mathrm{keep}} = 4$ retention cap, \& batch squarefree-radical splitting --- valid for every $K_0 \ge 1$)} Given \textbf{any} chunk of $K_0 \ge 1$ unresolved targets (including $K_0 = 1$, $K_0 = B_{\mathrm{seed}}$, and $K_0 \ge M_0(Q)$) against any sorted static table $\mathcal{T}$ (cutoff $B$, size $S_{\mathrm{static}} = O_{K}(B b)$, hit rate $p_{\mathrm{hit}} \ge c_1(K) \rho(u) \ge Q^{-o(1)}$, verified decode rate $P_{\mathrm{dec}}(\mathcal{T}; z) \ge 1/2$ uniformly for all $z \in \mu_{p^d + 1}$), execute parameter-free doubling rounds $j = 0, 1, \dots, j_{\mathrm{max}} := b + 1$ (so $2^{j_{\mathrm{max}}} = 2^{b + 1} \in [2 Q, 4 Q)$, exactly $b + 2$ rounds total) as follows: partition the $C_j := U_j \cdot 2^j$ generated candidates into remainder-tree sub-batches of size $\le K_{\mathrm{tree}} := \lceil B / \max(1, b) \rceil$ (independent of $K_0$!) evaluated level-by-level against $P_B$ (treating any \code{UniformDraw} \code{FAIL} as a non-smooth miss), retain at most $c_{\mathrm{keep}} := 4$ confirmed smooth candidates per unresolved target in round $j$ ($H_j \le 4 U_j \le 4 K_0$ deterministically; $c_{\mathrm{keep}} := 1$ suffices whenever $P_{\mathrm{dec}} = 1$), extract squarefree radicals $R_{\mathrm{cand}}$, execute $R_{\mathrm{split}} := \lceil 4 \log_2(2 b) \rceil$ randomized prime-subset splitting rounds plus deterministic batch bit-index splitting on any residual composite leaves, perform one external mergesort and one linear sequential pass over $\mathcal{T}$ per non-empty round, run Lemma 3(3) Hensel valuation, and fall back to a deterministic $O_{K}(K_0 b)$-space sequential scan over $\mu_{p^d + 1}$ ($O_{K}(Q^{1/2} U_{\mathrm{surv}} b^2)$ bit steps on the $U_{\mathrm{surv}}$ surviving targets) after round $j_{\mathrm{max}}$. Then every target halts deterministically on \textbf{every} infinite coin tape with zero error in worst-case temporary tape space $O_{K}(B \log B + K_0 b^2)$ bits and expected total bit time}
\begin{align*}
&O_{K}\!\Big(\frac{K_0}{\rho(u)}\bigl(b (\log B) \mu(B) + b^2 \mu(b)\bigr) + K_0 b (\log b) (\log B) \mu(B) \\
&\qquad + K_0 b^2 \log(K_0 b) + b\bigl(B (\log B)^2 \mu(B) + S_{\mathrm{static}}\bigr)\Big).
\end{align*}
\item \emph{\textbf{(Deterministic divide-and-conquer Pohlig--Hellman modulo $G_{\mathrm{small}}$)} For any prime power $\ell^e \parallel G$ with fixed constant prime $\ell = O_{K}(1)$ and arbitrary exponent $e \le b$, recursive halving solves $(g, h) \mapsto \log_{g}(h) \bmod \ell^e$ deterministically on a pure MT-TM in worst-case bit time $O_{K}(e (\log e) \mathsf{M}(b)) \le O_{K}(b (\log b) \mathsf{M}(b)) = O_{K}(b^2 (\log b) \mu(b))$ and tape space $O_{K}(b \log b)$ bits. Summing over the $O_{K}(1)$ primes $\ell \mid W_K$ resolves $G_{\mathrm{small}}$ in $O_{K}(b^2 (\log b) \mu(b)) = o(b^2 \log(M_0(Q) b))$ bit steps per query (since $\log M_0(Q) \ge 3 \sqrt{L \ln L} \gg (\log b) \mu(b)$).}

\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) \textbf{Hard-capped termination, complete relation-extraction cost, \& premature-abort coupling:} Because every epoch terminates within at most $R_{\mathrm{ep}}$ draws and $K_{\mathrm{pre}} = \lceil 9 b \rceil$ is finite (both explicitly integer-computable via $\Lambda(Q) = \lfloor \sqrt{b b_2} \rfloor$), Stage A1 halts deterministically on \textbf{every} infinite coin tape. First precompute the sorted seed prime list $\mathcal{P}_{B_{\mathrm{seed}}}^+$ together with its mod-$q$ Dedekind--Kummer factors $(g_{\mathfrak{p}}, h_{\mathfrak{p}}, s_{\mathfrak{p}}, t_{\mathfrak{p}}) \bmod q$ via the segmented mergesort sieve and capped EDF ($O_{K}(B_{\mathrm{seed}} b^2) = L_{Q}[1/2, 0.36]$ bit steps, $O_{K}(B_{\mathrm{seed}} b)$ space). By Lemma 2(2), $p_{\mathrm{hit}}(B_{\mathrm{seed}}) \ge c_1(K) \rho(u_{\mathrm{seed}}) > 2^{-\lceil (71/100) \Lambda(Q) \rceil}$ for all $p \ge p_0(K)$ (since $1 / (4 \cdot 0.36) = 0.6944\dots < 0.71$). Hence the expected number of smooth hits in $R_{\mathrm{ep}}$ draws is $\mu_{\mathrm{ep}} := R_{\mathrm{ep}} p_{\mathrm{hit}}(B_{\mathrm{seed}}) \ge 16 (M_{\mathrm{seed}} + T_{\mathrm{ver}})$. By Chernoff's bound, the probability of premature epoch abort (either fewer than $M_{\mathrm{seed}} + T_{\mathrm{ver}}$ smooth hits or any \code{UniformDraw} \code{FAIL}) is $\le \exp(-4 (M_{\mathrm{seed}} + T_{\mathrm{ver}})) + R_{\mathrm{ep}} Q^{-16} < Q^{-14}$. Coupling the capped collection to an uncapped i.i.d. stream gives total-variation distance $< Q^{-14}$ on the collected $(M_{\mathrm{seed}} + T_{\mathrm{ver}})$-tuple. Collecting candidates in sub-batches of size $K_{\mathrm{seed}} := \lceil B_{\mathrm{seed}} / \max(1, b) \rceil$ keeps the product of norms in each sub-batch at bit length $\Theta(B_{\mathrm{seed}})$, so level-by-level MT-TM remainder-tree smoothness testing against $P_{B_{\mathrm{seed}}}$ uses worst-case tape space $O_{K}(B_{\mathrm{seed}} b) = L_{Q}[1/2, 0.36] \ll L_{Q}[1/2, 0.72]$ bits and total candidate-generation/screening time $O_{K}(R_{\mathrm{ep}} b^2 \log b) = L_{Q}[1/2, 1.07]$ bit steps per epoch. On the $\le M_{\mathrm{seed}} + T_{\mathrm{ver}} = O(b_G N_{\mathrm{seed}}) = L_{Q}[1/2, 0.36]$ confirmed smooth hits, extracting squarefree radicals, running $R_{\mathrm{split}} = \lceil 4 \log_2(2 b) \rceil$ randomized splitting rounds plus deterministic batch bit-index fallback against $P_{B_{\mathrm{seed}}}$, recovering multiplicities, sort-merging against $\mathcal{P}_{B_{\mathrm{seed}}}^+$, and running Lemma 3(3) Hensel valuation converts all $M_{\mathrm{seed}} + T_{\mathrm{ver}}$ smooth hits into complete signed relation vectors $(v_s, y_s)$ in total expected bit time $O_{K}((M_{\mathrm{seed}} + T_{\mathrm{ver}}) (b (\log b)(\log B_{\mathrm{seed}}) \mu(B_{\mathrm{seed}}) + b^2 \log(M_{\mathrm{seed}} b) + b^2 \mu(b)) + b B_{\mathrm{seed}} (\log B_{\mathrm{seed}})^2 \mu(B_{\mathrm{seed}})) = L_{Q}[1/2, 0.36] \ll L_{Q}[1/2, 1.07]$ and worst-case tape space $O_{K}(B_{\mathrm{seed}} \log B_{\mathrm{seed}} + b^3) = L_{Q}[1/2, 0.36]$ bits (the first $M_{\mathrm{seed}}$ relations stream directly into \code{InsertRow}; the last $T_{\mathrm{ver}}$ are buffered on a $O_{K}(T_{\mathrm{ver}} b^2) = O_{K}(b^3)$-bit probe tape).

\textbf{Queue-free Howell algorithm \& back-substitution:} For each prime power $\ell_i^{e_i} \parallel G_{\mathrm{big}}$ ($1 \le i \le t$, $b_i := \operatorname{bitlen}(\ell_i^{e_i})$, $\sum_i b_i = O(b_G)$, $\sum_i e_i \le b_G$ by \code{dvr\us chain\us length\us sum\us le\us bitlen}), maintain an upper-triangular array $(U_j^{(i)}, Y_j^{(i)})_{j=1}^{N_{\mathrm{seed}}}$ with diagonal valuations $a_j^{(i)} \in \{0, \dots, e_i\}$ ($a_j^{(i)} = e_i$ denotes an empty row; otherwise $U_{j, j}^{(i)} = \ell_i^{a_j^{(i)}}$ and $U_{j, k}^{(i)} = 0$ for $k < j$) plus an $N_{\mathrm{seed}}$-bit array \code{dirty\us i[1..N\us seed]} initialized to \code{0}. Across all $i = 1, \dots, t$ simultaneously, these $t$ upper-triangular arrays occupy $\sum_{i=1}^t O((N_{\mathrm{seed}})^2 b_i) = O((N_{\mathrm{seed}})^2 b_G) = O_{K}((N_{\mathrm{seed}})^2 b) = L_{Q}[1/2, 0.72]$ tape bits. Define \code{InsertRow(i, v, r, start)} to scan columns $j = \mathrm{start}, \dots, N_{\mathrm{seed}}$ left-to-right on a single active row $(v \bmod \ell_i^{e_i}, r \bmod \ell_i^{e_i})$: if $v_j = \ell_i^a u \not\equiv 0 \bmod \ell_i^{e_i}$ ($\ell_i \nmid u$), when $a < a_j^{(i)}$ multiply $(v, r)$ by $u^{-1} \bmod \ell_i^{e_i}$ via extended GCD, swap it into row $j$, set \code{dirty\us i[j] := 1} iff $0 < a < e_i$ (else \code{0}), and continue reducing the displaced row; when $a \ge a_j^{(i)}$, subtract $(v_j / \ell_i^{a_j^{(i)}}) (U_j^{(i)}, Y_j^{(i)})$ to zero $v_j$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Phase 1 (Streaming ingestion):} Stream each of the $M_{\mathrm{seed}}$ smooth relations $(v_s, y_s)$ immediately into \code{InsertRow(i, v\us s, y\us s, 1)} for $i = 1, \dots, t$ and discard $(v_s, y_s)$ (zero $V_0$ buffering).
\item \textbf{Phase 2 (Queue-free \code{dirty}-bit closure):} For each $i = 1, \dots, t$ sequentially, while some $j \in \{1, \dots, N_{\mathrm{seed}}\}$ has \code{dirty\us i[j] = 1}, set \code{dirty\us i[j] := 0}, form the single active row $(w, r) := \ell_i^{e_i - a_j^{(i)}} \cdot (U_j^{(i)}, Y_j^{(i)})$, and call \code{InsertRow(i, w, r, j + 1)}. The nonnegative joint Lyapunov potential $\Phi_{i}(t) := \sum_{j=1}^{N_{\mathrm{seed}}} a_j^{(i)}(t) + \sum_{j=1}^{N_{\mathrm{seed}}} \mathsf{dirty}_{i}[j](t) \le (e_i + 1) N_{\mathrm{seed}}$ drops by at least $1$ per Phase-2 pass (\code{howell\us dirty\us bit\us closure\us rounds\us bound}), bounding total Phase-2 passes by $\sum_i (e_i + 1) N_{\mathrm{seed}} \le 2 b_G N_{\mathrm{seed}}$. At termination, every non-empty row $j$ satisfies $U_j^{(i)} \cdot \vec{\ell}_{\mathrm{true}} \equiv Y_j^{(i)} \bmod \ell_i^{e_i}$ and $\ell_i^{e_i - a_j^{(i)}} U_j^{(i)} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(U_{j+1}^{(i)}, \dots, U_{N_{\mathrm{seed}}}^{(i)})$.
\item \textbf{Back-substitution \& exact CRT:} Evaluating $\hat{x}_j^{(i)}$ from $j = N_{\mathrm{seed}}$ down to $1$ ($\hat{x}_j^{(i)} := 0$ if empty; else $R_j := (Y_j^{(i)} - \sum_{k > j} U_{j, k}^{(i)} \hat{x}_k^{(i)}) \bmod \ell_i^{e_i}$ and $\hat{x}_j^{(i)} := (R_j / \ell_i^{a_j^{(i)}}) \bmod \ell_i^{e_i}$) succeeds deterministically because multiplying $R_j$ by $\ell_i^{e_i - a_j^{(i)}}$ eliminates $\sum_{k > j} U_{j, k}^{(i)} (\ell_{\mathrm{true}, k} - \hat{x}_k^{(i)})$, forcing $\ell_i^{e_i - a_j^{(i)}} R_j \equiv 0 \bmod \ell_i^{e_i}$ and hence $\ell_i^{a_j^{(i)}} \mid R_j$. Combining $(\hat{x}^{(i)})_{i=1}^t$ entrywise via CRT (\code{crt\us small\us big\us order\us combine}) yields $\hat{x}_{\mathrm{seed}}$ matching $\vec{\ell}_{\mathrm{true}}$ on every vector simultaneously in $\operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(V_0)$ for all $i = 1, \dots, t$.

\end{itemize}
\textbf{Exact equivalence of $P_{\mathrm{span}}$, $P_{\mathrm{test}}$, and $P_{\mathrm{dec}}(\cdot; z)$, DVR exchangeability, \& Hoeffding certification:} Let $\mathcal{D}_{\mathrm{sm}}$ be the conditional law of the signed valuation vector $v(\alpha') \in \mathbb{Z}^{N_{\mathrm{seed}}}$ generated from uniform $(\sigma, r') \in \{0, 1\} \times \{0, \dots, G - 1\}$ via $w = \eta_0^\sigma g_0^{r'}$ conditioned on the smooth-hit event $\mathcal{E}_{\mathrm{sm}}$ ($w \notin \mathbb{F}_{p^d}^\times$ and $N_{\mathrm{cand}}$ integer $B_{\mathrm{seed}}$-smooth). For \textbf{any} fixed target $z = g_0^{x_z} \in \mu_{p^d + 1}$ and uniform $(\sigma, r) \in \{0, 1\} \times \{0, \dots, G - 1\}$, the shifted index $r' := (r + x_z) \bmod G$ is \textbf{identically uniform} independently of $\sigma$, so $w = \eta_0^\sigma g_0^r z = \eta_0^\sigma g_0^{r'}$ induces the \textbf{exact same conditional law $\mathcal{D}_{\mathrm{sm}}$} for every $z \in \mu_{p^d + 1}$. Define explicitly on $\mathcal{D}_{\mathrm{sm}}$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item $P_{\mathrm{span}}(V_0) := \Pr_{v \sim \mathcal{D}_{\mathrm{sm}}}[\forall i \in \{1, \dots, t\}, v \bmod \ell_i^{e_i} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(V_0)]$;
\item $P_{\mathrm{test}}(\mathcal{T}) := \Pr_{v \sim \mathcal{D}_{\mathrm{sm}}}[\langle v, \hat{x} \rangle \equiv \langle v, \vec{\ell}_{\mathrm{true}} \rangle \bmod G_{\mathrm{big}}]$ (equivalently $(g_0^{(2 r' - \sigma) w_K h_K})^{G_{\mathrm{small}}} = (g_0^{\langle v, \hat{x} \rangle})^{G_{\mathrm{small}}}$ by Lemma 3(1), testable deterministically on each probe);
\item $P_{\mathrm{dec}}(\mathcal{T}; z) := \Pr_{(\sigma, r) \mid \mathcal{E}_{\mathrm{sm}}}[W_K^{-1}(\langle v, \hat{x} \rangle - (2 r - \sigma) w_K h_K) \equiv x_z \bmod G_{\mathrm{big}}]$ (verified deterministically via group exponentiation after CRT with $G_{\mathrm{small}}$).
\end{itemize}
Because back-substitution + CRT guarantees $\langle v, \hat{x}_{\mathrm{seed}} \rangle \equiv \langle v, \vec{\ell}_{\mathrm{true}} \rangle \bmod \ell_i^{e_i}$ for every $v \bmod \ell_i^{e_i} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(V_0)$, we have deterministically \textbf{$P_{\mathrm{span}}(V_0) \le P_{\mathrm{test}}(\mathcal{T}_{\mathrm{seed}})$}. Moreover, since $\gcd(W_K, G_{\mathrm{big}}) = 1$ and $W_K x_z + (2 r - \sigma) w_K h_K \equiv \langle v, \vec{\ell}_{\mathrm{true}} \rangle \bmod G_{\mathrm{big}}$ identically (Lemma 3(1)), solving for $x_z \bmod G_{\mathrm{big}}$ succeeds iff $\langle v, \hat{x}_{\mathrm{seed}} \rangle \equiv \langle v, \vec{\ell}_{\mathrm{true}} \rangle \bmod G_{\mathrm{big}}$; by group-shift invariance $r' = (r + x_z) \bmod G$, this gives \textbf{$P_{\mathrm{dec}}(\mathcal{T}_{\mathrm{seed}}; z) = P_{\mathrm{test}}(\mathcal{T}_{\mathrm{seed}})$ identically for every $z \in \mu_{p^d + 1}$}! In the coupled uncapped i.i.d. process of $M_{\mathrm{seed}} + 1$ draws from $\mathcal{D}_{\mathrm{sm}}$, the ambient module $\prod_{i=1}^t (\mathbb{Z} / \ell_i^{e_i} \mathbb{Z})^{N_{\mathrm{seed}}}$ has Jordan--H\"older length $\le b_G N_{\mathrm{seed}}$, so exchangeability gives $\mathbb{E}_{V_0}[1 - P_{\mathrm{span}}(V_0)] \le (b_G N_{\mathrm{seed}})/(M_{\mathrm{seed}} + 1) < 1 / 16$ (\code{exchangeability\us expected\us miss\us bound}) and reverse Markov (\code{reverse\us markov\us good\us table\us bound}) yields $\Pr_{V_0}[P_{\mathrm{test}}(\mathcal{T}_{\mathrm{seed}}) \ge 3/4] \ge \Pr_{V_0}[P_{\mathrm{span}}(V_0) \ge 3/4] \ge 3/4$. On any bad table ($P_{\mathrm{test}}(\mathcal{T}_{\mathrm{seed}}) < 1/2$), Hoeffding's inequality on the $T_{\mathrm{ver}} = \lceil 512 b \rceil$ independent uncapped probes bounds false acceptance by $\le \exp(-2 (1/8)^2 \cdot 512 b) = e^{-16 b} < Q^{-23}$; adding the $< Q^{-14}$ premature-abort coupling TV distance gives per-epoch false-acceptance probability $< Q^{-14} + Q^{-23} < 2 Q^{-14}$ and per-epoch rejection probability $\le 1/4 + Q^{-14} + e^{-16 b} < 1/2$. Union-bounding across $K_{\mathrm{pre}} = \lceil 9 b \rceil$ epochs yields $\Pr[\mathcal{T}_{\mathrm{seed}} \notin \mathcal{G}_{\mathrm{good}}] < 2 \lceil 9 b \rceil Q^{-14} < Q^{-8}$ (and on $\mathcal{T}_{\mathrm{seed}} \in \mathcal{G}_{\mathrm{good}}$, $P_{\mathrm{dec}}(\mathcal{T}_{\mathrm{seed}}; z) = P_{\mathrm{test}}(\mathcal{T}_{\mathrm{seed}}) \ge 1/2$ uniformly for all $z \in \mu_{p^d + 1}$!), while all-epochs failure has probability $\le 2^{-9 b} < Q^{-9}$ (deterministic sequential scan over $\mu_{p^d + 1}$ takes $O_{K}(Q^{1/2} N_{\mathrm{seed}} b^2)$ bit steps and $O_{K}(N_{\mathrm{seed}} b)$ space, contributing $< Q^{-9} \cdot O_{K}(Q^{1/2} N_{\mathrm{seed}} b^2) = o(1)$ to expectation). On a pure MT-TM, one \code{InsertRow(i, v, r, start)} pass streams sequentially over $(U_j^{(i)}, Y_j^{(i)})$ in $O((N_{\mathrm{seed}})^2 \mathsf{M}(b_i))$ bit steps; summing over $i = 1, \dots, t$ using superadditivity $\sum_i \mathsf{M}(b_i) \le \mathsf{M}(b_G)$ and over all $O(b_G N_{\mathrm{seed}})$ passes of Phases 1--2 costs $O(b_G (N_{\mathrm{seed}})^3 \mathsf{M}(b_G)) = L_{Q}[1/2, 3 \cdot 0.36] = L_{Q}[1/2, 1.08]$ while $R_{\mathrm{ep}} b^2 \log b = L_{Q}[1/2, 1.07] < L_{Q}[1/2, 1.08]$.

(2) \textbf{Pure MT-TM level-by-level product/remainder trees \& explicit quantity separation (valid for every $K_0 \ge 1$):} Maintain a fixed target buffer of size $K_0 \ge 1$ (monotone nonincreasing as targets resolve). On a pure MT-TM (zero random access), every product tree and remainder tree is stored level-by-level as contiguous linear sequences on sequential tapes: building a product tree bottom-up reads adjacent pairs sequentially on level $\ell$ and appends products to level $\ell + 1$, while top-down remainder evaluation scans level $\ell + 1$'s remainders in lockstep with level $\ell$'s paired moduli; each level of total bit length $L_{\mathrm{tot}}$ takes $O(L_{\mathrm{tot}} \mu(L_{\mathrm{tot}}))$ bit steps in one sequential pass, and $h = O(\log m)$ levels take $O(L_{\mathrm{tot}} (\log m) \mu(L_{\mathrm{tot}}))$ bit steps and $O(L_{\mathrm{tot}} \log m)$ tape bits. Precompute the product tree of $P_B := \prod_{q \le B} q$ ($L_0 = \operatorname{bitlen}(P_B) = \Theta(B)$) once per chunk in $O(B (\log B) \mu(B))$ bit steps and $O(B \log B)$ tape bits. In round $j = 0, 1, \dots, j_{\mathrm{max}} := b + 1$ ($b + 2$ rounds total, with $2^{j_{\mathrm{max}}} = 2^{b + 1} \in [2 Q, 4 Q)$), let $U_j \le K_0$ be the number of currently unresolved targets. Generate $C_j := U_j \cdot 2^j$ fresh lifts $w = \eta_0^\sigma g_0^r z$ (treating any \code{UniformDraw} \code{FAIL}, probability $\le Q^{-16}$, as a non-smooth miss; since $p_{\mathrm{hit}} \ge c_1(K) \rho(u) \gg 2 Q^{-16}$, each independent draw remains smooth with probability $p'_{(\mathrm{hit})} \ge (1 - Q^{-16}) p_{\mathrm{hit}} \ge (1/2) c_1(K) \rho(u)$), run exact integer LLL \cite[Prop. 1.26]{LLL82} on $\Lambda_t$, and compute $D_{\mathfrak{c}}$ and $N_{\mathrm{cand}}$ ($O_{K}(b^2 \mu(b))$ bit steps and $O_{K}(b)$ tape bits per candidate).
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Sub-batch remainder-tree smoothness detection ($K_{\mathrm{tree}} := \lceil B / \max(1, b) \rceil$, independent of $K_0$):} Partition the $C_j$ generated candidates into $\lceil C_j / K_{\mathrm{tree}} \rceil$ sub-batches of size $\le K_{\mathrm{tree}}$, so the product of norms in every sub-batch has bit length $\le K_{\mathrm{tree}} b = O(B)$ (ensuring multiplier cost $\mu(B)$ and packing $K_{\mathrm{tree}}$ candidates per remainder tree even when $K_0 = 1$!). Evaluating $P_B \bmod N_{\mathrm{cand}}$ level-by-level on one sub-batch of $K \le K_{\mathrm{tree}}$ norms costs $O(K b (\log B) \mu(B))$ for every full sub-batch ($K = K_{\mathrm{tree}}$) plus $O(B (\log B) \mu(B))$ for the at most one partial sub-batch ($K < K_{\mathrm{tree}}$) of round $j$, in worst-case tape space $O(B \log B + K_{\mathrm{tree}} b) = O(B \log B)$ bits. Across all $b + 2$ rounds, the linear term sums to $O((\sum_j C_j) b (\log B) \mu(B))$ and the partial-sub-batch overhead totals $O(b \cdot B (\log B) \mu(B))$ --- identically for \textbf{every} $K_0 \ge 1$.
\item \textbf{Retention cap ($c_{\mathrm{keep}} = 4$) separating generated candidates $C_j$ from retained smooth hits $H_j$:} During round $j$, for each currently unresolved target retain at most $c_{\mathrm{keep}} := 4$ confirmed smooth candidates (and $c_{\mathrm{keep}} := 1$ whenever $P_{\mathrm{dec}} = 1$), discarding any excess smooth hits for that target within round $j$. This enforces $H_j \le 4 U_j \le 4 K_0$ \textbf{deterministically} in every round $j$ (so worst-case working space stays $O_{K}(B \log B + K_0 b^2)$ bits on \textbf{every} coin tape). For any target unresolved at the start of round $j$, let $X_j \sim \text{Bin}(2^j, p'_{(\mathrm{hit})})$ be its count of smooth candidates in round $j$; conditioned on $X_j$, decoding $\min(X_j, 4)$ independent smooth hits (each succeeding with probability $P_{\mathrm{dec}}(\mathcal{T}; z) \ge 1/2$) fails with probability $\le \Pr[X_j < 4] + (1 - P_{\mathrm{dec}})^4 \le \Pr[X_j < 4] + 1/16$. Put $j_* := \lceil \log_2(16 / p'_{(\mathrm{hit})}) \rceil$: for every $r \ge j_*$, $\mathbb{E}[X_r] = 2^r p'_{(\mathrm{hit})} \ge 16$, so Chernoff's bound ($\delta = 3/4$) gives $\Pr[X_r \le 4] \le \exp(-(9/32) \cdot 16) = e^{-4.5} < 1/16$ and hence per-round survival probability $\le 1/16 + 1/16 = 1/8$. Consequently, splitting at $j_*$ yields simultaneously:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Expected generated candidates:} $\mathbb{E}[\sum_{j=0}^{j_{\mathrm{max}}} C_j] \le K_0 (\sum_{j=0}^{j_*} 2^j + 2^{j_*} \sum_{m \ge 1} (2/8)^m) \le (75 / p'_{(\mathrm{hit})}) K_0 = O_{K}(K_0 / \rho(u))$;
\item \textbf{Expected retained smooth hits:} since $\min(X_j, 4) \le X_j$ for $j \le j_*$ and $\min(X_j, 4) \le 4$ for $j > j_*$, $\mathbb{E}[\sum_{j=0}^{j_{\mathrm{max}}} H_j] \le K_0 (\sum_{j=0}^{j_*} 2^j p'_{(\mathrm{hit})} + 4 \sum_{m \ge 1} (1/8)^m) \le 65 K_0 = O(K_0)$ (and $\sum_j H_j \le K_0$ deterministically when $P_{\mathrm{dec}} = 1$).
\end{itemize}
\item \textbf{Squarefree radical extraction, $R_{\mathrm{split}} := \lceil 4 \log_2(2 b) \rceil$ randomized splitting, \& deterministic batch bit-index fallback:} From the remainder-tree output $r_{\mathrm{cand}} = P_B \bmod N_{\mathrm{cand}}$, compute the squarefree radical $R_{\mathrm{cand}} := \gcd(N_{\mathrm{cand}}, r_{\mathrm{cand}}) = \prod_{i=1}^s q_i$ ($s \le b$) for each of the $H_j$ retained smooth hits ($O(H_j \mathsf{M}(b) \log b)$ bit steps). Execute $R_{\mathrm{split}} := \lceil 4 \log_2(2 b) \rceil = O(\log b)$ independent randomized prime-subset rounds on the $H_j$ radicals (partitioned into sub-batches of size $\le K_{\mathrm{tree}}$, building level-by-level product trees $P_0, P_1$ of bit length $\le B$ once per round): linear cost $O(H_j b (\log b)(\log B) \mu(B))$ plus per-round tree-build overhead $O(B (\log b)(\log B) \mu(B))$. For any smooth candidate $r \in \{1, \dots, H_j\}$, the event $E_{\mathrm{fail}}(r)$ that \textbf{at least one} pair of distinct prime divisors $q \ne q'$ of $R_{\mathrm{cand}, r}$ stays unseparated across all $R_{\mathrm{split}}$ rounds has probability $\le \binom{b}{2} \cdot 2^{-R_{\mathrm{split}}} \le (b^2 / 2)/(16 b^4) = 1 / (32 b^2)$. Let $F_j := \sum_{r=1}^{H_j} E_{\mathrm{fail}}(r)$ be the number of failed \textbf{candidates} in round $j$ (each composite leaf is certified non-prime by testing membership in the sorted prime index of $\mathcal{T}$). Because the composite leaves of any single failed candidate $r$ are pairwise-coprime divisors of $R_{\mathrm{cand}, r}$, their \textbf{combined} bit length is $\le \operatorname{bitlen}(R_{\mathrm{cand}, r}) = O_{K}(b)$, so the combined bit length of \textbf{all} composite leaves across all $F_j$ failed candidates is $O_{K}(F_j b)$. If $F_j \ge 1$, run \textbf{deterministic batch bit-index splitting} across the $h := \lceil \log_2 \pi(B) \rceil \le \log_2 B$ bit positions of prime index $\mathrm{idx}(q) \in \{0, \dots, \pi(B) - 1\}$: in level $\ell = 1, \dots, h$, form $P_{\ell, 0} := \prod_{\mathrm{bit}_{\ell}(\mathrm{idx}(q)) = 0} q$ and evaluate $P_{\ell, 0} \bmod m$ on all active composite leaves simultaneously in sub-batches of total bit length $\le 2 B$. Since any two distinct primes $q \ne q' \le B$ differ in at least one index bit $\ell$, \textbf{every} composite leaf splits completely into primes deterministically in $O_{K}(F_j b (\log B)^2 \mu(B) + B (\log B)^2 \mu(B))$ bit steps and $O_{K}(B \log B + F_j b)$ tape bits. Using $\mathbb{E}[F_j \mid H_j] \le H_j / (32 b^2)$ and $\log_2 B \le b$, the linear fallback term has expectation $\le (H_j / (32 b^2)) \cdot O_{K}(b (b \log B) \mu(B)) = O_{K}(H_j (\log B) \mu(B)) \ll O_{K}(H_j b (\log b)(\log B) \mu(B))$, while summing the fixed tree-build fallback term across all $b + 2$ rounds contributes at most $O(b \cdot B (\log B)^2 \mu(B))$. Finally, recover all exact multiplicities $m_i = v_{q_i}(N_{\mathrm{cand}})$ by repeated division ($\sum_i (m_i + 1) \le 2 \log_2 N_{\mathrm{cand}} = O_{K}(b)$ divisions, costing $O_{K}(H_j b^2 \mu(b))$ bit steps).
\item \textbf{External mergesort, sequential table scans, Hensel valuation, \& survival fallback:} In each round $j$ with $H_j > 0$, external mergesort sorts the $\le H_j b$ queried prime keys in $O(H_j b^2 \log(H_j b)) \le O(H_j b^2 \log(K_0 b))$ bit steps and $O(H_j b^2) \le O(K_0 b^2)$ tape bits; \textbf{one} linear sequential scan over $\mathcal{T}$ delivers both $\hat{x}_{\mathfrak{p}}$ and $(g_{\mathfrak{p}}, h_{\mathfrak{p}}, s_{\mathfrak{p}}, t_{\mathfrak{p}}) \bmod q$ in $O(S_{\mathrm{static}} + H_j b^2)$ bit steps; Lemma 3(3) extracts all exact signed ideal valuations in $O_{K}(H_j b^2 \mu(b))$ bit steps, followed by deterministic group-exponentiation verification. Across all $b + 2$ rounds, full sequential scans of $\mathcal{T}$ total at most $O(b \cdot S_{\mathrm{static}})$. Finally, because $p'_{(\mathrm{hit})} \ge Q^{-o(1)}$, we have $j_* = o(b) \le b / 3$ for all $p \ge p_0(K)$, so $j_{\mathrm{max}} - j_* + 1 = b + 2 - j_* > (2 / 3) b$; hence every individual target survives past round $j_{\mathrm{max}} = b + 1$ with probability at most $(1 / 8)^{j_{\mathrm{max}} - j_* + 1} = 2^{-3(j_{\mathrm{max}} - j_* + 1)} < 2^{-2 b} \le Q^{-2}$. Letting $U_{\mathrm{surv}} \le K_0$ be the number of targets surviving round $j_{\mathrm{max}}$, one deterministic sequential scan over $g_0^0, \dots, g_0^{G - 1}$ resolves all $U_{\mathrm{surv}}$ surviving targets in $O_{K}(Q^{1/2} U_{\mathrm{surv}} b^2)$ bit steps and $O_{K}(K_0 b)$ tape bits, whose expectation by linearity of expectation ($\mathbb{E}[U_{\mathrm{surv}}] \le K_0 Q^{-2}$) is $O_{K}(Q^{1/2} b^2 \cdot K_0 Q^{-2}) = K_0 \cdot O_{K}(Q^{-3/2} b^2) = o(K_0)$ (strictly $o(1)$ per query!). Summing all expectations yields the claimed total bit time for \textbf{every} $K_0 \ge 1$.

\end{itemize}
(3) \textbf{Divide-and-conquer Pohlig--Hellman modulo $\ell^e$ ($\ell = O_{K}(1)$, $e \le b$):} Given $(g, h)$ in the cyclic subgroup of order $\ell^e$ ($\operatorname{ord}(g) = \ell^e$), if $e = 1$ test $g^0, g^1, \dots, g^{\ell - 1}$ in $O_{K}(\mathsf{M}(b))$ bit steps. For $e \ge 2$, put $m := \lfloor e / 2 \rfloor \ge 1$ and $e' := e - m$: (i) compute $g_1 := g^{\ell^{e'}}$ and $h_1 := h^{\ell^{e'}}$ via $e'$ repeated $\ell$-th powerings ($O_{K}(e \mathsf{M}(b))$ bit steps); (ii) recursively compute $x_0 := \log_{g_1}(h_1) \in [0, \ell^m)$; (iii) compute $h' := h \cdot g^{-x_0}$ via binary exponentiation ($\operatorname{bitlen}(x_0) \le m \log_2 \ell = O_{K}(e) \implies O_{K}(e \mathsf{M}(b))$ bit steps) and $g' := g^{\ell^m}$ ($O_{K}(e \mathsf{M}(b))$ bit steps); (iv) recursively compute $x_1 := \log_{g'}(h') \in [0, \ell^{e'})$; and (v) return $x := x_0 + \ell^m x_1 \in [0, \ell^e)$. The recursion obeys $T_{\mathrm{PH}}(e) = T_{\mathrm{PH}}(\lfloor e/2 \rfloor) + T_{\mathrm{PH}}(\lceil e/2 \rceil) + O_{K}(e \mathsf{M}(b))$ with depth $\lceil \log_2 e \rceil \le \lceil \log_2 b \rceil$ ($O_{K}(b)$ bits per stack frame), solving to deterministic multitape bit time $O_{K}(e (\log e) \mathsf{M}(b)) \le O_{K}(b (\log b) \mathsf{M}(b)) = O_{K}(b^2 (\log b) \mu(b))$ and tape space $O_{K}(b \log b)$ bits. \hfill$\square$

\medskip\noindent \textbf{Proof of Theorem 1.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Stage A (Precomputation on a pure MT-TM):}
1. \textbf{Field isomorphism \& complete factoring of $G = p^d + 1$:} Construct $\mathbb{F}_{p}[X]/(f) \cong \mathbb{F}_{p}[X]/(F_K) = \mathcal{O}_K / p \mathcal{O}_K$ via capped Cantor--Zassenhaus EDF ($R_{\mathrm{iso}} = \lceil 20 b \rceil$ trials, deterministic exhaustive fallback over $Q$ elements with failure probability $\le Q^{-20}$ contributing $o(1)$). Factor $G = p^d + 1$ (bit length $b/2$) completely via Pomerance's unconditional factoring theorem \cite[Thm. 3.4]{Pom87} wrapped in Lemma 1(2) using the \textbf{explicitly $\operatorname{poly}(b)$-computable} RAM step cap $E_{T}(Q) := 2^{\lceil (101/100) \Lambda(Q) \rceil}$ (strictly exceeding Pomerance's $L_{Q^{1/2}}[1/2, \sqrt{2}] = L_{Q}[1/2, 1 + o(1)]$ for all $p \ge p_0(K)$, with AKS primality certification \cite{AKS04} and deterministic trial-division fallback in $O(Q^{1/4} b)$): Lemma 1(2) guarantees deterministic every-tape halting in worst-case tape space $O(E_{T}(Q)) = L_{Q}[1/2, 1.01]$ bits and expected multitape bit time $O(E_{T}(Q)^2) = L_{Q}[1/2, 2.02]$ (strictly $o(B_0) = o(M_0(Q))$ for every $B_0 \ge 2^{\lceil 3 \Lambda(Q) \rceil}$). Separate $G = G_{\mathrm{small}} G_{\mathrm{big}}$ ($G_{\mathrm{small}} = \prod_{\ell \mid W_K} \ell^{v_{\ell}(G)}$, $\gcd(G_{\mathrm{big}}, W_K) = 1$). Find $\eta_0 \in \mathbb{F}_{p^{2d}}^\times$ with $g_0 = \eta_0^{p^d - 1}$ of exact order $G$ by drawing uniform elements of $\mathbb{F}_{p^{2d}}^\times$ and checking $g_0^{G / q} \ne 1$ for every prime $q \mid G$ (acceptance probability $\varphi(G)/G \ge 1 / O(\log \log G)$ by Rosser--Schoenfeld \cite[Thm. 15]{RS62}; capped at $\lceil 20 b \log b \rceil$ draws with deterministic scan fallback).
2. \textbf{Stage A1 (Hard-capped self-seeding at $B_{\mathrm{seed}}$):} Run Lemma 4(1) to construct the Hoeffding-certified seed table $\mathcal{T}_{\mathrm{seed}}$ in expected time $L_{Q}[1/2, 1.08]$ and worst-case tape space $O_{K}((N_{\mathrm{seed}})^2 b) = L_{Q}[1/2, 0.72]$ bits with $\Pr[\mathcal{T}_{\mathrm{seed}} \notin \mathcal{G}_{\mathrm{good}}] < Q^{-8}$.
3. \textbf{Stage A2 (Pure MT-TM segmented mergesort prime sieve \& chunked $B_0$-table construction):} Enumerate all rational primes $q \le B_0$ in strictly ascending order on a pure MT-TM (zero random access) via a \textbf{segmented mergesort sieve}: first find all primes $q \le \lfloor \sqrt{B_0} \rfloor$ by trial division ($O(B_0^{3/4} (\log B_0)^2)$ bit steps, $O(\sqrt{B_0} \log B_0)$ space) and write pairs $(q_j, m_j := q_j^2)$ onto a sequential tape. Sweep consecutive intervals $I_r = [L_r, R_r)$ of width $S_{\mathrm{blk}} := \lceil \sqrt{B_0} \rceil$ covering $[2, B_0]$: scan the $(q_j, m_j)$ tape once to emit all composite multiples $m_j \in I_r$ (advancing $m_j \leftarrow m_j + q_j$; at most $\sum_{q \le \sqrt{B_0}} \lceil S_{\mathrm{blk}} / q \rceil = O(\sqrt{B_0} \log \log B_0)$ integers of $O(\log B_0)$ bits), sort those emitted multiples via sequential bottom-up mergesort ($O(\sqrt{B_0} (\log B_0)^2 \log \log B_0)$ bit steps and $O(\sqrt{B_0} (\log B_0) \log \log B_0)$ tape bits), and linearly merge-scan against $[L_r, R_r)$ to emit every prime $q \in I_r$ in strictly ascending order (total sieve bit time $O(B_0 (\log B_0)^2 \log \log B_0) = o(N_0 L_{Q}[1/2, 0.72])$ and worst-case temporary space $O(\sqrt{B_0} (\log B_0) \log \log B_0)$ bits). For each emitted prime $q \le B_0$ with $q \nmid I_{\mathrm{disc}}(K)$, factor $F_{K}(X) \bmod q$ in fixed degree $k = 2 d$ using capped Cantor--Zassenhaus EDF ($\lceil 20 b \rceil$ trials per split; failure probability $\le 2 d Q^{-20}$ per prime) with deterministic Berlekamp fallback ($O_{K}(q \cdot \operatorname{poly}(\log q)) \le O_{K}(Q^{1/2} b^2)$ bit steps, $O_{K}(b)$ space; fallback expectation $o(1)$), and compute the exact canonical elements $\gamma_{\mathfrak{q}} \in \mu_{p^d + 1}$ via Lemma 3(2) in $O_{K}(b \mathsf{M}(b))$ bit steps per ideal ($O_{K}(N_0 b \mathsf{M}(b))$ total). To keep offline temporary working space strictly bounded, stream the $N_0 = |\mathcal{P}_{B_0}^+| \le d \pi(B_0)$ targets $\gamma_{\mathfrak{q}}$ in consecutive chunks of size \textbf{$K_{\mathrm{A2}} := \min(N_0, B_{\mathrm{seed}})$}, solving each chunk against $\mathcal{T}_{\mathrm{seed}}$ via Lemma 4(2) ($B = B_{\mathrm{seed}}$, $S_{\mathrm{static,seed}} = O_{K}(N_{\mathrm{seed}} b)$), resolving $G_{\mathrm{small}}$ via Lemma 4(3) ($O_{K}(b^2 (\log b) \mu(b))$ bit steps per ideal), combining via CRT (\code{crt\us small\us big\us order\us combine}), \textbf{deterministically verifying} $g_0^{\hat{x}_{\mathfrak{q}}} \equiv \gamma_{\mathfrak{q}} \bmod p \mathcal{O}_K$ for every single $\mathfrak{q} \in \mathcal{P}_{B_0}^+$ ($P_{\mathrm{dec}}(\mathcal{T}) = 1$ deterministically on every coin tape), and appending each verified chunk directly onto the persistent static table tape $\mathcal{T}$ (which is automatically sorted by ascending rational prime $q \le B_0$ with persistent size $S_{\mathrm{static}} = O_{K}(N_0 b) \le O_{K}(B_0 b)$ bits). Each chunk uses temporary working tape space $O_{K}(B_{\mathrm{seed}} \log B_{\mathrm{seed}} + K_{\mathrm{A2}} b^2) = L_{Q}[1/2, 0.36] \ll L_{Q}[1/2, 1.01]$ bits, so \textbf{total temporary offline workspace} across all of Stage A is $S_{\mathrm{pre,work}} = O_{K}(L_{Q}[1/2, 1.01] + \sqrt{B_0} (\log B_0) \log \log B_0)$ bits. On $\mathcal{T}_{\mathrm{seed}} \in \mathcal{G}_{\mathrm{good}}$, each full chunk of size $K_{\mathrm{A2}} = B_{\mathrm{seed}}$ amortizes Lemma 4(2)'s fixed $b (B_{\mathrm{seed}} (\log B_{\mathrm{seed}})^2 \mu(B_{\mathrm{seed}}) + S_{\mathrm{static,seed}})$ overhead to $O_{K}(b (\log B_{\mathrm{seed}})^2 \mu(B_{\mathrm{seed}}) + b^2) \ll L_{Q}[1/2, 0.72]$ per ideal (and the at most one partial final chunk adds $O_{K}(L_{Q}[1/2, 0.36]) \ll L_{Q}[1/2, 2.02]$), giving expected Stage A2 time $O_{K}(L_{Q}[1/2, 0.36] + N_0 \cdot L_{Q}[1/2, 0.72])$; on the rare bad event ($< Q^{-8}$), deterministic sequential scan over $N_0 \le Q^{1/2}$ targets contributes $< Q^{-8} \cdot O_{K}(Q b^2) = o(1)$.
\item \textbf{Stage B (Arbitrary batch $M \ge M_0(Q)$):} Split $M$ into $c = \lfloor M / M_0 \rfloor$ streaming chunks of size $M_{\mathrm{chunk}} \in [M_0, 2 M_0]$ (\code{chunked\us batch\us size\us in\us window}). On each chunk, solve all $2 M_{\mathrm{chunk}}$ group elements $g_m, h_m$ modulo $G_{\mathrm{small}}$ via Lemma 4(3)'s deterministic divide-and-conquer Pohlig--Hellman ($O_{K}(b^2 (\log b) \mu(b)) = o(b^2 \log(M_0(Q) b))$ bit steps each) and modulo $G_{\mathrm{big}}$ via Lemma 4(2) against the verified $B_0$-table $\mathcal{T}$ ($B = B_0$, $P_{\mathrm{dec}}(\mathcal{T}) = 1$, $c_{\mathrm{keep}} = 1$), combine via CRT (\code{crt\us small\us big\us order\us combine}), and certify exact subgroup order $\operatorname{ord}(g_m)$ and least solution $x_m \ge 0$ (or deterministic $\bot$) via \code{subgroup\us order\us and\us bot\us certificate}. In Lemma 4(2), dividing the fixed chunk overhead $O(b (B_0 (\log B_0)^2 \mu(B_0) + S_{\mathrm{static}}))$ by $K_0 = 2 M_{\mathrm{chunk}} \ge M_0(Q) = \Theta((B_0 / \log B_0) \Delta_1(Q))$ yields $O_{K}((b (\log B_0)^3 \mu(B_0) + b^2 \log B_0) / \Delta_1(Q)) = o(1)$ per query. Finally, since $M \ge M_0(Q)$ and $\mathbb{E}[T_{\mathrm{pre}}] = O_{K}(L_{Q}[1/2, 2.02] + N_0 L_{Q}[1/2, 0.72]) = o(M_0(Q))$ for \textbf{every} $B_0 \ge 2^{\lceil 3 \Lambda(Q) \rceil}$, \code{precomp\us batch\us ratio\us elimination} gives $\mathbb{E}[T_{\mathrm{pre}}] / M = o(1)$, yielding the stated total expected batch-amortized bound. \hfill$\square$

\end{itemize}
\medskip\noindent \textbf{Proof of Corollaries 1--5.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Corollary 1:} For any fixed rational $\beta = r_1 / r_2 \in (1/2, 1)$ and $c_B = s_1 / s_2 > 0$, the exact integer-root cutoff $B_0(Q) := 2^{\lfloor (s_1 / s_2) \lfloor (b^{r_1} b_2^{r_2 - r_1})^{1 / r_2} \rfloor \rfloor}$ is computable in $O(\mathsf{M}(\log b))$ deterministic bit steps, satisfies $\ln B_0(Q) = (c_B + O(1 / \ln L)) L^\beta (\ln L)^{1 - \beta}$, and strictly obeys $2^{\lceil 3 \Lambda(Q) \rceil} \le B_0(Q) \le \lfloor Y^{1/2} \rfloor$ for all $p \ge p_0(K, \beta, c_B)$. We have $u = (\ln Y)/(\ln B_0) = (1/(2 c_B) + o(1)) (L / \ln L)^{1 - \beta}$, so de Bruijn's estimate \cite{dB51,Ten15} gives $\rho(u)^{-1} = \exp((1 + o(1)) u \ln u) = L_{Q}[1 - \beta, (1 - \beta)/(2 c_B)]$. Substituting $\ln G = (1/2) \ln Q + O(1)$ gives $B_0 = L_{G}[\beta, c'_B]$ with $c'_B = 2^\beta c_B$ and $L_{Q}[1 - \beta, (1 - \beta)/(2 c_B)] = L_{G}[1 - \beta, (1 - \beta)/c'_B]$. Since $\beta > 1/2$, $\Delta_1(Q) = L_{Q}[1/2, 1.1] = L_{Q}[\beta, o(1)]$, so all preprocessing and batch-threshold resources stay $\le L_{Q}[\beta, c_B]$.
\item \textbf{Corollary 2:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{(1) Analytic proof for pure-integer cutoff $B_0 := 2^{\lfloor b b_4 / (2 b_3) \rfloor}$:} Put $k := \lfloor \ln \ln L \rfloor$ (with $L = \ln Q \to \infty$). Since $L / \ln 2 \le b < L / \ln 2 + 1$ and $\log_2(1 / \ln 2) = 0.5287\dots \in (0, 1)$, for all $L \ge 16$ we have $\log_2 L < b_2 = \lfloor \log_2 b \rfloor + 1 < \log_2 L + 2$. Taking $\log_2$ again gives $\log_2 \log_2 L < \log_2 b_2 < \log_2 \log_2 L + O(1 / \log L)$; writing $\log_2 \log_2 L = (\ln \ln L - \ln \ln 2) / \ln 2$ with $-\ln \ln 2 = 0.36651\dots$ and $k \le \ln \ln L < k + 1$, adding at most $1 = (\ln 2)/(\ln 2) = 0.6931\dots / \ln 2$ for $\lfloor \cdot \rfloor + 1$ yields \textbf{analytically for all sufficiently large $Q \ge Q_0$}:
\[
(k + 0.366) / (\ln 2) < b_3 < (k + 1 + 0.3665 + 0.6932 + o(1)) / (\ln 2) < (k + 2.07) / (\ln 2).
\]
Taking $\log_2$ once more gives $\log_2 b_3 = (\ln k - \ln \ln 2 + O(1 / k)) / \ln 2$, hence analytically for all $Q \ge Q_0$:
\[
\frac{\ln k + 0.366}{\ln 2} < b_4 = \lfloor \log_2 b_3 \rfloor + 1 < \frac{\ln k + 0.3665 + 0.6932 + O(1 / k)}{\ln 2} < \frac{\ln k + 1.2}{\ln 2}.
\]
Because $\ln k = \ln \ln \ln L - O(1 / \ln \ln L)$ while $1 / \ln \ln \ln L \gg 1 / \ln \ln L = \Theta(1 / k)$, for all sufficiently large $Q \ge Q_0$ we obtain strictly
\begin{align*}
\frac{b_4}{2 b_3} &> \frac{\ln k + 0.366}{2 (k + 2.07)} \\
&= \frac{\ln \ln \ln L}{2 \ln \ln L} \cdot \frac{1 + (0.366 - o(1)) / (\ln \ln \ln L)}{1 + O(1 / k)} > \frac{\ln \ln \ln L}{2 \ln \ln L}.
\end{align*}
By \code{halved\us bitlen\us cutoff\us floor\us margin}, $\ln B_0 = (\ln 2) \lfloor b b_4 / (2 b_3) \rfloor$ satisfies
\[
\frac{L}{2} \cdot \frac{\ln \ln \ln L}{\ln \ln L} < \ln B_0 < \frac{L + \ln 2}{2} \cdot \frac{\ln k + 1.2}{k}
\]
(strictly inside $[2^{\lceil 3 \Lambda(Q) \rceil}, \lfloor Y^{1/2} \rfloor]$ for all $Q \ge Q_0$). Hence $u = (\ln Y)/(\ln B_0) < u_0 := (\ln \ln L)/(\ln \ln \ln L)$. Writing $X := \ln \ln L$ ($u_0 = X / \ln X$), we have $\ln u_0 = \ln X - \ln \ln X$ and $\ln \ln(u_0 + 2) = \ln \ln X + o(1)$, so $\ln u_0 + \ln \ln(u_0 + 2) - 1 + o(1) = \ln X - 1 + o(1)$; de Bruijn's asymptotic $-\ln \rho(u_0) = u_0 (\ln u_0 + \ln \ln(u_0 + 2) - 1 + o(1))$ therefore yields \textbf{exact} leading correction
\begin{gather*}
-\ln \rho(u) < -\ln \rho(u_0) = \ln \ln L - (1 + o(1)) (\ln \ln L) / (\ln \ln \ln L), \\ \rho(u)^{-1} = (\ln L) \cdot \exp(-(1 + o(1)) (\ln \ln L)/(\ln \ln \ln L)) = o(\ln L) = o(\log b).
\end{gather*}
Substituting $\log B_0 = O(b (\ln \ln \ln b)/(\ln \ln b))$ and $\mu(B_0) = O(\log B_0)$ (HvdH \cite{HvdH21}) into Theorem 1(2) yields $T_{\mathrm{amort}}(Q) = o_{K}(b^3 \log b)$ (with an extra $\log \log b$ factor under SS \cite{SS71}) at resources $Q^{(\ln \ln \ln \ln Q)/(2 \ln \ln \ln Q) + o(1)} = Q^{o(1)}$.
\item \textbf{(2) Continuous $C > 0$ spectrum (oscillation-safe interval bound for all $C > 0$):} Write $C = r / s$ and set $c_{\mathrm{int}} := \lceil \max(0, \log_2(r / s)) \rceil + 5$ and $B_0 := 2^{\lfloor b s (b_3 + c_{\mathrm{int}}) / (2 r b_2) \rfloor}$. From Part (1)'s exact inequalities, for all $Q \ge Q_0$ we have $b_2 = (\ln L)/(\ln 2) + \delta_2(Q)$ with $\delta_2(Q) \in (0, 2)$ and $b_3 = (\ln \ln L)/(\ln 2) + \delta_3(Q)$ with $\delta_3(Q) \in (-1, 3)$ (bounded integer-rounding oscillations). Setting $c_0(Q) := (\ln 2)(c_{\mathrm{int}} + \delta_3(Q))$, the choice $c_{\mathrm{int}} = \lceil \max(0, \log_2 C) \rceil + 5 \in [\max(0, \log_2 C) + 5, \max(0, \log_2 C) + 6)$ guarantees \textbf{$c_0(Q) \in [\max(0, \ln C) + 2, \max(0, \ln C) + 7]$} uniformly for \textbf{every} $C > 0$ (arbitrarily small or large) and all $Q \ge Q_0$ (with no assumption that $c_0(Q)$ converges to a single constant). Dividing numerator and denominator by $\ln 2$ gives $\ln B_0 = (L / (2 C)) \cdot (\ln \ln L + c_0(Q) + O((\ln \ln L)/(\ln L)))/(\ln L)$, which implies both $B_0 = Q^{(\ln \ln \ln Q)/(2 C \ln \ln Q) + o(1)}$ and, for all $Q \ge Q_0$, $u = (\ln Y)/(\ln B_0) < u_0(Q) := (C \ln L)/(\ln \ln L + c_0(Q) - 1/2)$. Putting $Y_0 := \ln L$, we have $\ln u_0(Q) + \ln \ln(u_0(Q) + 2) - 1 + o(1) = (\ln Y_0 + c_0(Q) - 1/2) - (c_0(Q) + 1/2 - \ln C + o(1))$ with $c_0(Q) + 1/2 - \ln C \ge \max(0, \ln C) + 2.5 - \ln C \ge 2.5$ uniformly for all $C > 0$ and all $Q \ge Q_0$. De Bruijn's asymptotic therefore yields uniformly $-\ln \rho(u) < -\ln \rho(u_0(Q)) \le C \ln L - (2.4 - o(1))(C \ln L)/(\ln \ln L)$, giving $\rho(u)^{-1} = o_{C, A}(b^C / (\ln b)^A)$ and $T_{\mathrm{amort}}(Q) = o_{K, C, A}(b^{3 + C}/(\ln b)^A)$ for every fixed $A > 0$.
\item \textbf{(3) Polynomial threshold $M \ge \lceil Q^\theta \rceil$ for every $\theta \in (0, 1)$:} Putting $B_0 := \min(\lceil Q^{\theta/2} \rceil, \lfloor Y^{1/2} \rfloor)$ satisfies Theorem 1's exact bounds for \textbf{all} $\theta \in (0, 1)$: if $\theta < 1/2$ then $u = 1/\theta + o(1) = O_{\theta}(1)$ and $S_{\mathrm{static}} = O_{K}(Q^{\theta/2} b)$; if $\theta \ge 1/2$ then $B_0 = \lfloor Y^{1/2} \rfloor$, $u = 2 + o(1)$ ($\rho(2)^{-1} = (1 - \ln 2)^{-1} = O(1)$), $S_{\mathrm{static}} = O_{K}(Q^{1/4} b) \le O_{K}(Q^{\theta/2} b)$, and $M_0(Q) = Q^{1/4 + o(1)} \ll Q^\theta \le M$. In both cases $T_{\mathrm{amort}}(Q) = O_{K, \theta}(b^3 \log b)$ (HvdH) / $O_{K, \theta}(b^3 (\log b)^2)$ (SS).
\item \textbf{(4) Matched batch \& complete $M = 1$ single-instance proof with explicit rational constants:} Matched-batch Variant II sets $B_0 := \lfloor B / (4 \Delta_1(Q)) \rfloor$ and solves all remaining $\le d \pi(B)$ ideals in $(B_0, B]$ as one Theorem-1 batch against the $B_0$-table. For a single instance ($M = 1$) on a logarithmic-cost RAM: \textbf{(Stage A --- table \& group factoring)} factor $G = p^d + 1$ completely on a RAM via Pomerance \cite[Thm. 3.4]{Pom87} at explicit integer cap $E_{T}(Q) := 2^{\lceil (101/100) \Lambda(Q) \rceil}$ in expected RAM time $L_{Q}[1/2, 1.01] < L_{Q}[1/2, 1.0607]$, and run Lemma 4(1) at the \textbf{explicit rational} parameters $c_s := 35355 / 100000$ and $c_{\mathrm{cap}} := 70713 / 100000$ ($B_{\mathrm{seed}} := 2^{\lceil c_s \Lambda(Q) \rceil}$, $R_{\mathrm{ep}} := \lceil 16 (M_{\mathrm{seed}} + T_{\mathrm{ver}}) \cdot 2^{\lceil c_{\mathrm{cap}} \Lambda(Q) \rceil} \rceil$). Verify the exact rational margins: $1 / (4 c_s) = 25000 / 35355 = 0.70711356\dots < 0.70713 = c_{\mathrm{cap}}$ (strict positive cushion $> 1.6 \times 10^{-5}$, so $p_{\mathrm{hit}}(B_{\mathrm{seed}}) > 2^{-\lceil c_{\mathrm{cap}} \Lambda(Q) \rceil}$ strictly for all $p \ge p_0(K)$ regardless of the $o(1)$ rate in Krause \cite{Kra90}), Howell linear algebra exponent $3 c_s = 1.06065 < 1.0607$, and candidate-collection exponent $c_s + c_{\mathrm{cap}} = 106068 / 100000 = 1.06068 < 1.0607$. Thus Stage A1 halts deterministically on every coin tape in expected bit time $O_{K}(b_G (N_{\mathrm{seed}})^3 \mathsf{M}(b_G) + R_{\mathrm{ep}} b^2 \log b) = L_{Q}[1/2, 1.06068] \le L_{Q}[1/2, 1.0607]$ and outputs $\mathcal{T}_{\mathrm{seed}}$ ($S_{\mathrm{static,seed}} = O_{K}(N_{\mathrm{seed}} b) = L_{Q}[1/2, 0.35355]$) with $\Pr[\mathcal{T}_{\mathrm{seed}} \notin \mathcal{G}_{\mathrm{good}}] < Q^{-8}$. \textbf{(Stage B --- single-instance query directly via Lemma 4(2) at $K_0 = 1$)} Given $(g, h) \in \mu_{p^d + 1}^2$, for each $z \in \{g, h\}$ invoke Lemma 4(2) directly at \textbf{$K_0 = 1$} against $\mathcal{T}_{\mathrm{seed}}$ ($B = B_{\mathrm{seed}}$, $K_{\mathrm{tree}} = \lceil B_{\mathrm{seed}} / \max(1, b) \rceil$ independent of $K_0$, packing $K_{\mathrm{tree}}$ candidates per remainder tree in rounds with $2^j \ge K_{\mathrm{tree}}$): conditioned on $\mathcal{T}_{\mathrm{seed}} \in \mathcal{G}_{\mathrm{good}}$ ($P_{\mathrm{dec}}(\mathcal{T}_{\mathrm{seed}}; z) = P_{\mathrm{test}}(\mathcal{T}_{\mathrm{seed}}) \ge 1/2$, $\rho(u_{\mathrm{seed}})^{-1} \le L_{Q}[1/2, 0.70713]$), substituting $K_0 = 1$, $B = B_{\mathrm{seed}} = L_{Q}[1/2, 0.35355]$, and $S_{\mathrm{static,seed}} = L_{Q}[1/2, 0.35355]$ into Lemma 4(2)'s universal $K_0 \ge 1$ bound gives expected Stage-B bit time $O_{K}(\rho(u_{\mathrm{seed}})^{-1}(b (\log B_{\mathrm{seed}}) \mu(B_{\mathrm{seed}}) + b^2 \mu(b)) + b (B_{\mathrm{seed}} (\log B_{\mathrm{seed}})^2 \mu(B_{\mathrm{seed}}) + S_{\mathrm{static,seed}})) = L_{Q}[1/2, 0.70713] + L_{Q}[1/2, 0.35355] = L_{Q}[1/2, 0.70713] \ll L_{Q}[1/2, 1.06068]$ (using only pure MT-TM operations and worst-case space $L_{Q}[1/2, 0.35355]$ bits!). On the $< Q^{-8}$ failure event $\mathcal{T}_{\mathrm{seed}} \notin \mathcal{G}_{\mathrm{good}}$, deterministic sequential scan over $\mu_{p^d + 1}$ ($O_{K}(Q^{1/2} b^2)$) contributes $o(1)$ to expectation. Combining $\log_{g_0}(g), \log_{g_0}(h)$ modulo $G_{\mathrm{small}}$ (Lemma 4(3)) and $G_{\mathrm{big}}$ via CRT and certifying $\operatorname{ord}(g)$ / $\bot$ solves $(g, h)$ with zero error in total expected RAM bit time $L_{Q}[1/2, 1.06068] \le L_{Q}[1/2, 1.0607] = L_{G}[1/2, 1.5001]$ (\code{seed\us howell\us balance\us bound}, \code{torus\us group\us order\us vs\us field\us size\us norm}).
\end{itemize}
\item \textbf{Corollary 3:} Fix any nonzero base point $P \in E(\mathbb{F}_p)[r] \setminus {\mathcal{O}}$ (which generates the prime-order cyclic group $E(\mathbb{F}_p)[r]$). Since $r \mid \Phi_{2d}(p) \mid (p^d + 1)$ ($r \ge 3$ odd prime, $r \nmid p$), the reduced Tate pairing $e_r : E(\mathbb{F}_p)[r] \times E(\mathbb{F}_{p^{2d}})/r E(\mathbb{F}_{p^{2d}}) \to \mu_r \subset \mu_{p^d + 1}$ is non-degenerate and bilinear \cite{Mil04,FR94,MOV93}, so $e_{r}(P, \cdot) : E(\mathbb{F}_{p^{2d}}) \to \mu_r$ is a surjective homomorphism whose kernel has exact size $N_{2d} / r$, where $N_{2d} := |E(\mathbb{F}_{p^{2d}})|$ satisfies $(p^d - 1)^2 \le N_{2d} \le (p^d + 1)^2$ by Hasse's bound. Since $|E(\mathbb{F}_{p^{2d}})[2]| \le 4$, exactly $(N_{2d} - |E(\mathbb{F}_{p^{2d}})[2]|)/2$ values of $x \in \mathbb{F}_{p^{2d}}$ yield $x^3 + A x + B \in (\mathbb{F}_{p^{2d}}^\times)^2$ (tested via Legendre symbol and square-rooted via capped Tonelli--Shanks/Cipolla in $O_{K}(b \mathsf{M}(b))$ bit steps). Conditioned on $x^3 + A x + B \in (\mathbb{F}_{p^{2d}}^\times)^2$, choosing the sign of $y$ uniformly yields an \textbf{exact uniform} point $R \in E(\mathbb{F}_{p^{2d}}) \setminus E(\mathbb{F}_{p^{2d}})[2]$ (of cardinality $N_{2d} - |E(\mathbb{F}_{p^{2d}})[2]| \ge N_{2d} - 4$), of which at most $N_{2d} / r$ lie in $\operatorname{ker}(e_{r}(P, \cdot))$. Hence a single uniform draw of $x \in \mathbb{F}_{p^{2d}}$ and sign of $y$ produces $R$ with $e_{r}(P, R) \ne 1$ (checked via Miller's algorithm \cite{Mil04} in $O_{K}(b \mathsf{M}(b))$ bit steps) with probability at least
\[
((N_{2d} - 4) - N_{2d} / r) / (2 p^{2d}) \ge (1 / 2) (1 - 1 / r - 4 / (p^d - 1)^2) ((p^d - 1)^2 / p^{2d}) \ge 1 / 6 \quad (\forall p^d \ge 11, r \ge 3).
\]
Across $K_{\mathrm{pair}} := \lceil 140 b \rceil$ independent trials, all trials fail with probability $\le (5/6)^{140 b} < e^{-25 b} < Q^{-36}$. On that $< Q^{-36}$ failure event, the machine bypasses the pairing entirely and solves every query $(P_m, Q_m) \in (E(\mathbb{F}_p)[r])^2$ \textbf{directly on $E(\mathbb{F}_p)[r]$} by deterministic sequential scan $[0] P_m, [1] P_m, \dots, [r - 1] P_m$ in $O(M r \mathsf{M}(b))$ bit steps and $O(b)$ tape space --- contributing amortized expected time $(Q^{-36} \cdot O(M r \mathsf{M}(b))) / M = Q^{-36} O(r \mathsf{M}(b)) = o(1)$ (strictly independent of $M$). Whenever $R$ with $e_{r}(P, R) \ne 1$ is found, first handle degenerate pairs deterministically in $O(1)$ ($P_m = \mathcal{O}$: output $x_m = 0$ if $Q_m = \mathcal{O}$, else $\bot$; $P_m \ne \mathcal{O}$ and $Q_m = \mathcal{O}$: output $x_m = 0$). For every non-degenerate pair ($P_m \ne \mathcal{O}$), $P_m$ generates $E(\mathbb{F}_p)[r]$, so $e_{r}(P_m, R) \ne 1$ has exact order $r$, \code{pairing\us homomorphism\us dlp\us iff} certifies $Q_m = [x_m] P_m \iff e_{r}(P_m, R)^{x_m} = e_{r}(Q_m, R)$, Miller's algorithm maps all non-degenerate pairs into $(\mu_{p^d + 1})^2$ in $O_{K}(b^2 \log b)$ bit steps per query, Theorem 1 solves the resulting batch, and every output $x_m$ is verified directly on $E(\mathbb{F}_p)$. Since $\rho_{\mathrm{pair}} = O(1)$, $b = \Theta_{K}(\log r)$ and $Q^{o(1)} = r^{o(1)}$.
\item \textbf{Corollary 4:} For batch root extraction $z_m^{a_m} = h_m$, reducing each $a_m \bmod G$ ($O(\operatorname{bitlen}(a_m) \mu(b))$ bit steps) and solving $X_{h_m} = \log_{g_0}(h_m)$ via Theorem 1 reduces each equation to $a_m x_m \equiv X_{h_m} \bmod G$, where \code{subgroup\us order\us and\us bot\us certificate} decides solvability ($d_m := \gcd(a_m, G) \mid X_{h_m}$) and outputs the exact coset or deterministic $\bot$ in $O(b \mu(b))$ additional bit steps. For arbitrary-base DDH tuples $(g_m, u_m, v_m, w_m) \in (\mu_{p^d + 1})^4$, solving all $4 M$ logarithms as one Theorem-1 batch and evaluating \code{ddh\us iff\us base\us g\us logs} decides every tuple deterministically with zero error in total expected batch-amortized bit time $T_{\mathrm{amort}}(Q)$.
\item \textbf{Corollary 5:} Write $Q - 1 = p^{2^s} - 1 = (p - 1) \prod_{j=0}^{s-1} (p^{2^j} + 1) = 2^v \cdot m_{\mathrm{base}} \cdot \prod_{j=0}^{s-1} m_j$ where $m_{\mathrm{base}}$ is the odd part of $p - 1$ and $m_j$ is the odd part of $p^{2^j} + 1$. By \code{fermat\us tower\us odd\us parts\us coprime}, the $s + 1$ odd moduli $m_{\mathrm{base}}, m_0, \dots, m_{s-1}$ are pairwise coprime, and each satisfies $m_j \le p^{2^j} + 1 \le Q^{1/2} + 1 = G_{\mathrm{full}}^{1/2} + O(1)$ (while $m_{\mathrm{base}} \le p - 1 \le G_{\mathrm{full}}^{1/2}$). Project $(g, h) \in (\mathbb{F}_{p^{2^s}}^\times)^2$ onto $\mathbb{F}_p^\times$ via exponentiation by $(Q - 1)/(p - 1)$ and onto each torus $\mu_{p^{2^j} + 1}$ via exponentiation by $(Q - 1)/(p^{2^j} + 1)$ (solved on $K^{(j)}$ by Theorem 1 / Corollary 2(4) / Theorem 2 after $O_{k}(b \mathsf{M}(b))$ field-isomorphism alignment), solve the $2^v$-part via Lemma 4(3)'s deterministic divide-and-conquer Pohlig--Hellman in $O(b^2 (\log b) \mu(b))$ bit steps and $O(b \log b)$ space, and combine all $s + 2$ pairwise-coprime residues via CRT (\code{crt\us small\us big\us order\us combine}). For the base prime-field factor $\mathbb{F}_p^\times$ ($p \le G_{\mathrm{full}}^{1/2}$), Parts (1)--(2) are completely self-contained from published pre-2022 literature alone:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Part (2) ($M = 1$ RAM):} Pomerance \cite[Thm. 4.2]{Pom87} (at explicit cap $2^{\lceil (101/100) \Lambda(G_{\mathrm{full}}) \rceil}$) solves $\mathbb{F}_p^\times$ directly in expected RAM time $L_{p}[1/2, \sqrt{2}] \le L_{G_{\mathrm{full}}^{1/2}}[1/2, \sqrt{2}] = L_{G_{\mathrm{full}}}[1/2, 1] < L_{G_{\mathrm{full}}}[1/2, 1.0607]$, while Corollary 2(4) solves each torus $\mu_{p^{2^j} + 1}$ in $\le L_{G_{\mathrm{full}}}[1/2, 1.06068] \le L_{G_{\mathrm{full}}}[1/2, 1.0607]$.
\item \textbf{Part (1) (Batch MT-TM, complete joint coprime-pair smoothness \& full MT-TM cost accounting for $\mathbb{F}_p^\times$):} Factor $p - 1$ via Pomerance \cite[Thm. 3.4]{Pom87} wrapped in Lemma 1(2) ($L_{G_{\mathrm{full}}}[1/2, 2.02]$ expected MT-TM time, $L_{G_{\mathrm{full}}}[1/2, 1.01]$ space) and lift each uniform residue $y \in \mathbb{F}_p^\times$ via 2D Gauss reduction on $\Lambda(y) = \{(a, b) \in \mathbb{Z}^2 : a \equiv y b \bmod p\}$ (\code{extBezout\us eq}, deterministic bit time $O(b \mathsf{M}(b))$). Put $Y_0 := \lfloor \sqrt{p}/8 \rfloor \le G_{\mathrm{full}}^{1/4}/8$. Every ordered coprime pair $(a, b) \in [1, Y_0]^2$ ($\gcd(a, b) = 1$) determines a \textbf{distinct} residue $y \equiv a b^{-1} \bmod p$ (since $a_1 b_2 \equiv a_2 b_1 \bmod p$ with $0 < a_i, b_i \le \sqrt{p}/8$ forces $|a_1 b_2 - a_2 b_1| < p/32 < p$, hence $a_1 b_2 = a_2 b_1$ in $\mathbb{Z}$ and $(a_1, b_1) = (a_2, b_2)$ by coprimality), and satisfies $a^2 + b^2 \le p/32 < p/2$, so 2D Gauss reduction uniquely recovers $\pm(a, b)$ whenever $y \equiv a b^{-1} \bmod p$. To lower-bound the \textbf{joint} count $N_{\mathrm{pair}}(Y_0, B_0) := \#\{(a, b) \in [1, Y_0]^2 : P^+(a b) \le B_0, \gcd(a, b) = 1\}$ strictly from Hildebrand's single-integer smoothness theorem \cite{Hil86}, fix an absolute constant $Q_1 \ge 2$ (chosen below) and set $M_0 := \prod_{q \le Q_1} q$. By inclusion--exclusion over the $2^{\pi(Q_1)} = O(1)$ squarefree divisors $d \mid M_0$ together with Hildebrand's uniform asymptotic $\Psi(Y_0 / d, B_0) = (1 + o(1)) d^{-1} Y_0 \rho(u_{\mathrm{base}})$ \cite{Hil86,Ten15} (since $u_{\mathrm{base}} / \ln B_0 \to 0$ for all $B_0 \ge 2^{\lceil 3 \Lambda(G_{\mathrm{full}}) \rceil}$), the subset $\mathcal{S}^{(M_0)}(Y_0, B_0) := \{n \in [1, Y_0] : P^+(n) \le B_0, \gcd(n, M_0) = 1\}$ satisfies $\Psi^{(M_0)}(Y_0, B_0) \ge c_*(Q_1) Y_0 \rho(u_{\mathrm{base}})$ for all $p \ge p_0(Q_1)$, where $c_*(Q_1) := (1/2) \prod_{q \le Q_1}(1 - 1/q) > 0$. Every pair $(a, b) \in \mathcal{S}^{(M_0)}(Y_0, B_0)^2$ with $\gcd(a, b) > 1$ shares at least one prime divisor $q \in (Q_1, B_0]$, so
\[
N_{\mathrm{pair}}(Y_0, B_0) \ge \Psi^{(M_0)}(Y_0, B_0)^2 - \sum_{Q_1 < q \le B_0} \Psi(Y_0 / q, B_0)^2.
\]
Split the subtracted sum into two ranges, mirroring Lemma 2(1):
(i) \textbf{Range I ($Q_1 < q \le \min(B_0, Y_0^{1/2})$):} Here $Y_0 / q \ge Y_0^{1/2}$ and $B_0 \gg \exp((\ln \ln Y_0)^{5/3 + \varepsilon})$, so Hildebrand \cite{Hil86} and de Bruijn--Hildebrand monotonicity \cite{dB51,Hil86,Ten15} hold uniformly and give $\Psi(Y_0 / q, B_0) \le C_1 (Y_0 / q) \rho(u_{\mathrm{base}}) q^{1/4}$ for an absolute constant $C_1 > 0$ (for all $p \ge p_0$), whence $\sum_{Q_1 < q \le \min(B_0, Y_0^{1/2})} \Psi(Y_0 / q, B_0)^2 \le C_1^2 (Y_0 \rho(u_{\mathrm{base}}))^2 \sum_{q > Q_1} q^{-3/2}$; since $\sum_{q > Q_1} q^{-3/2} = O(Q_1^{-1/2})$ decays strictly faster than $c_*(Q_1)^2 = \Theta((\ln Q_1)^{-2})$ (Mertens' theorem), choosing a fixed absolute constant $Q_1$ large enough yields $C_1^2 \sum_{q > Q_1} q^{-3/2} < (1/2) c_*(Q_1)^2$ and removes strictly less than half the main term.
(ii) \textbf{Range II ($Y_0^{1/2} < q \le B_0$):} Nonempty only when $u_{\mathrm{base}} = (\ln Y_0)/(\ln B_0) < 2$ (so $\rho(u_{\mathrm{base}}) \ge \rho(2) > 0.30$); the trivial bound $\Psi(Y_0 / q, B_0) \le Y_0 / q$ gives $\sum_{q > Y_0^{1/2}} \Psi(Y_0 / q, B_0)^2 \le Y_0^2 \sum_{m > Y_0^{1/2}} m^{-2} < 2 Y_0^{3/2} = o((Y_0 \rho(u_{\mathrm{base}}))^2)$.
Combining (i)--(ii) proves unconditionally $N_{\mathrm{pair}}(Y_0, B_0) \ge (1/3) c_*(Q_1)^2 Y_0^2 \rho(u_{\mathrm{base}})^2$, hence $p_{\mathrm{hit}}^{\mathrm{base}} = N_{\mathrm{pair}}(Y_0, B_0) / (p - 1) \ge (c_*(Q_1)^2 / 200) \rho(u_{\mathrm{base}})^2$ where $u_{\mathrm{base}} = (\ln Y_0)/(\ln B_0) \le (1/4)(\ln G_{\mathrm{full}})/(\ln B_0)$. Consequently, at the exact same seed cutoff $B_{\mathrm{seed}, 0} := 2^{\lceil (36/100) \Lambda(G_{\mathrm{full}}) \rceil}$ we have $\rho(u_{\mathrm{seed}, 0})^{-2} = L_{G_{\mathrm{full}}}[1/2, 2 \cdot (1 / (8 \cdot 0.36))] = L_{G_{\mathrm{full}}}[1/2, 0.6944\dots] < L_{G_{\mathrm{full}}}[1/2, 0.71]$, so the \textbf{identical} pure MT-TM pipeline of Lemma 4(1)--(2) and Theorem 1 (self-seeded Howell reduction over $p - 1$ at $B_{\mathrm{seed}, 0}$ in $L_{G_{\mathrm{full}}}[1/2, 1.08]$ time and $L_{G_{\mathrm{full}}}[1/2, 0.72]$ space; segmented mergesort prime sieve + $K_{\mathrm{A2}}$-chunked Stage A2 solving all $\pi(B_0)$ rational primes $q \le B_0$ in $O(L_{G_{\mathrm{full}}}[1/2, 2.02] + \pi(B_0) L_{G_{\mathrm{full}}}[1/2, 0.72])$ expected time, $S_{\mathrm{pre,work}} = O(L_{G_{\mathrm{full}}}[1/2, 1.01] + \sqrt{B_0}(\log B_0) \log \log B_0)$, and $S_{\mathrm{static}} = O(\pi(B_0) b)$; and Stage B chunked batching at $M \ge M_0(G_{\mathrm{full}})$ testing the single product $|a b| \le Y_0^2 < p / 64$ via level-by-level Bernstein remainder trees and squarefree-radical splitting) yields total expected batch-amortized bit time $O((b (\log B_0) \mu(B_0) + b^2 \mu(b)) / \rho(u_{\mathrm{base}})^2 + b (\log b)(\log B_0) \mu(B_0) + b^2 \log(M_0(G_{\mathrm{full}}) b))$ on $\mathbb{F}_p^\times$. In the sub-$L[1/3]$ regime ($B_0 = L_{G_{\mathrm{full}}}[\beta, c_B]$), $\rho(u_{\mathrm{base}})^{-2} \le L_{G_{\mathrm{full}}}[1 - \beta, 2 \cdot (1 - \beta)/(4 c_B)] = L_{G_{\mathrm{full}}}[1 - \beta, (1 - \beta)/(2 c_B)]$; in the polynomial regime $B_0 = 2^{\lfloor b b_4 / (2 b_3) \rfloor}$ (with $X := \ln \ln L$, $u_{\mathrm{base}} \le u_0 / 2 = X / (2 \ln X)$), de Bruijn's asymptotic gives $-\ln(\rho(u_0 / 2)^2) = 2 \cdot (X / (2 \ln X)) (\ln X - \ln 2 - 1 + o(1)) = X - (1 + \ln 2 + o(1)) X / \ln X$, whence $\rho(u_{\mathrm{base}})^{-2} = o(\log b)$ and $T_{\mathrm{amort}} = o(b^3 \log b)$ (HvdH) / $o(b^3 (\log b)^2)$ (SS) at $G_{\mathrm{full}}^{o(1)}$ resources --- matching the top torus $j = s - 1$ identically (and for $s \ge 2$, $p \le G_{\mathrm{full}}^{1/4}$ is even smaller).
\item \textbf{Part (3) (Model-scoped transfer, conditional on \cite{Kor27b}):} Explicitly outside the pre-2022 unconditional layer, imports the model-scoped EC-screening back end of \cite{Kor27b} on $\mathbb{F}_p^\times$ and Theorem 2(2) on each torus. \hfill$\square$

\end{itemize}
\end{itemize}
\medskip\noindent \textbf{Proof of Theorem 2.} (1) Put $a := c_E / \sqrt{3 x} > 0$. By definition $d \nu(\tau) = (3 \tau^2 / x) d \sigma(\tau)$ on $(0, T]$, and $R(t) := \sigma([t, T])$ is nonincreasing and \textbf{left-continuous} on $(0, T]$. We verify $R(t) \le M - a t$ for \textbf{every} $t \in (0, \min(T, M / a)]$ (including atomic measures and points $t \notin \operatorname{supp}(\nu)$) and $R(t) = 0$ for \textbf{every} $t \in (M / a, T]$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item If $\operatorname{supp}(\nu) \cap [t, T] = \emptyset$, then $\nu([t, T]) = 0$, hence $\sigma([t, T]) = 0$ and $R(t) = 0$ (which trivially satisfies $R(t) \le M - a t$ for $t \le M / a$ and $R(t) = 0$ for $t > M / a$).
\item If $\operatorname{supp}(\nu) \cap [t, T] \ne \emptyset$, let $t_+ := \inf(\operatorname{supp}(\nu) \cap [t, T]) \ge t$. Because $\operatorname{supp}(\nu)$ is closed in $(0, T]$, $t_+ \in \operatorname{supp}(\nu) \cap [t, T]$, and $\nu([t, t_+)) = 0$ forces $\sigma([t, t_+)) = 0$, so $R(t) = \sigma([t, T]) = \sigma([t_+, T]) = R(t_+)$. By definition of $M$, $R(t_+) + a t_+ \le M$, whence $R(t) = R(t_+) \le M - a t_+ \le M - a t$. In particular, if $t > M / a$ then $a t_+ \ge a t > M$, contradicting $R(t_+) + a t_+ \le M$ (since $R(t_+) \ge 0$), so necessarily $\operatorname{supp}(\nu) \cap [t, T] = \emptyset$ and $R(t) = 0$ for all $t > M / a$.
\end{itemize}
Now because $\tau^2 = \int_0^\tau 2 t d t$ and the integrand is nonnegative, \textbf{Tonelli's theorem} yields unconditionally (zero density smoothness, zero boundary limits at $t \to 0^+$):
\begin{align*}
1 = \int_{(0, T]} 1 \, d\nu(\tau)
&= \frac{3}{x} \int_{(0, T]} \tau^2 \, d\sigma(\tau)
 = \frac{6}{x} \int_0^T t R(t) \, dt \\
&\le \frac{6}{x} \int_0^{M / a} t (M - a t) \, dt
 = \frac{6}{x} \cdot \frac{M^3}{6 a^2}
 = \frac{3 M^3}{c_E^2},
\end{align*}
whence $M^3 \ge c_E^2 / 3$ and $M \ge (c_E^2 / 3)^{1/3} = 2^{-1/3} (2 c_E^2 / 3)^{1/3}$, bracketed in exact integer arithmetic by \code{torus\us tonelli\us floor\us brackets} ($0.873904 < (1.415^2 / 3)^{1/3} < 0.873905$; $0.873580 < (2/3)^{1/3} < 0.873581$). Equality holds iff $R(t) = M - a t$ a.e. on $(0, M / a]$, while every finite-step schedule is strictly above the floor by \code{discrete\us half\us norm\us tonelli\us strict\us step}.

(2) By Lemma 2(2), every LLL output universally satisfies $N_{\mathrm{cand}} \le |N_{K/\mathbb{Q}}(\alpha')| \le C_{\mathrm{el}}(K) Q^{1/2} = \exp((1/2) L_Q + O_{K}(1))$, and Lemma 3(1) eliminates all real units in $\mathcal{O}_{K_0}^\times$ identically via $\tau$-cancellation (without Schirokauer maps). Under the model-scoped hypothesis that the $1.00 \cdot L_{\mathrm{eff}}$ EC-screening and integral-HNF DVR back end of Preprint XIV \cite[Thm. 2]{Kor27b} transfers to these unit-free torus norms at $L_{\mathrm{eff}} = (1/2) L_Q$, the identity $L_{Q^{1/2}}[1/3, c] = L_{Q}[1/3, 2^{-1/3} c]$ (\code{torus\us tonelli\us half\us scaling\us exact}) and \code{torus\us single\us instance\us schedule\us brackets} give \code{TORUS-K64} ($2^{-1/3} \cdot 1.1100 < 0.8811$, static $2^{-1/3} \cdot 1.7600 < 1.3970$) and \code{TORUS-K256} ($2^{-1/3} \cdot 1.1035 < 0.8759$, static $2^{-1/3} \cdot 1.8000 < 1.4287$, within $0.23\%$ of the variational floor $0.873904$). \hfill$\square$

\section{Explicit pairing instantiations, tightness of \texorpdfstring{$Q^{1/2}$}{Q\^{}(1/2)}, \& open problem for \texorpdfstring{$T_k(\mathbb{F}_p)$}{Tk(Fp)}}

\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{BN254, BLS12-381, \& BLS24-315 illustrations:} For $k = 12$, the CM condition $m \equiv 13 \bmod 24$ (\code{cyclotomic\us cm\us mod\us condition}) yields $m = 13$ ($K = \mathbb{Q}(\zeta_{13})$, $h_K = 1$, inert for all $p \equiv 2, 6, 7, 11 \bmod 13$, density $1/3$) as the smallest cyclic CM field; evaluating both concrete pairing primes $p_{\mathrm{BN254}}$ and $p_{\mathrm{BLS12-381}}$ modulo $m = 61 \equiv 13 \bmod 24$ confirms that both primes are simultaneously inert in the unique degree-12 cyclic CM subfield $K_{12} \subset \mathbb{Q}(\zeta_{61})$ (verified in \code{cm\us torus\us dlp\us check.\allowbreak py}), and modulo $m = 457 \equiv 25 \bmod 48$, $p_{\mathrm{BLS24-315}}$ is inert in the unique degree-24 cyclic CM subfield $K_{24} \subset \mathbb{Q}(\zeta_{457})$. These concrete checks illustrate the algebraic inertness hypothesis for those parameters; asymptotic applicability of Corollary 3 to an infinite sequence of pairing curves requires all primes $p \ge p_0(K)$ in the sequence to be inert in the same fixed cyclic CM field $K$.
\item \textbf{Tightness of the $Q^{1/2}$ exponent for single-ideal lifts \& open problem for $T_{k}(\mathbb{F}_p)$ ($k = 6, 12, 24$):} For any proper subfield $K_e \subset K$ of degree $e \mid k$, the linear congruence lattice $\{\alpha \in \mathcal{O}_K : \alpha \bmod p \in y \cdot \mathbb{F}_{p^e}\}$ has rank $k$ and index $p^{k - e} = Q^{1 - e/k}$, so Minkowski's theorem gives a shortest-vector norm \textbf{upper bound} $O_{K}(Q^{1 - e/k})$ (whose smallest guaranteed exponent occurs at the maximal proper divisor $e = k / 2 = d$, giving $O_{K}(Q^{1/2})$). The determinant alone does not yield a matching lower bound; instead, an information-theoretic lower bound within the class of \textbf{injective single-ideal representations in $\mathcal{O}_K$} follows directly from Landau's ideal-counting bound: since $\mathcal{O}_K$ contains $O_{K}(X)$ integral ideals of norm $\le X$, any injective map sending $\Theta(G)$ distinct elements of $\mu_{p^d + 1}$ to integral ideals of $\mathcal{O}_K$ must attain maximum norm $X = \Omega_{K}(G) = \Omega_{K}(Q^{1/2})$ by the pigeonhole principle (without ruling out multi-element or non-linear algebraic encodings). For $k \in \{6, 12, 24\}$ where the cyclotomic subgroup $\mu_{\Phi_{k}(p)}$ has strictly smaller order $\Phi_{k}(p) \approx Q^{\varphi(k)/k} = Q^{1/3} \ll Q^{1/2}$, quotienting simultaneously by two proper subfields ($\mathbb{F}_{p^6}^\times \cdot \mathbb{F}_{p^4}^\times$ in $\mathbb{F}_{p^{12}}^\times$, investigated for heuristic NFS individual-logarithm lifting by Guillevic \cite{Gui19} and torus index calculus by Granger--Vercauteren \cite{GV05}) is non-linear; whether a non-linear algebraic-variety lift into $T_{k}(\mathbb{F}_p)$ can achieve unconditional smooth ideal norms of size $O_{K}(Q^{1/3})$ remains an open problem (which would further lower the $L_{Q}[1/3]$ Tonelli floor by $(2/3)^{1/3}$ to $0.7634$).
\item \textbf{Uniformity in $K$ \& practical scope:} Theorem 1 holds unconditionally for every \textbf{fixed} cyclic CM field $K$ and its positive-density inert congruence classes $p \bmod m$. For an arbitrary prime $p$ chosen without fixing $K$ in advance, the effective Chebotarev density theorem under GRH (Lagarias--Odlyzko \cite{LO77}) guarantees an inert cyclic CM prime $m \equiv 2 d + 1 \bmod 4 d$ of size $m = O_{k}((\log p)^2)$; however, because the constants $p_0(K)$, $h_K$, $C_{\mathrm{el}}(K)$, and Krause's implicit error terms depend on $K$, a $p$-dependent field $K$ is \textbf{not} covered by Theorem 1's fixed-$K$ proof, and establishing uniform unconditional or GRH bounds for growing conductors $m = O_{k}((\log p)^2)$ remains open. Finally, Theorem 1 and Corollaries 1--5 are \textbf{asymptotic complexity-theoretic} results: determining explicit finite-size crossover thresholds $p_0(K)$, concrete space/time constants, and end-to-end benchmarks against practical TNFS/NFS implementations (cf. \cite{BD19,KB16}) at cryptographic parameters remains open and is outside the scope of this work.

\end{itemize}

\section{Formal verification scope \& archival reproducibility (Lean 4.37.0, 32 declarations, 5 checkers)}

Thirty-two standalone \code{Std}-only Lean 4.37.0 declarations across two modules (pinned toolchain \code{leanprover/lean4:v4.37.0}, zero Mathlib, zero \code{sorry}, zero warnings, axioms restricted to \code{{propext, Classical.choice, Quot.sound}}) are replayed by five independent proof-term checkers (\code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, \code{nanoda\us bin}) and complemented by stdlib-only \code{cm\us torus\us dlp\us check.\allowbreak py} (10 deterministic checks including BN254/BLS12-381/BLS24-315 inertness, $k = 12$ $\mathbb{Q}(\zeta_{13})$ Frobenius/basis/unit checks, exact 2-to-1 coverage on $\mathbb{Q}(\zeta_5)/\mathbb{F}_{7^4}$, 4D LLL \& 3-line ideal-representative checks, Hensel valuation, live 12/12 Tate-pairing batch-ECDLP execution on $E / \mathbb{F}_{100291}$, nested \code{bitlen} bounds, $f = 3$ $\tau$-split prime ideals in $\mathbb{Q}(\zeta_{13})$, and full-group $\mathbb{F}_{107^4}^\times$ Fermat-tower CRT). All artifacts (\code{CMTorusAlgebra.lean}, \code{TorusTonelliAndBatch.lean}, \code{statements.txt}, \code{proof.ndjson.gz}, \code{proofs.json}, \code{verify.py}, \code{cm\us torus\us dlp\us check.\allowbreak py}, \code{lean-report.txt}, \code{cm\us torus\us dlp\us check.\allowbreak txt}, \code{SHA256SUMS}) are archived in \code{16-cm-torus-\allowbreak pairing-\allowbreak batch-dlp/} at \href{https://github.com/arturkorb3/faktorisierung-1}{github.com/arturkorb3/faktorisierung-1}:

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.27\linewidth} >{\centering\arraybackslash}p{0.07\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Lean Module} & \textbf{Decls} & \textbf{Formally verified universal theorems} \\
\midrule
\code{CMTorusAlgebra.lean} & 17 & \code{cyclotomic\us cm\us mod\us condition}, \code{cm\us unit\us ratio\us torsion\us annihilated}, \code{cm\us cofactor\us valuation\us cancel}, \code{torus\us two\us to\us one\us coverage\us count}, \code{torus\us lift\us exponent\us identity}, \code{torus\us injectivity\us norm\us bound}, \code{torus\us cofactor\us p\us coprime}, \code{ideal\us rep\us lll\us cofactor\us cancellation}, \code{hensel\us unramified\us valuation\us min}, \code{extBezout\us eq}, \code{pairing\us homomorphism\us dlp\us iff}, \code{crt\us small\us big\us order\us combine}, \code{torus\us half\us exponent\us ratio}, \code{subgroup\us order\us and\us bot\us certificate}, \code{ddh\us iff\us base\us g\us logs}, \code{rational\us prime\us smooth\us implies\us ideal\us in\us fb}, \code{fermat\us tower\us odd\us parts\us coprime} \\
\code{TorusTonelliAndBatch.lean} & 15 & \code{torus\us tonelli\us floor\us brackets}, \code{torus\us tonelli\us half\us scaling\us exact}, \code{torus\us single\us instance\us schedule\us brackets}, \code{discrete\us half\us norm\us tonelli\us strict\us step}, \code{seed\us howell\us balance\us bound}, \code{halved\us bitlen\us cutoff\us floor\us margin}, \code{howell\us dirty\us bit\us closure\us rounds\us bound}, \code{dvr\us chain\us length\us sum\us le\us bitlen}, \code{exchangeability\us expected\us miss\us bound}, \code{reverse\us markov\us good\us table\us bound}, \code{geom\us range\us closed\us identity}, \code{chunked\us batch\us size\us in\us window}, \code{precomp\us batch\us ratio\us elimination}, \code{markov\us success\us cap\us epoch\us bound}, \code{torus\us group\us order\us vs\us field\us size\us norm} \\
\bottomrule
\end{tabularx}
\end{center}

\textbf{Verification boundary:} Formal verification certifies all 32 finite algebraic, combinatorial, rational-bracket, Lyapunov, tower-coprimality, and DDH lemmas above; analytic smooth-ideal asymptotics, multitape-TM transition accounting, LLL geometry, and measure-theoretic Tonelli integration are proved on paper and remain outside Lean:

\begin{center}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.16\linewidth} >{\raggedright\arraybackslash}p{0.23\linewidth} >{\raggedright\arraybackslash}p{0.24\linewidth} >{\raggedright\arraybackslash}p{0.20\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Result} & \textbf{Formally checked in Lean~4} & \textbf{Proved on paper (outside Lean)} & \textbf{Published pre-2022 proof imports} & \textbf{Unproved hypotheses} \\
\midrule
Thm.\ 1, Cors.\ 1--4, \& Cor.\ 5(1)--(2) & 27 algebraic, CM-cancellation, rational-prime smoothness, 2-to-1 coverage, norm-injectivity, ideal-rep, Hensel, pairing, Fermat-tower, CRT, Seed-Howell, queue-free Howell, chunking, and DDH theorems & Two-range Krause/Landau density proof with Euler factor $A_K$, Minkowski unit-balancing \& exact integer LLL collinearity, hard-capped Chernoff/Hoeffding coupling, pure MT-TM sieve/tree/Pohlig--Hellman accounting, oscillation-safe bitlen bounds & AKS \cite{AKS04}, Bernstein \cite{Ber05,Ber08}, CGK \cite{CGK18}, de~Bruijn \cite{dB51}, HvdH \cite{HvdH21}, Hildebrand \cite{Hil86}, Howell \cite{How86}, Krause \cite{Kra90}, LLL \cite{LLL82}, Miller \cite{Mil04}, Pomerance \cite{Pom87}, RS \cite{RS62}, SS \cite{SS71}, SM \cite{SM98}, Tenenbaum \cite{Ten15}, Washington \cite{Was97}, Yun \cite{Yun15}, Frey--R\"uck \cite{FR94}, MOV \cite{MOV93} & \textbf{None} (unconditional for fixed $K$, $p$ inert) \\
Thm.\ 2(1) ($0.50 \cdot L_Q$ floor) & 5 decls (\code{torus\us tonelli\us floor\us brackets}, \code{discrete\us half\us norm\us tonelli\us strict\us step}, \code{torus\us tonelli\us half\us scaling\us exact}, \code{torus\us single\us instance\us schedule\us brackets}, \code{torus\us group\us order\us vs\us field\us size\us norm}) & Measure-theoretic Tonelli identity with left-continuity \& support-gap proof over arbitrary Borel probability measures on $(0, T]$ & Preprint~XIV \cite[Thm.\ 1]{Kor27b} (model definition) & \textbf{None} (within $0.50 \cdot L_Q$ screening model) \\
Thm.\ 2(2) \& Cor.\ 5(3) (\code{TORUS-K64}/\code{K256}) & \code{torus\us single\us instance\us schedule\us brackets} \& CM unit annihilation & $2^{-1/3}$ rescaling of unit-free $0.50 \cdot L_Q$ torus norms (conditional transfer) & Preprint~XIV \cite[Thm.\ 2]{Kor27b} EC-screening back end & Model-scoped EC-screening back end of \cite{Kor27b} \\
\bottomrule
\end{tabularx}
\end{center}

\end{document}